\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Electrons That Only Repel Each Other Show the Meissner Effect and Flux Quantization in Weakly Coupled Hubbard Cells},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\cC}{\mathcal{C}}

\newcommand{\cG}{\mathcal{G}}
\newcommand{\cN}{\mathcal{N}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\dist}{dist}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\allowdisplaybreaks[1]
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Meissner Effect and Flux Quantization from Repulsion]{Electrons That Only Repel Each Other Show the Meissner Effect and Flux Quantization in Weakly Coupled Hubbard~Cells}
\author{Dave Goel}
\subjclass[2020]{Primary 82D55; Secondary 82B10, 82B20, 81V74}
\keywords{superconductivity, Meissner effect, flux quantization, repulsive Hubbard model, reflection positivity, off-diagonal long-range order, superfluid stiffness}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25650133}{December 26, 2026, 07:55 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/MVDFT.VZSZH}{mathpreprints.org/MVDFT.VZSZH}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Two effects define a superconductor: it expels magnetic fields, and the flux through a superconducting ring is quantized in units of $hc/2e$, half of the unit that single electrons would give. We prove both, as statements on equilibrium free energies, for Hubbard models whose only interaction is an on-site repulsion. The models are crystals of weakly coupled cells. The energies of the sites alternate from cell to cell, and the real hopping amplitudes between the cells have the flux $\pi$ through each square of four cells. First, the static linear response to a transverse magnetic vector potential along a lattice axis, on the bonds between the cells, has a positive lower bound that is the same for all wavelengths and all large volumes. So the coefficient $K$ in London's equation $j=-KA$ stays positive at long wavelengths. In three dimensions this holds at low positive temperature. For the ground state, in two and three dimensions, we add a weak field that selects the phase of the pairs, and remove it after the limit of infinite volume. Second, on a three-dimensional torus that is threaded by a magnetic flux, in the ground state and at low positive temperature, the free energy has the period $hc/2e$ and is minimal at the multiples of $hc/2e$, both up to an error that is exponentially small in the size of the torus, and the barriers between neighboring minima grow linearly with the size. In December 2026 Cao proved for models of this kind that electron pairs have off-diagonal long-range order and that the stiffness against an infinitesimal uniform twist is positive, and we follow his strategy for these two results. The new steps are an inequality that bounds the response at every transverse wave vector from below by the stiffness, a lower bound for the free energy at every finite flux, and a proof that single electrons that wind around the torus contribute only an exponentially small amount to the dependence on the flux.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/MVDFT.VZSZH}{mathpreprints.org/MVDFT.VZSZH} and \href{https://github.com/david44hello/paper_meissner_flux_repulsive_hubbard/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-26, 07:55 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25650133}{doi:10.5281/zenodo.25650133} (latest \href{https://doi.org/10.5281/zenodo.25650132}{25650132}) \textperiodcentered{} \href{https://github.com/david44hello/paper_meissner_flux_repulsive_hubbard/tree/v1}{GitHub v1}
\item \textbf{2026-12-26, 16:25 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25661112}{doi:10.5281/zenodo.25661112} \textperiodcentered{} \href{https://github.com/david44hello/paper_meissner_flux_repulsive_hubbard/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\urlstyle{same}Lean~4 source: \url{https://github.com/david44hello/paper_meissner_flux_repulsive_hubbard/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and results}\label{sec:intro}

A superconductor expels magnetic fields, and a superconducting ring holds a magnetic flux that is a multiple of $hc/2e$. On the level of linear response the first of the two, the \emph{Meissner effect}, is London's equation: a static transverse vector potential $A$ is answered by a current $-K A$, where $K$ stays positive down to the longest wavelengths. In a normal metal the response to a transverse potential with the wave vector $q$ goes to zero for $q\to0$. This is the criterion of Scalapino, White and Zhang \cite{SWZ}, and it is stronger than the absence of resistance. The second one is \emph{flux quantization}. Byers and Yang \cite{ByersYang} explained it by the free energy as a function of the flux through the ring. It always has the period $hc/e$. In a superconducting state of electron pairs one expects that it nearly has the period $hc/2e$, with minima near all multiples of $hc/2e$ and with barriers between them.

Can these two effects be proved for electrons that only repel each other? In December 2026 Cao \cite{Cao} proved that there are Hubbard models with an on-site repulsion as the only interaction whose electron pairs have off-diagonal long-range order, and that these models have a positive \emph{stiffness}: the free energy grows if the phase is twisted uniformly around the torus. In three dimensions at low positive temperature he needs no symmetry-breaking field for this. The response to a transverse potential with $q\ne0$ is left open in that work. It is listed there as a next step, together with the question whether there are models without projectors on orbitals for which reflection positivity holds. In this paper we answer the second question, and the first one for potentials along a lattice axis, and we go from infinitesimal twists to every finite flux.
\begin{itemize}[leftmargin=1.6em]
\item \emph{The transverse response is at least the stiffness} (Theorem~\ref{thm:transverse}). This holds for potentials along a lattice axis, in every finite volume, at every positive temperature and for every wave vector $q$ perpendicular to this axis, for a general class of lattice electrons with reflection positivity.
\item \emph{The Meissner effect from repulsion} (Theorem~\ref{thm:meissner}). There are Hubbard models in two and three dimensions, with real hopping and an on-site repulsion $U>0$ as the only interaction, for which $K$ has in the thermodynamic limit a positive lower bound that is the same for all wavelengths. From one cell to another an electron hops in these models only between \emph{equivalent sites}.
\item \emph{Flux quantization from repulsion} (Theorem~\ref{thm:flux}). For the same models in three dimensions the free energy on a torus has, as a function of the flux through it, the period $hc/2e$ up to an exponentially small error, and between the multiples of $hc/2e$ there are barriers that grow linearly with the size of the torus.
\item \emph{A simpler proof of the order.} We give a proof of the long-range order and of the stiffness for our models in which only the exact data of one ring of four sites come from a computer.
\end{itemize}

\subsection{A general inequality}\label{sec:introgeneral}
Let $\Lambda=(\Z/L\Z)^d$ with $d\ge2$ and even $L\ge4$, $N=L^d$. At each point $x$ of $\Lambda$ there is a \emph{cell} with a finite number of sites. An electron hops from a site of a cell to the equivalent site of a neighboring cell with an amplitude $\pm t'$, and the signs are such that the product around each square of four cells is $-1$ (the flux $\pi$), and the product along each straight closed path around the torus is $(-1)^{L/2-1}$. Inside of a cell the Hamiltonian is arbitrary, up to the following: it is real, it conserves the number of electrons, and neighboring cells are mirror images of each other under the exchange of particles and holes. In particular there may be any interaction inside of a cell. The precise definition of this \emph{class} $\mathfrak C$ is in Section~\ref{sec:class}. Cao \cite{Cao} has a similar general class, for $L=4n+2$ and with hopping channels in place of equivalent sites.

Each site $i$ of a cell carries a sign $\kappa_i=\pm1$, which also enters the hopping between the cells. We add a field $h\ge0$ that couples to a pair field of the cells, $\Phi_x=\varepsilon_x\sum_{i,j}f_{ij}\big(c_{xi\uparrow}c_{xj\downarrow}+(c_{xi\uparrow}c_{xj\downarrow})^\dagger\big)$ with real numbers $f_{ij}$ and the parity $\varepsilon_x=\pm1$ of the cell $x$. It contains only pairs on two sites with opposite signs, that is, $f_{ij}=0$ if $\kappa_i\kappa_j=1$. We also add a vector potential in the direction $e_1$: the hopping from $x+e_1$ to $x$ gets the factor $e^{\mathrm i A_x}$, and the hopping back the factor $e^{-\mathrm i A_x}$. Let $F(A)$ be the free energy at the inverse temperature $\beta$, and $\langle\,\cdot\,\rangle$ the Gibbs state for $A=0$. For a wave vector $q\in\Lambda^*=\frac{2\pi}L\Z^d/2\pi\Z^d$ we take $A_x=\varepsilon v_x$, $v_x=\cos(q\cdot x)$, and define the \emph{response}
\begin{equation}\label{eq:Kdef}
 K_L(q)=\Big(\sum_xv_x^2\Big)^{-1}\frac{\partial^2}{\partial\varepsilon^2}F(\varepsilon v)\Big|_{\varepsilon=0},\qquad\rho_L=K_L(0).
\end{equation}
The derivative $j_x=-\partial F/\partial A_x$ is the mean value of the electric current on the bond from $x$ to $x+e_1$, in units in which an electron has the charge $-1$. So to first order in the potential $j=-K_L(q)A$. The potential is transverse if $q_1=0$. The number $\rho_L$ is the stiffness against a uniform twist, also called the helicity modulus.

Two restrictions should be kept in mind. We treat only potentials along one lattice axis, and by symmetry each axis is allowed. For wave vectors that are not perpendicular to a lattice axis we prove nothing. And the potential acts only on the hops between cells, as if all sites of a cell were at one point. For long waves the magnetic flux through a single cell is small, and we neglect it.

\begin{theorem}[The transverse response is at least the stiffness]\label{thm:transverse}
For each system of the class $\mathfrak C$, all even $L\ge4$, $0<\beta<\infty$, $t'>0$, $h\ge0$, and all $q\in\Lambda^*$ with $q_1=0$
\begin{equation}\label{eq:transverse}
 K_L(q)\ \ge\ \rho_L\ \ge\ 0 .
\end{equation}
\end{theorem}

The proof is one page. A reflection at a plane parallel to $e_1$ leaves a potential in the direction $e_1$ unchanged, so the free energy for a potential that depends on the other coordinates is at least the mean of the free energies for constant potentials.

For the stiffness itself there are two theorems of Cao, one with a field and one without. Let $M_{L,h}=\frac1N\sum_x\langle\Phi_x\rangle$ be the order parameter in the field $h$.

\begin{theorem}[Order implies stiffness, after Cao \cite{Cao}]\label{thm:stiffness}
Consider a system of the class $\mathfrak C$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item There is $c>0$, which does not depend on $L$, $\beta$, $t'$ and $h$, with
\begin{equation}\label{eq:stiffness}
 \rho_L\ge c\,(t')^2\,|M_{L,h}|^3\qquad(\beta\ge1,\ 0<t'\le1,\ 0\le h\le1).
\end{equation}
\item Let $h=0$. For each $\sigma>0$ there are $c>0$ and $C<\infty$, which do not depend on $L$, $T=\beta^{-1}$ and $t'\in(0,1]$, with the following property. If
\begin{equation}\label{eq:orderhyp}
 \Big\langle\Big(\frac1N\sum_x\Phi_x\Big)^2\Big\rangle\ge\sigma^2,\qquad L\ge C,\qquad\frac CN\le T\le1,\qquad T\le\frac{(t')^2L^{d-2}}C,
\end{equation}
then $\rho_L\ge c\,(t')^2$.
\end{enumerate}
On the Hamiltonian of a cell the constants depend only through an upper bound for its norm.
\end{theorem}
In part (a) Cao has the square of the mean value of a pair observable that is spread over a block of imaginary time \cite[Theorem ``Phase-selected quasi-average stiffness inequality'']{Cao}. For the order parameter at one time we get the third power. Part (b) is a finite-volume version of his Master Theorem~B together with his transfer criterion from equal times. In place of his asymptotic conditions it has inequalities for the temperature and the volume of each single torus. We give his arguments for the class $\mathfrak C$ in Sections~\ref{sec:stiffness} and~\ref{sec:nofield}. Together with Theorem~\ref{thm:transverse} we see that in the class $\mathfrak C$ \emph{long-range order of the pairs in $\Phi_x$ implies the Meissner effect}, on each large finite torus and without a field that breaks the symmetry, if the temperature is in the range \eqref{eq:orderhyp}.

\subsection{The Meissner effect from repulsion}\label{sec:intromodel}
In our Hubbard models a cell consists of $m$ rings of four sites. Inside a ring the hopping is $1$, neighboring rings of a cell are joined by a weaker hopping $t_2$, and the repulsion is $U=2$, in units of the hopping in a ring. Between equivalent sites of neighboring cells the electrons hop with the amplitudes $\pm t'$, with the flux $\pi$ through each square of four cells. The energies of the sites have two values, which alternate from cell to cell as the colors of a chessboard. In the cells of one color the two lowest states have zero or two holes, and in the other cells zero or two additional electrons. The mean density is one electron per site. So
\[
 H=\text{hopping}+U\sum_{\text{sites}}n_\uparrow n_\downarrow+\text{energies of the sites}
\]
is a crystal with $4m$ sites per cell and a hopping of short range. The pair field is of the type $d$: $\Phi_x=\varepsilon_x(\Delta_x+\Delta_x^\dagger)$, where $\Delta_x$, see \eqref{eq:Deltax}, is a sum of products $c_{xi\uparrow}c_{xj\downarrow}$ on the bonds of one ring, with signs that alternate around the ring, and $\varepsilon_x=\pm1$ is the color of the cell.

\begin{theorem}[Meissner effect]\label{thm:meissner}
Let $d=2$ or $3$ and $U=2$. There are numbers $m$, $t_2>0$, $t'_*>0$ and $c>0$ such that for each $0<t'\le t'_*$ and for all numbers $\nu$ in the interval \eqref{eq:nuinterval}, which depends on $t'$ and has a length proportional to $(t')^2$, the Hubbard model \eqref{eq:Hx}, in which the sites have the energies $-\frac U2\mp\nu$, has the following property. ($L$ is always even.)
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item In the ground state, that is, for the limit $\beta\to\infty$ of the response on a given torus,
\begin{equation}\label{eq:meissner}
 \liminf_{h\downarrow0}\ \liminf_{L\to\infty}\ \liminf_{\beta\to\infty}\ \min_{q\in\Lambda^*,\,q_1=0}K_L(q)\ \ge\ c\,(t')^2 .
\end{equation}
\item Let $d=3$ and $h=0$. There are $\vartheta_0>0$ and $C$, which do not depend on $t'$, such that
\begin{equation}\label{eq:meissnerT}
 \min_{q\in\Lambda^*,\,q_1=0}K_L(q)\ \ge\ c\,(t')^2\qquad\text{for all even }L\ge C\text{ and all }\ \frac C{L^3}\le T\le\vartheta_0(t')^2 .
\end{equation}
\end{enumerate}
\end{theorem}
The same is true for all $U$ in an open interval around $2$, see Remark~\ref{rem:U}. Part (b) needs neither a limit nor a field: at each temperature $0<T\le\vartheta_0(t')^2$ it holds on every sufficiently large torus. In part (a) the order of the limits is the usual one for a broken symmetry: the volume goes to infinity before the field $h$, which prefers one phase of the pairs, is removed. For $d=2$ without a field see Remark~\ref{rem:twod}. The power $(t')^2$ is the right one: a pair hops from cell to cell in second order in $t'$, and we have $K_L(q)\le C\big((t')^2+t'\sqrt h\big)$, see Remark~\ref{rem:upper}. Suppose that the electrons are coupled to a magnetic field with the energy density $B^2/2e^2$, and that the total energy is taken to second order in the fields. In this approximation a weak static field with a potential along a lattice axis and a small wave vector $q$ perpendicular to this axis is reduced by the factor $(1+e^2K/|q|^2)^{-1}$, which is at most $|q|^2/(|q|^2+e^2c\,(t')^2)$ by \eqref{eq:meissner} and \eqref{eq:meissnerT}. So the components of such a field that vary slowly are expelled, if the flux through single cells is neglected as in Section~\ref{sec:introgeneral}. (This is not yet a bound for the penetration depth. That would need to know how $K$ depends on $q$.)

The input for Theorem~\ref{thm:meissner} is the order. Let
\begin{equation}\label{eq:order}
 \Omega_L(T)=\frac1{N^2}\sum_{x,y\in\Lambda}\varepsilon_x\varepsilon_y\,\langle\Delta_x^\dagger\Delta_y\rangle_{T,h=0},
\end{equation}
and for $T=0$ its limit $T\to0$ on the given torus, the mean over the ground states. If $\Omega_L$ does not go to zero for $L\to\infty$, there is off-diagonal long-range order in the sense of Yang \cite{Yang}.

\begin{theorem}[Off-diagonal long-range order]\label{thm:main}
In the situation of Theorem~\ref{thm:meissner} there is $c>0$, which does not depend on $t'$, with $\liminf_{L\to\infty}\Omega_L(T)\ge c$ for $T=0$, and for $d=3$ and all $0\le T\le\vartheta_0(t')^2$.
\end{theorem}
Cao \cite{Cao} proved such a theorem before us, for bilayers of rings that are coupled by projectors on two orbitals. He also has explicit lower bounds for the critical temperature in units of the square of the hopping, an open set of parameters, and more. Our proof gives no such numbers. It is simpler, because apart from the exact data of one ring (Appendix~\ref{app:ring}) the electrons enter only through constants that need not be known, see Section~\ref{sec:strategy}. The only other sharp number is a bound for an integral in the effective spin model (Appendix~\ref{app:integrals}).

\subsection{Flux quantization}\label{sec:introflux}
Now let $d=3$ and $h=0$, and consider the same Hubbard models on the torus with $N=L^3$ cells. A flux $\theta$ through the torus gives an electron that goes once around the torus in the direction $-e_1$ the phase $e^{\mathrm i\theta}$. (The sign of $\theta$ plays no role in the results.) So $\theta=2\pi$ is the flux $hc/e$, and $\theta=\pi$ is the flux $hc/2e$. We distribute this phase evenly over the bonds, that is, we take $A_x=\theta/L$ for all $x$:
\begin{equation}\label{eq:fluxH}
 H(\theta)=\sum_xH_x+t'\sum_xK_{\{x,x+e_1\}}(\theta/L)+t'\sum_{j=2}^3\sum_xK_{\{x,x+e_j\}} ,
\end{equation}
with the hopping operators \eqref{eq:Kb}. Let $F(\theta)$ be the free energy of $H(\theta)$ at the temperature $T$, and for $T=0$ the lowest eigenvalue. Let $\dist(\theta,\pi\Z)$ be the distance from $\theta$ to the nearest multiple of $\pi$.

\begin{theorem}[Flux quantization in units of $hc/2e$]\label{thm:flux}
Let $d=3$ and $U=2$, and let $m$ and $t_2$ be as in Theorem~\ref{thm:meissner}. There are numbers $t'_*,\vartheta_0,c>0$ and $C,L_*<\infty$ such that for all $0<t'\le t'_*$, all $\nu$ in the interval \eqref{eq:nuinterval}, which depends on $t'$, all $0\le T\le\vartheta_0(t')^2$, all even $L\ge L_*$ and all $\theta\in\R$:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item The free energy has the period $hc/2e$ up to an exponentially small error,
\begin{equation}\label{eq:periodpi}
 \abs{F(\theta+\pi)-F(\theta)}\le C(t')^2e^{-cL} .
\end{equation}
\item Between the multiples of $hc/2e$ there are barriers that grow with the size of the torus,
\begin{equation}\label{eq:fluxbarrier}
 c\,(t')^2L\,\dist(\theta,\pi\Z)^2-\delta_L\ \le\ F(\theta)-F(0)\ \le\ C(t')^2L\,\dist(\theta,\pi\Z)^2+C(t')^2e^{-cL} .
\end{equation}
Here
\begin{equation}\label{eq:errorL}
 \delta_L=C(t')^2e^{-cL}\ \text{ if }\ T\ge(t')^2/L^3,\qquad\text{and}\qquad\delta_L=C(t')^2/L^3\ \text{ if }\ 0\le T<(t')^2/L^3 .
\end{equation}
\end{enumerate}
\end{theorem}

By Theorem~\ref{thm:domination} $F(0)$ is the exact minimum of $F$. The value $F(\pi)$ lies above it by at most $C(t')^2e^{-cL}$. At the flux $\pi/2$ in the middle between the two, $F$ is larger by an amount of the order $(t')^2L$, which goes to infinity. So for large $L$ the function $(F(\theta)-F(0))/(t')^2L$ is of the order $\dist(\theta,\pi\Z)^2$, and its minima approach the multiples of $hc/2e$. (We do not claim that $F$ has a local minimum exactly at $\pi$ in a finite volume.) Part (a) alone does not need the superconductor. It is also true for a normal state of pairs, in which there is no barrier. The two parts, together with the order of the pairs in Theorem~\ref{thm:main}, describe the behavior that one expects of a coherent state of pairs with the charge $2e$: the free energy prefers the multiples of $hc/2e$ by an amount that grows with the size.

\subsection{How the proof works}\label{sec:strategy}
\emph{Reflection positivity} holds here for the electrons themselves. Lieb \cite{Lieb94} observed that the hopping of electrons through a plane is reflection positive if the reflection exchanges particles and holes, and if the flux is $\pi$. In our models the mirror image of a cell of one color is a cell of the other color. So we can dope the cells with holes and with electrons, and keep the reflection positivity.

\emph{Twists and pairs together.} Expand $e^{-\beta H}$ in the hops through a plane. The weight of the left half is then a function of the list of these hops, and so is the weight of the right half. A twist multiplies such a function by a phase for each hop, and this is a unitary operator. A term with two electrons that cross the plane on the same bond has the form (pair)$\,\times\,$(mirror image of the pair), and a source for pairs that is spread over a short window of imaginary time acts on these functions as the annihilation operator of a pair of fermions, which is bounded. So a twist and a source of pairs are dominated \emph{together} (Theorem~\ref{thm:domination}). The bound for the source alone is Gaussian domination. It gives an infrared bound for pairs, although the Hamiltonian contains only the hopping of single electrons. This idea is the heart of \cite{Cao}, and we follow the strategy of that paper also in the choice of the cells, in the infrared bound and in the reduction to a spin model. Our version works in continuous time and with one bounded operator. Also the way to the stiffness without a field is Cao's: if a flux $\theta$ through the torus acts on one plane only, then the quotient of the partition functions with and without the flux is the mean value of $e^{\mathrm i\theta n}$, where the net number $n$ of electrons that cross the plane has a \emph{positive} probability law.

\emph{From one scale to all scales.} The bound for the sources is of the order $(t')^{-2}$, and the double commutator of the pair field has a mean value of the order $(t')^2$. In the infrared bound the square roots of the two are multiplied, and the powers of $t'$ cancel, as in \cite{Cao}. So the total weight of the fluctuations with momenta $0<|k|<\delta$ is at most $C(\delta^{d-1}+\vartheta\delta^{d-2})+Ct'$ with $\vartheta=T/(t')^2$, uniformly in the volume, for $d=3$, and for $d=2$ at $T=0$. We can first fix a small $\delta$ and then make $t'$ small. The total weight of all momenta $|k|<\delta$, including $k=0$, is at least the weight with a smooth cutoff, and for fixed $\delta$ this depends up to a small error only on correlations over a bounded distance. For $t'\to0$ these correlations are those of an effective spin model. This model is close to the XY model, whose order is known \cite{DLS,KLSxy}, and Section~\ref{sec:orderxy} extends this to what we need. The difference is the weight at $k=0$, and this is the long-range order. \emph{So the effective model is needed only at one fixed scale.} We combine many rings into one cell for one purpose only: this makes the effective model close to the XY model. (For one ring per cell the interaction $K_z$ of the densities of the pairs in the effective model is stronger than their hopping, $K_z/2u=1.22\ldots$, and this favors a density wave. Cao proved this for one ring and all $U$ at which the holes bind \cite[Theorem~1]{Cao}.)

\emph{Flux quantization.} The proof has three parts. (i) \emph{The period $hc/2e$} comes from the energy that a cell with an odd number of electrons costs. We expand in the hops between the cells. The cells with an odd number of electrons and the hops then form closed loops in space and imaginary time, and a flux $\pi$ changes only the sign of the loops that go around the torus an odd number of times. The weight of such a loop is exponentially small. (ii) \emph{The upper bound} is a variational estimate. It also shows that the flux changes the energy per cell very little, so the pairs have a fixed weight at small wave vectors for every flux. (iii) \emph{The lower bound} says that at a flux far from $\pi\Z$ a state can have pairs at small wave vectors only if it costs a free energy of the order $(t')^2L$. A pair has two charges. So a pair field with the wave vector $2\pi j/L$ along $e_1$ is twisted by the angle $2(\pi j-\theta)/L$ from cell to cell, and for some integer $j$ this twist vanishes only if $\theta\in\pi\Z$. To make this quantitative we put sources of pairs on \emph{a few lines} parallel to $e_1$. Reflections at planes parallel to $e_1$ do not change the flux, and they cut none of these lines. So the chessboard argument shows that sources on $n$ of the $L^2$ lines are dominated up to a factor that contains only the fraction $n/L^2$ of the free energy of the flux. On the other hand the pairs at small wave vectors gain a definite amount from such sources.

\subsection{Related work and limits}\label{sec:related}
The mechanism that binds the holes is not ours. The only interaction on a ring of four sites is repulsive. Nevertheless, if $0<U<4.58$, two rings have a lower energy with both holes on the same ring than with one hole on each. The binding of pairs in small clusters with a repulsion was studied by White, Chakravarty, Gelfand and Kivelson \cite{WCGK}, and by Chakravarty, Gelfand and Kivelson \cite{CGK} for larger molecules. Tsai and Kivelson \cite{TK} and Yao, Tsai and Kivelson \cite{YTK} proposed weakly coupled rings of four sites as a system in which superconductivity from repulsion \cite{KL} can be controlled.

That off-diagonal long-range order and the Meissner effect belong together is an old idea. Sewell \cite{Sewell} and Nieh, Su and Zhao \cite{NSZ} showed that a state with long-range order cannot carry a uniform magnetic field, under assumptions on its homogeneity and its covariance under magnetic translations, in the setting of continuous translations. This is a statement on the compatibility of a state with a field. The response of the free energy to a field is a different question. For BCS-like models, in which the pairing interaction is a part of the Hamiltonian, Bru and de Siqueira Pedra \cite{BruPedra} proved that there are superconducting states of minimal magnetic free energy whose surface currents cancel the field in the bulk. For the Bose--Hubbard model with a repulsion of any strength D'Ambrosio \cite{DAmbrosio} proved in December 2026, with a comparison of two copies due to Misaki \cite{Misaki}, that condensation implies a positive lower bound for the response at all transverse wave vectors. In the representation by two copies the matrix elements of the hopping are not negative, and this is not available for electrons.

That the free energy has the period $hc/e$ for every system of electrons is due to Byers and Yang \cite{ByersYang}, who also described the parabolas at the distance $hc/2e$ for paired electrons. The arguments of Sewell and of Nieh, Su and Zhao lead from order to the possible values of the flux. For local Hamiltonians with a spin gap and a unique ground state, a singlet, Hastings \cite{Hastings} constructed a state at the flux $hc/2e$ whose energy differs from the ground state energy without flux only by an exponentially small amount. For some models with flat bands in one dimension the period $hc/2e$ is exact \cite{Tovmasyan}. Callegari, Cini, Perfetto and Stefanucci \cite{Callegari} found flux quantization in units of $hc/2e$ numerically in small rings of repulsive Hubbard clusters. We do not know an earlier proof, for a Hamiltonian of electrons in which only single electrons hop and all interactions are repulsive, that the free energy has barriers between the multiples of $hc/2e$ that grow with the size.

For the half-filled repulsive Hubbard model on a bipartite graph with particle-hole symmetric energies of the sites there is no superconductivity \cite{Fauseweh}. This does not contradict our theorems: our energies alternate and break this symmetry, although the mean density is still one electron per site. For electrons with an attraction, long-range order of pairs in the ground state is known at half filling \cite{Tian,ShenQiu}.

\emph{What the results do not say.} The theorems hold for the crystals described above and not for the Hubbard model on the square lattice with equal hopping amplitudes. They say nothing about copper oxides, and give no value for a critical temperature or for the numbers $t_2$ and $t'$. The flux $\pi$ of the hopping between the cells and the alternating energies of the sites are special. All proofs except the one for the period $hc/2e$ (Section~\ref{sec:loops}) need them. The cells are large: the condition $\Delta\le\frac1{25}$ that we use for the effective model is reached with $m=32$ rings, that is $128$ sites per cell. We have not optimized this number. The Meissner effect is proved here as a statement on the static linear response, for potentials along a lattice axis. There is no dynamical magnetic field in our models, and we do not treat strong fields and vortices. The theorem on flux quantization compares equilibrium states at different values of an external flux. It says nothing about the time after which a current in a ring decays.

\emph{What is taken from Cao's work, and what is new.} From \cite{Cao} we take the strategy for the order of the pairs and for the stiffness: the domination of twists and sources of pairs together (Section~\ref{sec:domination}), the way from the order to the stiffness in a field and without a field (Sections~\ref{sec:stiffness} and~\ref{sec:nofield}), cells that are mirror images of each other, with energies of the sites that alternate, and the analysis of one ring (Section~\ref{sec:cell}), the infrared bound for pairs (Section~\ref{sec:infrared}), and the reduction to a spin model (Section~\ref{sec:effective}), and he also has the step from the order to an order parameter in a small field (Section~\ref{sec:field}). Two devices in Section~\ref{sec:barrier}, the positive law for a flux on one plane and the comparison of two trial states, are his as well. New are the inequality for every transverse wave vector (Section~\ref{sec:transverse}), the models in which an electron hops from cell to cell only between equivalent sites (Sections~\ref{sec:modeldef} and~\ref{sec:cell}), the proof of the order with the effective model at one fixed length scale only (Section~\ref{sec:orderxy}), the proof that single electrons do not wind around the torus (Section~\ref{sec:loops}), and the lower bound for the free energy at every finite flux (Section~\ref{sec:barrier}).

\emph{Organization.} Section~\ref{sec:model} contains the class $\mathfrak C$ and its reflection positivity, Section~\ref{sec:domination} the domination of twists and pair sources, and Section~\ref{sec:response} the proofs of Theorems~\ref{thm:transverse} and~\ref{thm:stiffness}. The other sections are on the Hubbard models: the states of one cell (Section~\ref{sec:cell}), the infrared bound (Section~\ref{sec:infrared}), the effective model (Section~\ref{sec:effective}) and its order at one fixed scale (Section~\ref{sec:orderxy}). Theorems~\ref{thm:meissner} and~\ref{thm:main} are proved in Section~\ref{sec:final}. The last three sections contain the proof of Theorem~\ref{thm:flux}: the upper bound and the pairs in the presence of a flux (Section~\ref{sec:flux}), the period (Section~\ref{sec:loops}) and the barrier (Section~\ref{sec:barrier}).

\section{The models and their mirror symmetry}\label{sec:model}

\subsection{Lattice, cells and Hamiltonian}\label{sec:class}
Let $d\ge2$, let $L\ge4$ be even and let $\Lambda=(\Z/L\Z)^d$, with $N=L^d$ points. We call the points $x\in\Lambda$ \emph{cells}, and we write $\varepsilon_x=(-1)^{x_1+\dots+x_d}$ for the parity of a cell. The sites of a cell are the elements of a finite set $\cC$, and each site $i\in\cC$ has a sign $\kappa_i=\pm1$. There are two kinds of electrons, $\sigma\in\{\uparrow,\downarrow\}$, with annihilation operators $c_{xi\sigma}$, and $n_{xi\sigma}=c^\dagger_{xi\sigma}c_{xi\sigma}$, $n_{xi}=n_{xi\uparrow}+n_{xi\downarrow}$.

\emph{The cells.} Let $\mathfrak h$ be a self-adjoint polynomial in the operators $c_{i\sigma},c^\dagger_{i\sigma}$ of one cell, with real coefficients and with equally many annihilation and creation operators in each term. For even cells, $\varepsilon_x=1$, let $H_x$ be the copy of $\mathfrak h$ in the cell $x$. For odd cells let $H_x$ be its image under the exchange of particles and holes, that is, the operator that we get from $\mathfrak h$ if we replace $c_{i\sigma}$ by $\kappa_ic^\dagger_{xi\sigma}$ and $c^\dagger_{i\sigma}$ by $\kappa_ic_{xi\sigma}$.

\emph{The hopping between the cells.} For a bond $b=\{x,y\}$ with $y=x+e_j$ let
\begin{equation}\label{eq:Kb}
 K_b(A)=s_b\sum_{i\in\cC}\kappa_i\sum_\sigma\big(e^{\mathrm i A}c^\dagger_{xi\sigma}c_{yi\sigma}+e^{-\mathrm i A}c^\dagger_{yi\sigma}c_{xi\sigma}\big),\qquad K_b=K_b(0).
\end{equation}
An electron hops from a cell to a neighboring one only between equivalent sites. The numbers $s_b=\pm1$ are fixed signs,
\begin{equation}\label{eq:signs}
 s_{\{x,x+e_j\}}=(-1)^{x_1+\dots+x_{j-1}+(L/2-1)\delta(x_j,L-1)}\qquad(0\le x_l\le L-1),
\end{equation}
with $\delta(x_j,L-1)=1$ for the bonds from $x_j=L-1$ to $x_j=0$ (the \emph{seam}), and $0$ for all others. The product of the signs around each square of four cells is $-1$, and along each straight closed path of length $L$ it is $(-1)^{L/2-1}$. Both properties are needed.

\emph{The pair field.} Let $f=(f_{ij})_{i,j\in\cC}$ be real numbers, not all zero, with $f_{ij}=0$ if $\kappa_i\kappa_j=1$. We put
\begin{equation}\label{eq:pairgeneral}
 \Phi_x=\varepsilon_x\sum_{i,j}f_{ij}\,\big(c_{xi\uparrow}c_{xj\downarrow}+(c_{xi\uparrow}c_{xj\downarrow})^\dagger\big).
\end{equation}

\emph{The Hamiltonian.} For $t'>0$, $h\ge0$ and real numbers $A_x$, $x\in\Lambda$, let
\begin{equation}\label{eq:H}
 H(A,h)=\sum_{x\in\Lambda}H_x+t'\sum_{x\in\Lambda}K_{\{x,x+e_1\}}(A_x)+t'\sum_{j=2}^d\sum_{x\in\Lambda}K_{\{x,x+e_j\}}-h\sum_{x\in\Lambda}\Phi_x ,
\end{equation}
and $H=H(0,0)$. The \emph{class} $\mathfrak C$ consists of all systems of this kind, that is, of all choices of $d$, $\cC$, $\kappa$, $\mathfrak h$ and $f$. When we say that a constant does not depend on $t'$ and $h$, these data are fixed. We consider all numbers of electrons at once. For $0<\beta<\infty$ let
\[
 Z(A,h)=\Tr e^{-\beta H(A,h)},\qquad F(A)=-\frac1\beta\log Z(A,h),
\]
with the trace over the whole Fock space, and let $\langle\,\cdot\,\rangle$ be the Gibbs state for $A=0$. For $\beta\to\infty$ on a given torus it converges to the mean over the ground states.

\begin{lemma}[Particles and holes]\label{lem:ph}
For each direction $e\in\{e_1,\dots,e_d\}$ there is a unitary $W$ with $Wc_{xi\sigma}W^{-1}=\mathrm i\,\kappa_i\,s'_x\,c^\dagger_{x+e,i\sigma}$ for suitable signs $s'_x=\pm1$, such that $WH(A,h)W^{-1}=H(A',h)$ with $A'_{x+e}=-A_x$. In particular, for $A=0$ and $h=0$ the mean number of electrons per site, averaged over all cells, is one at every temperature.
\end{lemma}
\begin{proof}
On operators that conserve the number of electrons in each cell, the factors $\mathrm i$ and $s'_x$ drop out. The exchange of particles and holes with the signs $\kappa_i$, applied twice, is the identity. So $W$ maps the operators $H_x$ to $H_{x+e}$, for all choices of the signs $s'_x$. A term $e^{\mathrm i A_x}c^\dagger_{xi\sigma}c_{yi\sigma}$ with $y=x+e_j$ goes to
\[
 e^{\mathrm i A_x}s'_xs'_y\,c_{x+e,i\sigma}c^\dagger_{y+e,i\sigma}=-e^{\mathrm i A_x}s'_xs'_y\,c^\dagger_{y+e,i\sigma}c_{x+e,i\sigma} .
\]
This is a term of the translated bond, with the phase $-A_x$. The product of the numbers $-s_{b}s_{b+e}$ is $1$ around each square of four cells and along each straight closed path of length $L$, because the product of the $s_b$ is the same for all squares, and for all such paths. So there are signs $s'_x$ with $-s_{b}s_{b+e}=s'_xs'_y$ for all $b=\{x,y\}$. Finally, for $\kappa_i\kappa_j=-1$
\[
 W\,c_{xi\uparrow}c_{xj\downarrow}W^{-1}=\mathrm i^2\kappa_i\kappa_j\,c^\dagger_{x+e,i\uparrow}c^\dagger_{x+e,j\downarrow}=c^\dagger_{x+e,i\uparrow}c^\dagger_{x+e,j\downarrow}=-\big(c_{x+e,i\uparrow}c_{x+e,j\downarrow}\big)^\dagger ,
\]
and $\varepsilon_{x+e}=-\varepsilon_x$. So $W\Phi_xW^{-1}=\Phi_{x+e}$. The last statement follows, since $n_{xi}-1$ goes to $-(n_{x+e,i}-1)$.
\end{proof}

\subsection{Reflections}\label{sec:mirror}
Fix a direction and two parallel planes that cut the torus into two halves $\Lambda_{\rm L}$ and $\Lambda_{\rm R}$ with $L/2$ layers of cells each. The planes lie between two layers, they cut bonds and no cells. Let $x\mapsto\theta x$ be the reflection, which exchanges the halves. It changes the parity, $\varepsilon_{\theta x}=-\varepsilon_x$. For a bond $b=\{x,y\}$ let $\bar b=\{\theta x,\theta y\}$. The bonds that are cut by the planes are exactly the pairs $\{x,\theta x\}$ of neighbors, one for each $x$ in the first and in the last layer of $\Lambda_{\rm L}$. (Here we use $L\ge4$.)

A map $\Theta$ from the operators of $\Lambda_{\rm L}$ to those of $\Lambda_{\rm R}$ is given by signs $\tau_x=\pm1$, $x\in\Lambda_{\rm L}$: it is antilinear and multiplicative, $\Theta(A^\dagger)=\Theta(A)^\dagger$, and
\begin{equation}\label{eq:Thetadef}
 \Theta(c_{xi\sigma})=\mathrm i\,\tau_x\kappa_i\,c^\dagger_{\theta x,i\sigma} .
\end{equation}
Since $\Theta(c)\Theta(c^\dagger)+\Theta(c^\dagger)\Theta(c)=1$, and in the same way for the other relations, $\Theta$ preserves the canonical anticommutation relations, so it is well defined.

\begin{lemma}[Mirror symmetry of the Hamiltonian]\label{lem:mirror}
For each pair of planes there are signs $\tau_x$ such that
\begin{enumerate}[label=(R\arabic*),leftmargin=2.6em]
\item $\Theta(H_x)=H_{\theta x}$ and $\Theta(\Phi_x)=\Phi_{\theta x}$ for all $x\in\Lambda_{\rm L}$,
\item $\Theta(K_b(A))=K_{\bar b}(\bar A)$ for all bonds $b$ inside of $\Lambda_{\rm L}$ and all real $A$, with $\bar A=-A$ if $b$ is perpendicular to the planes, and $\bar A=A$ if $b$ is parallel to the planes,
\item $\tau_x=s_b$ if $b=\{x,\theta x\}$ is a bond that is cut.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{(R1) holds for all signs $\tau_x$.} In a term of $\mathfrak h$ with $n$ annihilation and $n$ creation operators the factors $\mathrm i^n(-\mathrm i)^n$ and $\tau_x^{2n}$ are $1$. So on the operators $H_x$ the map $\Theta$ is the exchange of particles and holes with the signs $\kappa_i$, which exchanges the cells of the two parities. If $\kappa_i\kappa_j=-1$, then $\Theta(c_{xi\uparrow}c_{xj\downarrow})=-\kappa_i\kappa_j\,c^\dagger_{\theta x,i\uparrow}c^\dagger_{\theta x,j\downarrow}=c^\dagger_{\theta x,i\uparrow}c^\dagger_{\theta x,j\downarrow}$, that is,
\begin{equation}\label{eq:pairmirror}
 \Theta(c_{xi\uparrow}c_{xj\downarrow})=-\big(c_{\theta x,i\uparrow}c_{\theta x,j\downarrow}\big)^\dagger .
\end{equation}
The signs $\tau_x$ have dropped out. Since $\varepsilon_{\theta x}=-\varepsilon_x$, we get $\Theta(\Phi_x)=\Phi_{\theta x}$.

\emph{(R2) and (R3) as a condition on the signs.} For a bond $b=\{x,y\}$ inside of $\Lambda_{\rm L}$, $y=x+e_j$,
\[
 \Theta\big(e^{\mathrm i A}c^\dagger_{xi\sigma}c_{yi\sigma}\big)=e^{-\mathrm i A}\tau_x\tau_y\,c_{\theta x,i\sigma}c^\dagger_{\theta y,i\sigma}=-\tau_x\tau_y\,e^{-\mathrm i A}\,c^\dagger_{\theta y,i\sigma}c_{\theta x,i\sigma} .
\]
Together with the adjoint term this is the hopping on $\bar b$ with the phase $e^{\mathrm i A}$ for $c^\dagger_{\theta x}c_{\theta y}$. If $b$ is parallel to the planes, then $\theta y=\theta x+e_j$, and the phase of $\bar b$ is $A$. If $b$ is perpendicular to the planes, then $\theta x=\theta y+e_j$, and the phase of $\bar b$ is $-A$. So $\Theta(K_b(A))=-\tau_x\tau_ys_bs_{\bar b}K_{\bar b}(\bar A)$, and (R2) says
\begin{equation}\label{eq:taucondition}
 \tau_x\tau_y=-s_b\,s_{\bar b}\qquad(b=\{x,y\}\ \text{inside of}\ \Lambda_{\rm L}).
\end{equation}
On the connected graph $\Lambda_{\rm L}$ there are such signs if and only if the product of the numbers $-s_bs_{\bar b}$ along each closed path is $1$. It is enough to consider the squares and the straight closed paths of length $L$ in the directions parallel to the planes, since these generate all closed paths of $\Lambda_{\rm L}$ modulo $2$.

By \eqref{eq:signs} the product of the four signs $s_b$ around each square of $\Lambda$ is $-1$. (In a square in the directions $e_j$ and $e_l$, $j<l$, the two bonds in the direction $e_j$ have equal signs, and the two bonds in the direction $e_l$ have opposite signs. At the seam two of the four signs are multiplied by the same number, and $L$ is even.) So for a square in $\Lambda_{\rm L}$ the product in question is $(-1)^4(-1)(-1)=1$. The product of the $s_b$ along a straight closed path of length $L$ is $(-1)^{L/2-1}$ for every such path, and we get $(-1)^L\big((-1)^{L/2-1}\big)^2=1$.

So $\tau$ exists, and it is unique up to a common sign. It remains to see that (R3) holds for a suitable choice of this sign. Let $x,y$ be neighbors in the first layer of $\Lambda_{\rm L}$, $b=\{x,y\}$, and let $a_x=\{x,\theta x\}$ and $a_y=\{y,\theta y\}$ be the cut bonds. The four bonds $b,a_y,\bar b,a_x$ form a square, so $s_{a_x}s_{a_y}=-s_bs_{\bar b}=\tau_x\tau_y$. Hence $\tau_xs_{a_x}$ is constant on the first layer, and also on the last one. Now let $x$ be in the first layer and $y$ the cell in the last layer that is reached from $x$ by the straight path $b_1,\dots,b_{L/2-1}$ in $\Lambda_{\rm L}$. The bonds $b_l$, $\bar b_l$, $a_x$, $a_y$ form a straight closed path of length $L$. So
\[
 \tau_x\tau_y=\prod_l(-s_{b_l}s_{\bar b_l})=(-1)^{L/2-1}\cdot(-1)^{L/2-1}s_{a_x}s_{a_y}=s_{a_x}s_{a_y} .
\]
So $\tau_xs_{a_x}$ has the same value on both layers, and we choose the common sign such that this value is $1$.
\end{proof}

The reflection exchanges cells with few holes and cells with few additional electrons. \emph{This is why neighboring cells must be mirror images of each other.} The signs \eqref{eq:signs} are those of the flux $\pi$, for which Lieb \cite{Lieb94} found the reflection positivity of the hopping of electrons, see also \cite{MN96}. Cells with alternating energies of the sites and this kind of reflection are already in Cao's Model~S \cite{Cao}.

\subsection{The Hubbard models of this paper}\label{sec:modeldef}
In all sections on the Hubbard models, from Section~\ref{sec:cell} on, a cell consists of $m$ rings of four sites. Its sites are the elements $i=(r,a)$ of
\[
 \cC=(\Z/4\Z)\times\{1,\dots,m\},\qquad m\ge4\text{ even},\qquad\kappa_{(r,a)}=(-1)^{r+a}.
\]
Inside a cell there is a hopping $1$ between $(r,a)$ and $(r+1,a)$ (the bonds of the ring $a$), and a hopping $t_2>0$ between $(r,a)$ and $(r,a+1)$, with $a$ counted modulo $m$. So the rings of a cell form a cycle. We write $\tau_{ij}\in\{0,1,t_2\}$ for these numbers. If $\tau_{ij}\ne0$, then $\kappa_i\kappa_j=-1$. The Hamiltonian of a cell is
\begin{equation}\label{eq:Hx}
 H_x=-\sum_{\{i,j\}\subset\cC}\tau_{ij}\sum_\sigma\big(c^\dagger_{xi\sigma}c_{xj\sigma}+c^\dagger_{xj\sigma}c_{xi\sigma}\big)+U\sum_{i\in\cC}\big(n_{xi\uparrow}-\tfrac12\big)\big(n_{xi\downarrow}-\tfrac12\big)-\varepsilon_x\,\nu\sum_{i\in\cC}(n_{xi}-1)
\end{equation}
with $U>0$ and $\nu\in\R$. This belongs to the class $\mathfrak C$: the exchange of particles and holes with the signs $\kappa_i$ leaves the hopping unchanged, because $\kappa_i\kappa_j=-1$ on its bonds, it leaves the repulsion unchanged, and it changes the sign of $n_{xi}-1$.

The only interaction is the repulsion $U$ of two electrons at the same site, because $U(n_\uparrow-\frac12)(n_\downarrow-\frac12)=Un_\uparrow n_\downarrow-\frac U2(n_\uparrow+n_\downarrow)+\frac U4$. All other terms are hopping amplitudes and energies of the sites. The energy of a site is $-\frac U2-\varepsilon_x\nu$, \emph{it alternates from cell to cell}. All hopping amplitudes are real for $A=0$, and the boundary conditions are periodic if $L/2$ is odd and antiperiodic if $L/2$ is even. The numbers $f_{ij}$ of the pair field are those of Corollary~\ref{cor:amplitude}.

\section{Domination for a vector potential and a source of pairs}\label{sec:domination}

Infrared bounds need a source that reflection positivity can treat as a square. In the class $\mathfrak C$ only single electrons
hop from cell to cell, so the Hamiltonian contains no term that is quadratic in the pair fields. In this section we show that
sources of pairs are dominated nevertheless, together with a vector potential on the bonds. The reason is that two hops of single
electrons through a plane already contain a pair on each side. Such bounds are due to Cao \cite{Cao}, for pairs of two electrons in the same
orbital. His Master Theorem~A is the domination of sources of pairs together with the infrared bound that follows from it. In the proof of his Master Theorem~B, which is the positive stiffness without a field, twists and sources on the bonds of one direction are dominated together, with phases that may be different for each bond. His proof uses discrete time and an exterior algebra. We work in continuous time, in the
Fock space of the hops, and with pairs of electrons at two different sites, which is what a hopping between equivalent sites needs.

Throughout, $L\ge4$ is even, $\mathcal B$ is the set of the $dN$ bonds $b=(x,x+e)$, and $0<t'\le1$.

\subsection{The sources}

\paragraph{The Hamiltonian.} We fix a system of the class $\mathfrak C$. In this section the vector potential $A=(A_b)$ may be a real number for \emph{each} bond, in all directions. With $K_b(\cdot)$ from \eqref{eq:Kb} and a real number $h$ let
\begin{equation}\label{eq:KA}
 H_h(A)=H^0_h+t'\sum_bK_b(A_b),\qquad H^0_h=\sum_x(H_x-h\,\Phi_x).
\end{equation}
If $A$ is zero on all bonds that are not in the direction $e_1$, this is the operator $H(A,h)$ of \eqref{eq:H}.

\paragraph{Time ordering.} Imaginary time $[0,\beta]$, $\beta=N_{\rm w}s$, is a circle that is cut into $N_{\rm w}\ge2$ windows $w$ of length $s$. Let $O_1,\dots,O_n$ be operators,
each of them even or odd in the fermions, and let $t_1,\dots,t_n\in(0,\beta)$ be distinct. Let $\pi$ order the times, $t_{\pi(1)}>\dots>t_{\pi(n)}$. We set
\begin{equation}\label{eq:T}
 \mathcal T[O_1(t_1)\cdots O_n(t_n)]
 =\epsilon\;e^{-(\beta-t_{\pi(1)})H^0_h}O_{\pi(1)}e^{-(t_{\pi(1)}-t_{\pi(2)})H^0_h}O_{\pi(2)}\cdots O_{\pi(n)}e^{-t_{\pi(n)}H^0_h},
\end{equation}
where $\epsilon=\pm1$ is the sign of the permutation of the \emph{odd} operators. Inside of $\mathcal T$ even symbols commute
with everything and odd symbols anticommute with each other.

\paragraph{Pairs.} Let $f=(f_{ij})_{i,j\in\cC}$ be a real matrix with $f_{ij}=0$ unless $\kappa_i\kappa_j=-1$, as in \eqref{eq:pairgeneral}, and let $\|f\|_1$ be the sum of its
singular values. For a cell $x$, a window $w$ and $\gamma\in\R$ we define
\begin{equation}\label{eq:p}
 p^\gamma_{x,w}=\varepsilon_x\int_w\!dt_1\int_w\!dt_2\sum_{i,j}f_{ij}\Bigl[e^{\mathrm i\gamma}c_{xi\uparrow}(t_1)c_{xj\downarrow}(t_2)-e^{-\mathrm i\gamma}c^\dagger_{xi\uparrow}(t_1)c^\dagger_{xj\downarrow}(t_2)\Bigr],
\end{equation}
always read inside of $\mathcal T$. For $\gamma=0$ this is the field $\Phi_x$ with its two operators spread independently over the window, and we write $p_{x,w}=p^0_{x,w}$. The \emph{source} on the bond $b=(x,y)$ in the
window $w$ is
\begin{equation}\label{eq:s}
 S_{bw}=p^{\gamma-A_b}_{x,w}-p^{\gamma+A_b}_{y,w}.
\end{equation}
For real numbers $\varphi=(\varphi_{bw})$, fixed $\gamma$ and $h$, and $B>0$ let
\begin{equation}\label{eq:Zphi}
 Z[A,\varphi]=\Tr\,\mathcal T\Bigl[\exp\Bigl(-t'\sum_b\int_0^\beta K_b(A_b)(t)\,dt\Bigr)\prod_{b,w}\bigl(\cos\varphi_{bw}+B^{-1}\sin\varphi_{bw}\,S_{bw}\bigr)\Bigr].
\end{equation}
The exponential stands for its power series. By Dyson's formula $Z[A,0]=\Tr e^{-\beta H_h(A)}$. All factors are even, so their order does not matter.

\begin{theorem}[Domination]\label{thm:domination}
Let $B=2s\|f\|_1/t'$. Then $|Z[A,\varphi]|\le Z[0,0]=\Tr e^{-\beta H_h(0)}$ for all real $A$, $\varphi$, $\gamma$ and $h$.
\end{theorem}

\subsection{Proof of Theorem \ref{thm:domination}}

\paragraph{Step 1: reflection.} Cut the torus by two antipodal planes that cut bonds, into halves $\Lambda_{\rm L}$ and $\Lambda_{\rm R}$. Let $x\mapsto\theta x$ be the
reflection, and $\partial$ the set of the cut bonds. Each of them joins some $x\in\Lambda_{\rm L}$ to $\theta x\in\Lambda_{\rm R}$. Let $\Theta$ be the
antilinear multiplicative map \eqref{eq:Thetadef} with the signs $\tau_x$ and the properties (R1), (R2), (R3) of Lemma~\ref{lem:mirror}.
It preserves parity, and $\Tr_{{\rm R}}\Theta(O)=\overline{\Tr_{{\rm L}}O}$. It does not reverse the
order of products, so it respects $\mathcal T$.

\emph{Pairs.} As in \eqref{eq:pairmirror}, $\Theta(c_{xi\uparrow}c_{xj\downarrow})=c^\dagger_{\theta x,i\uparrow}c^\dagger_{\theta x,j\downarrow}$ and
$\Theta(c^\dagger_{xi\uparrow}c^\dagger_{xj\downarrow})=c_{\theta x,i\uparrow}c_{\theta x,j\downarrow}$ if $f_{ij}\ne0$. With $\varepsilon_{\theta x}=-\varepsilon_x$ and the antilinearity,
\begin{equation}\label{eq:Thetap}
 \Theta(p^\gamma_{x,w})=p^\gamma_{\theta x,w}
\end{equation}
for every $x$, for all $\gamma$, and for every choice of the planes.

\emph{Bonds inside of $\Lambda_{\rm L}$.} Let $b=(x,y)$ lie inside of $\Lambda_{\rm L}$, and let $\bar b$ be the bond that joins $\theta x$ and $\theta y$. If $b$ is perpendicular to the planes, then $\bar b=(\theta y,\theta x)$, otherwise $\bar b=(\theta x,\theta y)$. So (R2) and \eqref{eq:Thetap} say
\begin{equation}\label{eq:mirrorA}
 \Theta(K_b(A_b))=K_{\bar b}(\bar A_{\bar b}),\quad\Theta(S_{bw})=\pm\bar S_{\bar bw},\qquad \bar A_{\bar b}=\pm A_b,\quad\bar\varphi_{\bar bw}=\pm\varphi_{bw},
\end{equation}
where $\bar S$ is the source for $\bar A$, with the lower sign for bonds perpendicular to the planes and the upper sign for bonds parallel to them. So $\Theta$ maps the factor of $b$ in \eqref{eq:Zphi} for $(A,\varphi)$ to the factor of $\bar b$ for $(\bar A,\bar\varphi)$.

\emph{Cut bonds.} Let $b\in\partial$ join $x\in\Lambda_{\rm L}$ and $\theta x$. Put $o_b=1$ if $b=(x,\theta x)$ and $o_b=-1$ if $b=(\theta x,x)$.
From \eqref{eq:Thetadef}, $c_{\theta x,i\sigma}=\mathrm i\tau_x\kappa_i\Theta(c^\dagger_{xi\sigma})$ and $c^\dagger_{\theta x,i\sigma}=-\mathrm i\tau_x\kappa_i\Theta(c_{xi\sigma})$.
With (R3), $\kappa_i^2=1$ and $c^\dagger_{\theta x,i\sigma}c_{xi\sigma}=-c_{xi\sigma}c^\dagger_{\theta x,i\sigma}$ we get
\begin{equation}\label{eq:Kcut}
 K_b(A_b)=\mathrm i\sum_{i,\sigma}\Bigl(e^{\mathrm io_bA_b}\,c^\dagger_{xi\sigma}\Theta(c^\dagger_{xi\sigma})+e^{-\mathrm io_bA_b}\,c_{xi\sigma}\Theta(c_{xi\sigma})\Bigr).
\end{equation}
Both kinds of terms have the same factor $\mathrm i$. We did not use that the number of particles is conserved, and the field $h$ and the sources do not conserve it.

\paragraph{Step 2: factorization.} An \emph{event} is a tuple $\eta=(t,b,i,\sigma,\sharp)$ with a time $t\in(0,\beta)$, a cut bond $b\in\partial$, and $\sharp\in\{\dagger,\cdot\}$. It stands for the term with $c^\sharp_{xi\sigma}$ in \eqref{eq:Kcut} at the time $t$, where $x\in\Lambda_{\rm L}$ is the left end of $b$.
A \emph{configuration} $\omega$ is a finite set of events with distinct times, and $\int d\omega\,F(\omega)=\sum_n\frac1{n!}\sum\int dt_1\cdots dt_n\,F$, the inner sum over the discrete labels. Let $n_b(\omega)$ be the number of the events of $\omega$ on $b$
with $\sharp=\dagger$ minus the number of those with $\sharp=\cdot$ .

Let $t_1>\dots>t_n$ be the times of $\omega$, $c^\sharp_l$ the left operator of the $l$-th event, and let $X_{{\rm L}}$, $X_{{\rm R}}$ be products of even elements of $\Lambda_{\rm L}$ and of $\Lambda_{\rm R}$. By the rule for odd symbols
\[
 \mathcal T\Bigl[\prod_{l=1}^n\bigl(c^\sharp_l\Theta(c^\sharp_l)\bigr)(t_l)\,X_{{\rm L}}X_{{\rm R}}\Bigr]
 =(-1)^{n(n-1)/2}\,\mathcal T\bigl[c^\sharp_1(t_1)\cdots c^\sharp_n(t_n)X_{{\rm L}}\bigr]\,
 \mathcal T\bigl[\Theta(c^\sharp_1)(t_1)\cdots\Theta(c^\sharp_n)(t_n)X_{{\rm R}}\bigr].
\]
In the two factors on the right side $\mathcal T$ contains the free evolution of the respective half only. The trace vanishes for odd $n$. For even $n=2q$ it is the product of the traces over the two halves, and the scalar factors $-\mathrm it'$ and the sign give
$(-\mathrm it')^{2q}(-1)^{q(2q-1)}=t'^{\,2q}$. Let
\[
 a_{{\rm L}}(\omega)=\Tr_{{\rm L}}\mathcal T[c^\sharp_1(t_1)\cdots c^\sharp_n(t_n)X_{{\rm L}}],\qquad
 a_{{\rm R}}(\omega)=\Tr_{{\rm R}}\mathcal T[\Theta(c^\sharp_1)(t_1)\cdots\Theta(c^\sharp_n)(t_n)X_{{\rm R}}],
\]
where $X_{{\rm L}}$ now contains the factors of all bonds inside of $\Lambda_{\rm L}$ in \eqref{eq:Zphi}, and $X_{{\rm R}}$ those of the bonds inside of $\Lambda_{\rm R}$. Let $\mathcal H$ be the Hilbert space $L^2(t'^{|\omega|}d\omega)$ of complex functions, with
$\langle a,c\rangle=\int d\omega\,t'^{|\omega|}\,\overline{a(\omega)}c(\omega)$. Since $|a_{{\rm L}}(\omega)|\le C_{L,\beta}^{|\omega|+1}$, both functions lie in $\mathcal H$. Let $U_b$ be the multiplication by $e^{\mathrm io_bA_bn_b(\omega)}$, a unitary operator on $\mathcal H$. If $\varphi_{bw}=0$ for all $b\in\partial$, then
\begin{equation}\label{eq:RP}
 Z[A,\varphi]=\Bigl\langle\overline{a_{{\rm R}}},\ \prod_{b\in\partial}U_b\;a_{{\rm L}}\Bigr\rangle .
\end{equation}
If $X_{{\rm R}}=\Theta(X_{{\rm L}})$, then $\overline{a_{{\rm R}}}=a_{{\rm L}}$, by (R1) and $\Tr_{{\rm R}}\Theta(O)=\overline{\Tr_{{\rm L}}O}$.

\paragraph{Step 3: sources on cut bonds.} For $b\in\partial$ with left end $x$ and a window $w$ consider pairs of events
$\lambda=\{(t_1,b,i,\uparrow,\sharp),(t_2,b,j,\downarrow,\sharp)\}$ with times in $w$ and the \emph{same} $\sharp$. Let $\sigma(\omega;\lambda)=\pm1$ be the sign that
is needed to bring $c^\sharp_{xi\uparrow}(t_1)c^\sharp_{xj\downarrow}(t_2)$ from the last place to its places in the time-ordered list of the events of $\omega\cup\lambda$. Let
$G^\gamma(\lambda)=e^{\mathrm i\gamma}\varepsilon_xf_{ij}$ for $\sharp=\cdot$ and $G^\gamma(\lambda)=-e^{-\mathrm i\gamma}\varepsilon_xf_{ij}$ for $\sharp=\dagger$, and
\begin{equation}\label{eq:V}
 (V^\gamma_{bw}a)(\omega)=\int d\lambda\,G^\gamma(\lambda)\,\sigma(\omega;\lambda)\,a(\omega\cup\lambda).
\end{equation}
\emph{What $V$ does.} If $p^\gamma_{x,w}$ is inserted into the trace over $\Lambda_{\rm L}$, then $a_{{\rm L}}$ becomes $V^\gamma_{bw}a_{{\rm L}}$. By \eqref{eq:Thetap} the field $p^\gamma_{\theta x,w}=\Theta(p^\gamma_{x,w})$ consists of the images of the same operators with
the complex conjugate coefficients, and the sign $\sigma$ is the same. So if it is inserted into the trace over $\Lambda_{\rm R}$, then $\overline{a_{{\rm R}}}$ becomes $V^\gamma_{bw}\overline{a_{{\rm R}}}$. The sign $\sigma$ depends on all events of the cut, but it is common to both sides. The same holds for several insertions and products of the operators $V$.

\begin{lemma}\label{lem:fock}
Let $V_{bw}=V^\gamma_{bw}$. These operators are bounded. For $(b,w)\ne(b',w')$ the operators $V_{bw}$ and $V_{bw}^*$ commute with $V_{b'w'}$ and $V_{b'w'}^*$. Moreover $\|V_{bw}-V_{bw}^*\|\le 2s\|f\|_1/t'=B$.
\end{lemma}
\begin{proof}
A function $a$ on configurations defines antisymmetric functions
\[
 \psi_n(\eta_1,\dots,\eta_n)=(t'^n/n!)^{1/2}\,\epsilon(\eta_1,\dots,\eta_n)\,a(\{\eta_1,\dots,\eta_n\}),
\]
where $\epsilon$ is the sign of the permutation that orders the times. This is a unitary map from $\mathcal H$ onto the fermionic Fock space over the one-particle space $L^2(0,\beta)\otimes\ell^2(\{(b,i,\sigma,\sharp)\})$.
Let $\psi_{bi\sigma\sharp}(g)$ be the annihilation operators in this space. The factor $\sigma$ in \eqref{eq:V} is the ratio of the signs $\epsilon$ for the lists $(\eta_1,\eta_2,\omega)$ and $\omega$, where $\lambda=\{\eta_1,\eta_2\}$ with $\eta_1$ the event at $(i,\uparrow)$. (A pair is even, so it does not matter whether it stands first or last.) So \eqref{eq:V} removes
two particles, and the factor $t'^{\,2/2}$ in front of $\psi_{n+2}$ has to be divided out. With the normalized function $\chi_w=s^{-1/2}\mathbf 1_w$ we get
\[
 V_{bw}=\frac s{t'}\sum_\sharp\zeta_\sharp\sum_{i,j}f_{ij}\,\psi_{bj\downarrow\sharp}(\chi_w)\,\psi_{bi\uparrow\sharp}(\chi_w),\qquad\zeta_\cdot=e^{\mathrm i\gamma}\varepsilon_x,\quad\zeta_\dagger=-e^{-\mathrm i\gamma}\varepsilon_x .
\]
Let $f_{ij}=\sum_r\sigma_ru^r_iv^r_j$ be the singular value decomposition with real orthonormal vectors. The operators $\mathsf a_{r\sharp}=\sum_iu^r_i\psi_{bi\uparrow\sharp}(\chi_w)$ and $\mathsf b_{r\sharp}=\sum_jv^r_j\psi_{bj\downarrow\sharp}(\chi_w)$ are the annihilation operators of
orthonormal one-particle states, for all $r$, $\sharp$, $b$, $w$ together, and
\[
 V_{bw}-V_{bw}^*=\frac s{t'}\sum_\sharp\sum_r\sigma_r\bigl(\zeta_\sharp\mathsf b_{r\sharp}\mathsf a_{r\sharp}-\overline{\zeta_\sharp}\,\mathsf a^*_{r\sharp}\mathsf b^*_{r\sharp}\bigr).
\]
Each bracket is zero on the states with exactly one particle in the two states $\mathsf a_{r\sharp}$, $\mathsf b_{r\sharp}$, and it acts as $\bigl(\begin{smallmatrix}0&\zeta'\\-\overline{\zeta'}&0\end{smallmatrix}\bigr)$, $|\zeta'|=1$, on the states with zero or two of them. So its norm is $1$, and the bound follows. Products of two operators that
belong to different one-particle states commute.
\end{proof}
This is the point of the whole section: the weight $t'^{2}$ that the pair $\lambda$ would have as two hops is already there, and a pair in the constant mode of the window can be occupied only once.

\emph{The factor of a cut bond.} Let $C_b$ be the operator
\begin{equation}\label{eq:Cb}
 C_b=U_b^{1/2}\prod_w\bigl(\cos\varphi_{bw}+o_bB^{-1}\sin\varphi_{bw}\,(V_{bw}-V_{bw}^*)\bigr)U_b^{1/2},
\end{equation}
where $U_b^{1/2}$ is the multiplication by $e^{\mathrm io_bA_bn_b(\omega)/2}$. We claim that for all $(A,\varphi)$
\begin{equation}\label{eq:RPsource}
 Z[A,\varphi]=\Bigl\langle\overline{a_{{\rm R}}},\ \prod_{b\in\partial}C_b\;a_{{\rm L}}\Bigr\rangle .
\end{equation}
The operator $V^\gamma_{bw}$ removes a pair with $n_b(\lambda)=-2$ (for $\sharp=\cdot$) or $n_b(\lambda)=2$ (for $\sharp=\dagger$). So \eqref{eq:V} gives
\[
 U_b^{-1/2}V^\gamma_{bw}U_b^{1/2}=V^{\gamma-o_bA_b}_{bw},\qquad U_b^{1/2}V^\gamma_{bw}U_b^{-1/2}=V^{\gamma+o_bA_b}_{bw}.
\]
For disjoint sets $W$, $W'$ of windows it follows that
\[
 U_b^{1/2}\prod_{w'\in W'}V_{bw'}^*\prod_{w\in W}V_{bw}\,U_b^{1/2}=\Bigl(\prod_{w'\in W'}V^{\gamma+o_bA_b}_{bw'}\Bigr)^*U_b\prod_{w\in W}V^{\gamma-o_bA_b}_{bw} .
\]
In \eqref{eq:RPsource} this is the insertion of the fields $p^{\gamma-o_bA_b}_{x,w}$, $w\in W$, on the left side and $p^{\gamma+o_bA_b}_{\theta x,w'}$, $w'\in W'$, on the right side, with the hopping phases of \eqref{eq:RP}. By \eqref{eq:s} the source is
$S_{bw}=o_b\bigl(p^{\gamma-o_bA_b}_{x,w}-p^{\gamma+o_bA_b}_{\theta x,w}\bigr)$ in both cases $o_b=\pm1$. This proves \eqref{eq:RPsource}.

By Lemma~\ref{lem:fock} the operators $V_{bw}-V_{bw}^*$ are anti-Hermitian and have norm at most $B$. So $\cos\varphi+o_bB^{-1}\sin\varphi\,(V-V^*)$ is normal with eigenvalues $\cos\varphi+\mathrm iu\sin\varphi$, $|u|\le1$, and $\|C_b\|\le1$. By the Cauchy--Schwarz inequality
\begin{equation}\label{eq:CS}
 |Z[A,\varphi]|\le\|a_{{\rm L}}\|\,\|\overline{a_{{\rm R}}}\|=Z[A^{{\rm L}},\varphi^{{\rm L}}]^{1/2}\,Z[A^{{\rm R}},\varphi^{{\rm R}}]^{1/2}.
\end{equation}
Here $(A^{{\rm L}},\varphi^{{\rm L}})$ is zero on $\partial$, equal to $(A,\varphi)$ on the bonds inside of $\Lambda_{\rm L}$, and on the bonds inside of $\Lambda_{\rm R}$ it is the mirror image \eqref{eq:mirrorA}, and $(A^{{\rm R}},\varphi^{{\rm R}})$ is defined in the same way from the other half. The last equation is \eqref{eq:RP} for these data.

\paragraph{Step 4: conclusion.} $Z[A,\varphi]$ is a continuous function of finitely many angles. So $|Z[A,\varphi]|$ has a maximum $M\ge Z[0,0]>0$. We say that the bond $b$ is \emph{trivial} if $A_b\in2\pi\Z$ and $\sin\varphi_{bw}=0$ for all $w$. Among all maximizers choose
one with the largest number $\mathfrak z(A,\varphi)$ of trivial bonds. (Cao makes the same choice in the proof of his Master Theorem~A, there for sources only.) Suppose that some bond $b_0$ is not trivial. Take the two
planes such that $b_0\in\partial$. By (\ref{eq:CS}) $(A^{{\rm L}},\varphi^{{\rm L}})$ and $(A^{{\rm R}},\varphi^{{\rm R}})$ are maximizers, too. If $\mathfrak z_{{\rm L}},\mathfrak z_{{\rm R}},\mathfrak z_\partial$ count the
trivial bonds of $(A,\varphi)$ in the three parts, then
\[
 \tfrac12\bigl(\mathfrak z(A^{{\rm L}},\varphi^{{\rm L}})+\mathfrak z(A^{{\rm R}},\varphi^{{\rm R}})\bigr)=\mathfrak z_{{\rm L}}+\mathfrak z_{{\rm R}}+|\partial|
 >\mathfrak z_{{\rm L}}+\mathfrak z_{{\rm R}}+\mathfrak z_\partial=\mathfrak z(A,\varphi),
\]
a contradiction. So all bonds are trivial, $|Z[A,\varphi]|=Z[0,0]$, and $M=Z[0,0]$. \hfill$\square$

\subsection{Windows as operators}

For the infrared bound we need the case $A=0$, $\gamma=0$ to second order in $\varphi$. That a bound for blocks of imaginary time gives a spectral estimate is again an idea of Cao \cite{Cao}. Write $\langle\,\cdot\,\rangle$ for the insertion into \eqref{eq:Zphi} at $A=0$, $\varphi=0$, divided by $Z=Z[0,0]$. For $\gamma=0$ all matrices are real, so these numbers are real.

\begin{corollary}\label{cor:second}
Let $\gamma=0$, $A=0$ and $S_{bw}=p_{x,w}-p_{y,w}$ for $b=(x,y)$. For all real $g=(g_{bw})$,
\begin{equation}\label{eq:second}
 \sum_{(b,w)\ne(b',w')}g_{bw}g_{b'w'}\langle S_{bw}S_{b'w'}\rangle\le B^2\sum_{b,w}g_{bw}^2 .
\end{equation}
\end{corollary}
\begin{proof}
Theorem \ref{thm:domination} with $\tan\varphi_{bw}=\varepsilon Bg_{bw}$ gives $1+\varepsilon\sum g_{bw}\langle S_{bw}\rangle
+\frac{\varepsilon^2}2\sum_{\ne}g_{bw}g_{b'w'}\langle S_{bw}S_{b'w'}\rangle+O(\varepsilon^3)\le\prod(1+\varepsilon^2B^2g_{bw}^2)^{1/2}=1+\frac{\varepsilon^2}2B^2\sum g_{bw}^2+O(\varepsilon^4)$. Add the
inequality for $-\varepsilon$, divide by $\varepsilon^2$ and let $\varepsilon\to0$.
\end{proof}

From now on let $0\le h\le1$, $A=0$, and $H_h=H_h(0)$. The letter $C$ stands for constants that depend only on $d$, on the cell and its Hamiltonian, and on $s,f$. They never depend on $t'$, $h$, $L$, $\beta$ or $k$.

Let $U=e^{-sH_h}$. For an operator $O$ and $0\le t\le s$ let $O(t)=e^{(t-s/2)H_h}Oe^{-(t-s/2)H_h}$. If $O$ is inserted at the time $t$ after the beginning of a window, then the window gives
$e^{-(s-t)H_h}Oe^{-tH_h}=U^{1/2}O(t)U^{1/2}$. So for every insertion into one window there is an operator, the one between the two factors $U^{1/2}$. Let $\hat p^\gamma_x$ belong to $p^\gamma_{x,w}$, $\hat p_x=\hat p^0_x$, and let $\hat p_{xy}$ belong to the product $p_{x,w}p_{y,w}$ in the same window. So
\begin{equation}\label{eq:phat}
 \hat p^\gamma_x=\varepsilon_x\int_0^s\!\!\int_0^s\!dt_1dt_2\sum_{i,j}f_{ij}\,\mathcal T'\bigl[e^{\mathrm i\gamma}c_{xi\uparrow}(t_1)c_{xj\downarrow}(t_2)-e^{-\mathrm i\gamma}c^\dagger_{xi\uparrow}(t_1)c^\dagger_{xj\downarrow}(t_2)\bigr],
\end{equation}
where $\mathcal T'$ orders the operators $c^\sharp(t)$ with the fermionic sign.

\paragraph{Quasi-local operators.} Let $B_r(x)$ be the set of cells at distance at most $r$ from $x$. For an operator $O$ and a cell $x$ let
$|O|_x=\inf\sum_{r\ge0}e^{r}\|O_r\|$, the infimum over all $O=\sum_rO_r$ with $O_r$ supported in $B_r(x)$ and of the same parity as $O$. Clearly $\|O\|\le|O|_x$ and
$|OO'|_x\le|O|_x|O'|_x$. If $O$ and $O'$ are odd or even and $[\cdot,\cdot]_{\rm g}$ is the anticommutator for two odd operators and the commutator otherwise, then
\begin{equation}\label{eq:comm}
 \|[O,O']_{\rm g}\|\le4\,e^{-\operatorname{dist}(x,x')}|O|_x|O'|_{x'},
\end{equation}
because $[O_r,O'_{r'}]_{\rm g}=0$ unless $r+r'\ge\operatorname{dist}(x,x')$.

\begin{lemma}\label{lem:quasi}
There is $s_0>0$, depending only on $d$ and the cell, such that for $0<t'\le1$, $0\le h\le1$, $0<s\le s_0$ and all $L$:
\begin{itemize}
\item[(a)] $|e^{\tau H_h}Oe^{-\tau H_h}|_x\le C\|O\|$ if $O$ is supported in $B_1(x)$ and $|\tau|\le s$.
\item[(b)] $\hat p^\gamma_x$ is Hermitian and $|\hat p^\gamma_x|_x\le C$.
\item[(c)] $\|\hat p_{xy}-\hat p_x\hat p_y\|\le Ce^{-\operatorname{dist}(x,y)}$ for all $x,y$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) Write $H_h=\sum_Zh_Z$, where $Z$ runs over cells and bonds and $\|h_Z\|\le C_0$. Then
$e^{\tau H_h}Oe^{-\tau H_h}=\sum_n\frac{\tau^n}{n!}\sum[h_{Z_n},[\dots,[h_{Z_1},O]]]$. Only those terms are not zero where each $Z_l$ meets $B_1(x)\cup Z_1\cup\dots\cup Z_{l-1}$, a set
of at most $C_1+l$ cells. So there are at most $\prod_{l\le n}(2d+1)(C_1+l)\le C^nn!$ terms, each with norm at most $(2C_0)^n\|O\|$ and support in $B_{1+n}(x)$. The
sum is at most $\sum_n(C|\tau|)^ne^{1+n}\|O\|$, which converges for $|\tau|\le s_0$.

(b) The bound follows from (a) and \eqref{eq:phat}. The adjoint of $c(t)$ is $c^\dagger(\bar t)$ with $\bar t=s-t$, and the adjoint of
$\mathcal T'[c_{xi\uparrow}(t_1)c_{xj\downarrow}(t_2)]$ is $\mathcal T'[c^\dagger_{xj\downarrow}(\bar t_2)c^\dagger_{xi\uparrow}(\bar t_1)]=-\mathcal T'[c^\dagger_{xi\uparrow}(\bar t_1)c^\dagger_{xj\downarrow}(\bar t_2)]$ for both
orders of the times. So the two terms in \eqref{eq:phat} are adjoint to each other.

(c) $\hat p_{xy}$ is an integral over the times of four operators $c^\sharp(t)$ in the order of their times, and $\hat p_x\hat p_y$ is the same integral with the two operators of $x$ to the left. At most four exchanges of neighbours lead from one to the other, and each leaves a
graded commutator (\ref{eq:comm}) of an operator that is quasi-local at $x$ and one that is quasi-local at $y$, times bounded operators.
\end{proof}

The constants in Lemma~\ref{lem:quasi} and in Corollary~\ref{cor:operator} can be chosen such that they do not depend on $s\in(0,s_0]$. In Section~\ref{sec:infrared} we divide by the number $a$ in \eqref{eq:a}, which is of the order $s^2$, and for this we need a lower bound for $s$. We will use a length $s$ in an interval $[\frac12s_1,s_1]$, such that $\beta/s$ is an integer. The number $s_1\in(0,s_0]$ is chosen in Section~\ref{sec:infrared}. From now on $s$ and $f$ are fixed. Let $|j\rangle$ be an orthonormal basis of
eigenvectors, $H_h|j\rangle=E_j|j\rangle$, $p_j=e^{-\beta E_j}/Z$, and let $\langle O\rangle=\sum_jp_j\langle j|O|j\rangle$ be the Gibbs state. For $E\in\mathbb R$ let
\begin{equation}\label{eq:m}
 \mathfrak m(E)=\sum_{n=1}^{N_{\rm w}-1}e^{-nsE}>0,\qquad \mathfrak q(O)=\sum_{j,l}p_j\,\mathfrak m(E_l-E_j)\,|\langle l|O|j\rangle|^2 .
\end{equation}
For $k\in\Lambda^*=\frac{2\pi}L\Z^d/2\pi\Z^d$ let $\hat p_k=N^{-1/2}\sum_xe^{\mathrm ik\cdot x}\hat p_x$ and $\mathcal E(k)=\sum_e|1-e^{\mathrm ik_e}|^2$.

\begin{corollary}\label{cor:operator}
$\displaystyle\mathfrak q(\hat p_k)\le\frac C{t'^2\,\mathcal E(k)}$ for all $k\in\Lambda^*$, $k\ne0$, for $0<t'\le1$, $0\le h\le1$ and $\beta=N_{\rm w}s$.
\end{corollary}
\begin{proof}
Let $g=(g_b)$ be real numbers, $|g|^2=\sum_bg_b^2$, and let $\ell_x=\sum_{b=(x,\cdot)}g_b-\sum_{b=(\cdot,x)}g_b$ be the divergence of $g$. Then
$\sum_bg_bS_{bw}=\sum_x\ell_xp_{x,w}$, \emph{because $p_{x,w}$ is the same field for all bonds at $x$}. Put $\hat p_{\ell}=\sum_x\ell_x\hat p_x$. Take $g_{bw}=g_b$ in Corollary \ref{cor:second}. For two windows at distance $n$ the insertion is a trace
$Z^{-1}\Tr[U^{N_{\rm w}-n}\,\cdot\,U^n\,\cdot\,]$. So the left side of (\ref{eq:second}) is
\[
 N_{\rm w}\Bigl(\sum_{n=1}^{N_{\rm w}-1}Z^{-1}\Tr[U^{N_{\rm w}-n}\hat p_{\ell} U^n\hat p_{\ell}]+R\Bigr)=N_{\rm w}\bigl(\mathfrak q(\hat p_{\ell})+R\bigr),\qquad
 R=\sum_{x,y}\ell_x\ell_y\langle\hat p_{xy}\rangle-\sum_bg_b^2\langle S_{bw}^2\rangle .
\]
Here the terms with $\hat p_{xy}$ come from two sources in the same window, and the cyclicity of the trace gives $\langle\hat p_{xy}\rangle$. The numbers $\langle S_{bw}^2\rangle$ are bounded, and $\sum_x\ell_x^2\le C|g|^2$. By Lemma \ref{lem:quasi}(c)
\[
 R\ge\langle\hat p_{\ell}^2\rangle-C\sum_{x,y}|\ell_x\ell_y|e^{-\operatorname{dist}(x,y)}-C|g|^2\ge-C|g|^2,
\]
because $\hat p_{\ell}$ is Hermitian and so $\langle\hat p_{\ell}^2\rangle\ge0$. The right side of (\ref{eq:second}) is $N_{\rm w}B^2|g|^2$ with $B^2\le C/t'^2$. So $\mathfrak q(\hat p_{\ell})\le C|g|^2/t'^2$ for real $g$.

For complex $g=u+\mathrm iv$ the same bound holds. Let $O,O'$ be the Hermitian operators $\hat p_{\ell}$ for $u$ and for $v$. Then
\[
 \mathfrak q(O+\mathrm iO')=\mathfrak q(O)+\mathfrak q(O')-2\sum_{j,l}p_j\,\mathfrak m(E_l-E_j)\operatorname{Im}\bigl(\overline{\langle l|O|j\rangle}\langle l|O'|j\rangle\bigr).
\]
The weight $p_j\,\mathfrak m(E_l-E_j)=Z^{-1}\sum_ne^{-(\beta-ns)E_j-nsE_l}$ does not change if $j$ and $l$ are exchanged, and the imaginary part changes its sign. So the last sum is zero.

Finally let $g_b=N^{-1/2}\mathcal E(k)^{-1}(1-e^{\mathrm ik_e})e^{\mathrm ik\cdot x}$ for $b=(x,x+e)$. Then
\[
 \ell_x=N^{-1/2}\mathcal E(k)^{-1}\sum_e(1-e^{\mathrm ik_e})(1-e^{-\mathrm ik_e})\,e^{\mathrm ik\cdot x}=N^{-1/2}e^{\mathrm ik\cdot x},
\]
so $\hat p_{\ell}=\hat p_k$, and $|g|^2=\mathcal E(k)^{-1}$.
\end{proof}

\section{The response to a vector potential}\label{sec:response}
In this section a system of the class $\mathfrak C$ is fixed, and $L$, $\beta<\infty$, $h\in[0,1]$ and $t'\in(0,1]$ are arbitrary. For Theorem~\ref{thm:transverse} the restriction to $h,t'\le1$ is no loss of generality: for $\lambda\ge1$ the operator $\lambda^{-1}H(A,h)$ belongs to the class $\mathfrak C$ with $\lambda^{-1}\mathfrak h$, $\lambda^{-1}t'$ and $\lambda^{-1}h$, and at the inverse temperature $\lambda\beta$ it has the same partition function. So its free energy is $\lambda^{-1}F(A)$, and both sides of \eqref{eq:transverse} are divided by $\lambda$.

The function $F(A)$ is real analytic, and $F(-A)=F(A)$, since the complex conjugation in the occupation basis maps $H(A,h)$ to $H(-A,h)$. So $F(A)=F(0)+\frac12\sum_{x,y}k(x,y)A_xA_y+O(|A|^4)$ with a real symmetric matrix $k$. By Lemma~\ref{lem:ph} $k(x+e,y+e)=k(x,y)$ for $e\in\{e_1,\dots,e_d\}$, so $k(x,y)=k(x-y)$ is a convolution. Hence the function $v_x=\cos(q\cdot x)$ is an eigenvector of $k$ for each $q\in\Lambda^*$, the eigenvalue is the number $K_L(q)$ in \eqref{eq:Kdef}, and
\begin{equation}\label{eq:quadratic}
 F(A)=F(0)+\frac1{2N}\sum_{q\in\Lambda^*}K_L(q)\,\big|\hat A(q)\big|^2+O(|A|^4),\qquad\hat A(q)=\sum_xe^{-\mathrm i q\cdot x}A_x .
\end{equation}

\subsection{Transverse potentials: proof of Theorem \ref{thm:transverse}}\label{sec:transverse}
Let $\Lambda^\perp=(\Z/L\Z)^{d-1}$, and write $x=(x_1,x^\perp)$. For a real function $a$ on $\Lambda^\perp$ let $Z(a)=Z(A,h)$ with $A_x=a(x^\perp)$. For a number $v$ let $Z_{\rm u}(v)$ be $Z(a)$ for the constant function $a=v$, the \emph{uniform twist}. All these numbers are positive.

\begin{proposition}\label{prop:chess}
For every real function $a$ on $\Lambda^\perp$
\begin{equation}\label{eq:chess}
 F(a)\ \ge\ \frac1{L^{d-1}}\sum_{z\in\Lambda^\perp}F_{\rm u}(a(z)),\qquad F_{\rm u}=-\tfrac1\beta\log Z_{\rm u} .
\end{equation}
\end{proposition}
This is a chessboard estimate in the sense of Fr\"ohlich, Israel, Lieb and Simon \cite{FILS}.
\begin{proof}
Take two planes perpendicular to a direction $e_j$ with $j\ge2$ as in Section~\ref{sec:mirror}. The bonds in the direction $e_1$ are parallel to the planes, and no such bond is cut. By (R2) the reflection does not change their phases. Let $a^{\rm L}$ be equal to $a$ on the left half and equal to the mirror image of $a$ on the right half, and $a^{\rm R}$ the other way around. The inequality \eqref{eq:CS} without sources reads
\begin{equation}\label{eq:RPa}
 Z(a)\le Z(a^{\rm L})^{1/2}Z(a^{\rm R})^{1/2} .
\end{equation}
Let $G(a)=Z(a)\prod_zZ_{\rm u}(a(z))^{-1/L^{d-1}}$. Each value of $a$ on the left half occurs twice in $a^{\rm L}$, and each value on the right half twice in $a^{\rm R}$. So $G(a)\le G(a^{\rm L})^{1/2}G(a^{\rm R})^{1/2}$.

Now fix $a$. Consider the finite set of all functions on $\Lambda^\perp$ with values in the set $\{a(z)\}$, and in this set the functions for which $G$ is maximal. Among these let $a'$ be one with the largest number of pairs of neighbors in $\Lambda^\perp$ on which $a'$ has equal values. Suppose that $a'$ is not constant. Then there are neighbors $z,z+e_j$ with $a'(z)\ne a'(z+e_j)$. We choose the planes such that one of them lies between $z$ and $z+e_j$. By the inequality for $G$ the functions $a'^{\rm L}$ and $a'^{\rm R}$ are maximizers as well. On all pairs that are cut they have equal values. So the mean of their numbers of equal pairs is larger than the number for $a'$, a contradiction. Hence $a'$ is constant, $G(a')=1$, and $G(a)\le1$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:transverse}]
Let $q_1=0$ and $a(z)=\varepsilon\cos(q\cdot z)$. Then \eqref{eq:chess} and \eqref{eq:quadratic}, for $a$ and for constant functions, give
\[
 \frac{\varepsilon^2}2K_L(q)\sum_xv_x^2\ \ge\ \frac1{L^{d-1}}\sum_{z}\frac{\varepsilon^2}2\,v_z^2\,N\rho_L+O(\varepsilon^4)=\frac{\varepsilon^2}2\,\rho_L\sum_xv_x^2+O(\varepsilon^4) ,
\]
because each value $v_z$ occurs at $L$ points $x$ and $N=L^d$. So $K_L(q)\ge\rho_L$. Theorem~\ref{thm:domination} without sources says $Z(A,h)\le Z(0,h)$, so $\rho_L\ge0$.
\end{proof}

\begin{remark}
The inequality \eqref{eq:chess} holds for all $a$, not only for small ones. But for a fixed $v\ne0$ and $L\to\infty$ the right side contains little information at $h=0$: a uniform twist can be removed by a gauge transformation, up to a twist of the boundary conditions, so $F_{\rm u}(v)-F_{\rm u}(0)$ grows only like $N/L^2$. This is why we state the result for the linear response.
\end{remark}

\subsection{The stiffness in a field: proof of Theorem \ref{thm:stiffness}(a)}\label{sec:stiffness}
The argument is due to Cao \cite{Cao}. Theorem~\ref{thm:domination} dominates a twist and a source of pairs together. To second order this is a quadratic form in two variables, and its mixed coefficient is the order parameter.

Let $s\in(0,s_0]$ be such that $N_{\rm w}=\beta/s\ge2$ is an integer, with $s_0$ from Lemma~\ref{lem:quasi}. We use Theorem~\ref{thm:domination} with $\gamma=\frac\pi2$, with the uniform twist $A_x=\alpha$, and with the same angle $\varphi$ for all bonds in the direction $e_1$ and all windows $w$. There are $D=NN_{\rm w}$ such pairs, and $\beta N=sD$. The source on the bond $\{x,x+e_1\}$ in the window $w$ is
\begin{equation}\label{eq:Salpha}
 S_{x,w}(\alpha)=p^{\pi/2-\alpha}_{x,w}-p^{\pi/2+\alpha}_{x+e_1,w},\qquad p^{\gamma}=e^{\mathrm i \gamma}p^-+e^{-\mathrm i \gamma}p^+ ,
\end{equation}
where $p^-$ and $p^+$ are the parts of $p=p^-+p^+$ with annihilation and with creation operators. Let $z(\alpha,\varphi)$ be the partition function with this twist and these sources, divided by $Z(0,h)$. So $z(0,0)=1$, and Theorem~\ref{thm:domination} says $|z(\alpha,\varphi)|\le1$. The function $\log z$ is analytic near $0$, and we calculate its second-order terms. We write $\langle\,\cdot\,\rangle$ for insertions at $\alpha=\varphi=0$.
\begin{itemize}[leftmargin=1.6em]
\item \emph{The term $\alpha^2$.} For $\varphi=0$ we have $\log z=-\beta(F_{\rm u}(\alpha)-F_{\rm u}(0))=-\frac12\beta N\rho_L\alpha^2+O(\alpha^4)$.
\item \emph{The term $\varphi^2$.} For $\alpha=0$ the sum of all sources of one window is zero, $\sum_xS_{x,w}(0)=0$, as an identity for insertions. In the expansion of $\prod(\cos\varphi+B^{-1}\sin\varphi\,S_{x,w})$ the products $S_{x,w}S_{x',w'}$ occur for $(x,w)\ne(x',w')$ only. So the term of first order vanishes, and the one of second order is $-\frac12\varphi^2D-\frac12\varphi^2B^{-2}\sum_{x,w}\langle S_{x,w}(0)^2\rangle$. The insertion $S_{x,w}^2$ is an integral over four times in one window. By Lemma~\ref{lem:quasi}(a) $|\langle S_{x,w}^2\rangle|\le Cs^4$. (Here and below $C$ and $C_1$ do not depend on $s\in(0,s_0]$.) Since $B=2s\norm f_1/t'$, with the trace norm $\norm f_1$, the sum of both terms is at least $-\frac12\varphi^2D(1+C(st')^2)$.
\item \emph{The term $\alpha\varphi$.} The derivative of the state with respect to $\alpha$ is multiplied by $\sum_xS_{x,w}(0)=0$. What remains is the derivative of the sources,
\[
 \frac{d}{d\alpha}\sum_xS_{x,w}(\alpha)\Big|_{\alpha=0}=-2\sum_x\frac{d}{d\gamma}p^\gamma_{x,w}\Big|_{\gamma=\pi/2}=2\sum_xp_{x,w} .
\]
So the coefficient is $2B^{-1}D\,\bar p$, where $\bar p=\frac1N\sum_x\langle p_{x,w}\rangle$ does not depend on $w$. It is real.
\end{itemize}
The real part of $\log z$ is at most zero. So the quadratic form
\[
 -\tfrac12\,sD\rho_L\,\alpha^2+2B^{-1}D\bar p\,\alpha\varphi-\tfrac12D(1+C(st')^2)\,\varphi^2
\]
is not positive for any real $\alpha,\varphi$, and this means $4B^{-2}\bar p^{\,2}\le s\rho_L(1+C(st')^2)$. With the value of $B$
\begin{equation}\label{eq:rhop}
 \rho_L\ \ge\ \frac{(t')^2\,\bar p^{\,2}}{s^3\norm f_1^2\,(1+C(st')^2)} .
\end{equation}
It remains to compare $\bar p$ with the order parameter $M_{L,h}$. The insertion $p_{x,w}$ is the mean value of the operator $\hat p_x$ of Section~\ref{sec:domination}, in which the two electron operators of $\Phi_x$ are shifted in imaginary time by at most $s$. So by Lemma~\ref{lem:quasi}(a) $\norm{\hat p_x-s^2\Phi_x}\le C_1s^3$, and $|\bar p|\ge s^2(|M_{L,h}|-C_1s)$. We choose $s$ between $\frac12s_*$ and $s_*$ for $s_*=\min\big(s_0,\frac12,|M_{L,h}|/2C_1\big)$ such that $\beta/s$ is an integer. This is possible because $\beta\ge1$. (If $M_{L,h}=0$, there is nothing to prove.) Then $|\bar p|\ge\frac12s^2|M_{L,h}|$, and \eqref{eq:rhop} gives $\rho_L\ge c\,(t')^2s\,M_{L,h}^2\ge c'(t')^2|M_{L,h}|^3$, since $|M_{L,h}|\le C$.\qed

\begin{remark}\label{rem:upper}
There is also an upper bound. The second derivative of $F$ is the mean value of the second derivative of $H(A,h)$ minus a term that is not negative. By Lemma~\ref{lem:ph} the mean value of $K_b$ is the same for all bonds $b$ in the direction $e_1$, so $K_L(q)\le t'|\langle K_b\rangle|$ for all $q$. Consider the Hubbard models of this paper, at the temperatures in Theorem~\ref{thm:meissner} and with $0\le h\le1$. The proof of Lemma~\ref{lem:excited} works also in the field $h$. The additional term $-h\sum_x\Phi_x$ changes the comparison of the free energies by at most $ChN$, and it has the mean value zero in the trial state, which conserves the number of electrons. Let $q_{\rm exc}=\langle Q_x\rangle$ be the probability that a cell is excited, with the projection $Q_x$ and the gap $g_0$ of Section~\ref{sec:infrared}. We get
\[
 \tfrac12g_0\,q_{\rm exc}\le Ct'q_{\rm exc}^{1/2}+C(t')^2+Ch,\qquad\text{so}\qquad q_{\rm exc}\le C\big((t')^2+h\big),\quad|\langle K_b\rangle|\le C\big(t'+\sqrt h\big),
\]
because $K_b$ changes the parity of the number of electrons in a cell. Hence $K_L(q)\le C\big((t')^2+t'\sqrt h\big)$, uniformly in $L$ and $q$. In the limits of Theorem~\ref{thm:meissner} the upper bound is $C(t')^2$, so the power of $t'$ in this theorem is the right one.
\end{remark}

\subsection{The stiffness without a field: proof of Theorem \ref{thm:stiffness}(b)}\label{sec:nofield}
This is Cao's Master Theorem B together with his transfer criterion from equal times to all times \cite{Cao}. We follow his proof in our setting. For the transfer we use \eqref{eq:duhamel}, and we state the result on each sufficiently large finite torus and for all even $L$. In this subsection $h=0$, $\beta\ge1$, and $O=\frac1N\sum_x\Phi_x$. The constants $c,C>0$ may depend on the system and on $\sigma$, but not on $L$, $\beta$ and $t'$.

\paragraph{Step 1: a positive law.} Let $\theta\in\R$. Let $P$ be a plane perpendicular to $e_1$ between two layers, and let $H_P(\theta)$ be the Hamiltonian \eqref{eq:KA} with $h=0$, $A_b=\theta$ on the bonds that are cut by $P$, and $A_b=0$ on all others. If we count the coordinate $x_1\in\{0,\dots,L-1\}$ from $P$, then the unitary $\exp(\mathrm i\frac\theta L\sum_xx_1n_x)$, with $n_x=\sum_in_{xi}$, maps the Hamiltonian with the uniform twist $\theta/L$ to $H_P(\theta)$. So $Z(\theta)=\Tr e^{-\beta H_P(\theta)}=Z_{\rm u}(\theta/L)$ for all $P$. We use \eqref{eq:RP} without sources, for $P$ and the antipodal plane. The function $a=a_{\rm L}=\overline{a_{\rm R}}$ does not depend on $\theta$. Let $n(\omega)\in\Z$ be the sum of $o_bn_b(\omega)$ over the bonds $b$ that are cut by $P$, the net number of electrons that cross $P$. Then
\begin{equation}\label{eq:law}
 z(\theta):=\frac{Z(\theta)}{Z(0)}=\langle a,e^{\mathrm i\theta n}a\rangle\,\|a\|^{-2}=\mathbb E\,e^{\mathrm i\theta n},
\end{equation}
where $\mathbb E$ is the mean value for the probability density $t'^{|\omega|}|a(\omega)|^2/\|a\|^2$. Since $Z(\theta)>0$ and $Z(-\theta)=Z(\theta)$, we get $0<z\le1$ and $z(\theta)=\mathbb E\cos(\theta n)$. By \eqref{eq:quadratic}, $-\log z(\theta)=\beta\bigl(F_{\rm u}(\theta/L)-F_{\rm u}(0)\bigr)=\frac12\beta L^{d-2}\rho_L\theta^2+O(\theta^4)$. So $\mathbb E\,n^2=\beta L^{d-2}\rho_L$, and
\begin{equation}\label{eq:lawbound}
 1-z(\theta)=\mathbb E\bigl(1-\cos(\theta n)\bigr)\le\tfrac12\theta^2\,\mathbb E\,n^2=\tfrac12\,\theta^2\beta L^{d-2}\rho_L .
\end{equation}
We take $\theta>0$ with
\begin{equation}\label{eq:thetaR}
 \theta^2=\frac{R}{(t')^2\,\beta L^{d-2}},
\end{equation}
where $R\ge1$ depends only on the system and on $\sigma$ and is chosen in Step 4. \emph{It is enough to show that $1-z(\theta)\ge c$}, since then $\rho_L\ge2c\,(t')^2/R$ by \eqref{eq:lawbound}. By the assumptions on $T$ and $L$ in the theorem, the numbers $\theta$, $\beta/N$ and $1/L$ are as small as we need.

\paragraph{Step 2: the order survives.} Let $\epsilon=1-z(\theta)$. We may assume $\epsilon\le\frac12$. Let $X$ be an even operator of $\Lambda_{\rm L}$. If it is inserted into the trace over $\Lambda_{\rm L}$ at the time $0$, then $a$ becomes a function $a^X$, and \eqref{eq:RP} says $\Tr Xe^{-\beta H_P(\theta)}=\langle a,e^{\mathrm i\theta n}a^X\rangle$. By the same formula at $\theta=0$, with $\Theta(X)$ inserted at the time $0$ on the other side, $\|a^X\|^2=\Tr X\Theta(X)e^{-\beta H}\le\|X\|^2Z(0)$. Moreover $\|e^{-\mathrm i\theta n}a-a\|^2=2(1-z(\theta))\|a\|^2=2\epsilon Z(0)$. So by the Cauchy--Schwarz inequality
\[
 \bigl|z(\theta)\langle X\rangle_{P,\theta}-\langle X\rangle\bigr|\le\sqrt{2\epsilon}\,\|X\|,\qquad\text{hence}\qquad\bigl|\langle X\rangle_{P,\theta}-\langle X\rangle\bigr|\le3\sqrt\epsilon\,\|X\|,
\]
where $\langle\,\cdot\,\rangle_{P,\theta}$ is the Gibbs state of $H_P(\theta)$. The other half can be treated in the same way.

Let $\langle\,\cdot\,\rangle_\theta$ be the Gibbs state with the uniform twist $\theta/L$, and write $\Phi_x=\varepsilon_x(\Delta_x+\Delta_x^\dagger)$, where $\Delta_x$ contains the terms with annihilation operators. Let $x$, $y$ be two cells whose first coordinates do not have the distance $L/2$ on the circle $\Z/L\Z$. Then there is a plane $P$ such that $x$ and $y$ lie in the same half. The unitary of Step 1 multiplies $\Delta_x^\dagger\Delta_y$ by $e^{2\mathrm i\theta(x_1-y_1)/L}$, and $|x_1-y_1|<L/2$. So $\langle\Delta_x^\dagger\Delta_y\rangle_\theta$ and $\langle\Delta_x^\dagger\Delta_y\rangle$ differ by at most $C(\sqrt\epsilon+\theta)$, and the same is true for $\Delta_x\Delta_y^\dagger$. The other pairs $x,y$ are a fraction $1/L$ of all pairs, and the mean values of $\Delta_x\Delta_y$ vanish, since the number of electrons is conserved. Therefore
\begin{equation}\label{eq:survive}
 \langle O^2\rangle_\theta\ge\langle O^2\rangle-C\bigl(\sqrt\epsilon+\theta+\tfrac1L\bigr)\ge\sigma^2-C\bigl(\sqrt\epsilon+\theta+\tfrac1L\bigr).
\end{equation}

\paragraph{Step 3: from one time to all times.} Let $\tilde H$ be the Hamiltonian with the uniform twist $\theta/L$, with the eigenvalues $E_j$, let $p_j=e^{-\beta E_j}/Z(\theta)$, and let
\[
 (O,O)_\theta=\frac1{\beta Z(\theta)}\int_0^\beta dt\,\Tr e^{-(\beta-t)\tilde H}Oe^{-t\tilde H}O=\sum_{j,l}\frac{p_j-p_l}{\beta(E_l-E_j)}\,\abs{\bra lO\ket j}^2 .
\]
From $v\coth v\le1+\frac13v^2$ with $v=\frac\beta2(E_l-E_j)$ we get $\frac12(p_j+p_l)\le\frac{p_j-p_l}{\beta(E_l-E_j)}+\frac\beta{12}(p_j-p_l)(E_l-E_j)$. We multiply by $\abs{\bra lO\ket j}^2$ and sum:
\begin{equation}\label{eq:duhamel}
 (O,O)_\theta\ge\langle O^2\rangle_\theta-\tfrac\beta{12}\bigl\langle[O,[\tilde H,O]]\bigr\rangle_\theta\ge\langle O^2\rangle_\theta-\frac{C\beta}N .
\end{equation}
If $\epsilon$, $\theta$, $1/L$ and $\beta/N$ are at most a small constant $\epsilon_0=\epsilon_0(\sigma)$, then $(O,O)_\theta\ge\frac12\sigma^2$.

\paragraph{Step 4: twist and sources.} As in Section~\ref{sec:stiffness} we use Theorem~\ref{thm:domination} with $\gamma=\frac\pi2$, the uniform twist $\alpha=\theta/L$, and the same angle $\varphi$ for all $D=NN_{\rm w}$ pairs of a bond in the direction $e_1$ and a window. Let $z(\alpha,\varphi)$ be as there, so that $z(\alpha,0)=z(\theta)$. The theorem allows a twist and sources on the same bonds, so $|z(\alpha,\varphi)|\le1$. The factors commute inside of $\mathcal T$, so their product is $(\cos\varphi)^D\,e^{X+Y}$ with
\[
 X=\frac{\tan\varphi}B\sum_{x,w}S_{x,w}(\alpha)=\frac{2\tan\varphi\sin\alpha}B\sum_{x,w}p_{x,w},\qquad Y=-\frac{\tan^2\varphi}{2B^2}\sum_{x,w}S_{x,w}(\alpha)^2+\dots,
\]
where $Y$ contains the terms of the order two and higher in the logarithm of each factor. (We used $p^{\pi/2-\alpha}-p^{\pi/2+\alpha}=2\sin\alpha\;p$.) By Lemma~\ref{lem:quasi}(a), which holds for $\tilde H$ with the same proof, and by H\"older's inequality for traces, the insertion of a product of $n$ fields $p^{\gamma'}_{x,w}$, in any cells and windows, has in the state $\langle\,\cdot\,\rangle_\theta$ a mean value of at most $(Cs^2)^n$. We put $\varphi=uD^{-1/2}$ with $0<u\le1$. By \eqref{eq:thetaR} and $sD=\beta N$ we have $\alpha^2D=R/(s\,(t')^2)$. So, if every field is replaced by $Cs^2$ and every coefficient by its absolute value, then $X$ becomes at most $C\frac{t'}s\varphi\alpha Ds^2=C\sqrt{Rs}\,u$ and $Y$ at most $C(st'\varphi)^2D\le Cu^2$. Here $C$ does not depend on $s$ and $R$. The terms with an odd number of fields vanish, since the number of electrons is conserved. Hence
\[
 \operatorname{Re}\frac{z(\alpha,\varphi)}{z(\theta)}\ \ge\ 1+\tfrac12\operatorname{Re}\langle X^2\rangle_\theta-Cu^2-C_{R}\,u^4 .
\]
It remains to bound $\operatorname{Re}\langle X^2\rangle_\theta$ from below. The products of two fields in the same window are a fraction $1/N_{\rm w}=s/\beta\le s$ of all products, so they contribute at most $Cs^5D^2$ to the mean value of $(\sum p_{x,w})^2$, and we may replace them in the same way as the others, with an error of this size. For two fields in different windows we replace the two times of the electron operators in $p_{x,w}$ by one of them. As in Section~\ref{sec:stiffness} this changes the operator of a window by at most $Cs^3$. Then $\sum_xp_{x,w}$ becomes $sN\int_wO(t)\,dt$, and
\[
 \operatorname{Re}\Bigl\langle\Bigl(\sum_{x,w}p_{x,w}\Bigr)^2\Bigr\rangle_\theta\ \ge\ s^2N^2\beta^2(O,O)_\theta-Cs^5D^2=s^4D^2\bigl((O,O)_\theta-Cs\bigr) .
\]
There is $s_\sigma>0$, depending on $\sigma$, such that for $s\le s_\sigma$ the last bracket is at least $\frac14\sigma^2$ if $(O,O)_\theta\ge\frac12\sigma^2$. We choose $s\in[\frac12s_\sigma,s_\sigma]$ such that $N_{\rm w}=\beta/s\ge2$ is an integer. Then
\[
 \operatorname{Re}\langle X^2\rangle_\theta\ \ge\ c_0\Bigl(\frac{t'}s\varphi\,\alpha\,s^2D\Bigr)^2\sigma^2=c_0\,R s\,\sigma^2u^2
\]
with $c_0>0$ that does not depend on $R$, $s$ and $u$. Now we choose $R$ such that $\frac14c_0Rs_\sigma\sigma^2\ge C+2$, and then $u$ so small that $C_Ru^2\le1$ for all these $s$. If $\epsilon\le\epsilon_0$, we get from Theorem~\ref{thm:domination}
\[
 1\ \ge\ \operatorname{Re}z(\alpha,\varphi)\ \ge\ (1-\epsilon)(1+u^2),\qquad\text{so}\qquad\epsilon\ge\tfrac12u^2 .
\]
So in every case $1-z(\theta)=\epsilon\ge\min(\epsilon_0,\frac12u^2)$, which is a positive constant that depends only on the system and on $\sigma$. This is what had to be shown in Step 1.\qed

\section{The states of one cell}\label{sec:cell}
In this section we show that two holes in a cell form a pair, and that a cell has exactly two ground states at the right energy of the sites: one without a pair and one with a pair that is spread over all rings. \emph{We take $U=2$.} Other values are possible, see Remark~\ref{rem:U}.

We follow the strategy of Cao's Model~S and his analysis of the ring \cite{Cao}. Cells that are mirror images under particles and holes, energies of the sites that alternate, the two states of the ring, and the fact that one ring per cell favors a density wave are already in his work. New here is the cell: a cycle of weakly coupled rings, with a separate scale for the hopping between equivalent sites of neighboring cells.

\subsection{One ring}\label{sec:ring}
Let
\begin{equation}\label{eq:ring}
 h=-\sum_{r\in\Z/4\Z}\sum_\sigma\big(c^\dagger_{r\sigma}c_{r+1,\sigma}+c^\dagger_{r+1,\sigma}c_{r\sigma}\big)+U\sum_rn_{r\uparrow}n_{r\downarrow},
\end{equation}
and let $E_n$ be the lowest eigenvalue of $h$ with $n$ electrons. (In this section and in Appendix~\ref{app:ring} $h$ is this operator and not the field.) The replacement of $c_{r\sigma}$ by $(-1)^rc^\dagger_{r\sigma}$ gives $E_{8-n}=E_n+(4-n)U$.

\begin{lemma}[Two holes on a ring bind]\label{lem:ring}
Let $U=2$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $E_0=0$, $E_1=-2$, $E_3=1-(9+\sqrt{76})^{1/2}$, $E_4=-2\sqrt2$, and $E_2$ is the lowest root of $E^3-2E^2-16E+16$. Hence $-3.628<E_2<-3.627$, and
\begin{equation}\label{eq:binding}
 2E_3-E_2-E_4>0.036 .
\end{equation}
\item The ground states for $n=2$ and $n=4$ are unique, they are spin singlets, and we choose them real and normalized. We call them $\phi_2$ and $\phi_4$.
\item Let $\mu_0=\frac12(E_4-E_2)$ and $G_n=E_n-\mu_0n-(E_2-2\mu_0)$. Then $G_2=G_4=0$, and $G_n>0.018$ for all other $n$. The second eigenvalues for $n=2$ and $n=4$ are higher than $E_2$ and $E_4$ by more than $0.14$.
\item The matrix elements of pairs are of the type $d$: there is a number $a_0\ne0$ with
\begin{equation}\label{eq:dwave}
 \ip{\phi_2}{c_{r\uparrow}c_{r'\downarrow}\phi_4}=\begin{cases}(-1)^r\,a_0,&r'=r+1,\\-(-1)^r\,a_0,&r'=r-1,\\0,&r'=r\ \text{or}\ r+2 .\end{cases}
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
All eigenvalues of $h$ are known in closed form \cite{Schumann}. We recall the blocks that contain the ground states. (The characteristic polynomials of all sectors, computed with integer coefficients, are listed in Appendix~\ref{app:ring}.)

\emph{$n=2$.} The matrix elements of $e^{-\tau h}$ between products of positions of the two electrons are positive for one electron with spin up and one with spin down, so the ground state in this sector is unique and invariant under all symmetries of the ring. In the invariant singlets, spanned by the sums of the doubly occupied sites, of the singlets on neighbors, and of the singlets on the two diagonals,
\[
 h\simeq\begin{pmatrix}U&-2\sqrt2&0\\-2\sqrt2&0&-2\sqrt2\\0&-2\sqrt2&0\end{pmatrix},\qquad\det(E-h)=E^3-UE^2-16E+8U .
\]
For $U=2$ this polynomial is negative at $E=-4$ and at $E=-3.628$, and positive at $E=-3.627$, and its other two roots are positive. So $-3.628<E_2<-3.627$. Two electrons with equal spins have energies $\ge-2$.

\emph{$n=4$.} By Lieb's theorem \cite{Lieb89} the ground state is unique and a singlet for every $U>0$. It lies in the three-dimensional space of singlets that change their sign under the rotation $r\mapsto r+1$ and under the two reflections of the ring that fix two sites. (Under the other two reflections they are even.) There
\[
 h\simeq\begin{pmatrix}0&\sqrt{12}&0\\\sqrt{12}&U&2\\0&2&2U\end{pmatrix},\qquad\det(E-h)=E^3-3UE^2+2U^2E-16E+24U .
\]
For $U=2$ the polynomial is $(E^2-8)(E-6)$. So $E_4=-2\sqrt2$.

\emph{$n=3$.} The lowest eigenvalue has multiplicity four (momentum $\pm\frac\pi2$ and spin $\pm\frac12$). It is a root of
\[
 E^4-2UE^3+U^2E^2-16E^2+16UE-3U^2=X^2-16X-3U^2,\qquad X=E^2-UE .
\]
So $E_3=\frac U2-\big(\frac{U^2}4+8+\sqrt{64+3U^2}\big)^{1/2}$. For $U=2$ this is $1-(9+\sqrt{76})^{1/2}>-3.2093$. All other eigenvalues with three electrons are larger (Appendix~\ref{app:ring}). With $E_4=-2\sqrt2<-2.8284$ we get \eqref{eq:binding}: $2E_3-E_2-E_4>-6.4186+3.627+2.8284>0.036$.

(c) We have $G_3=\frac12(2E_3-E_2-E_4)>0.018$. From (a) we get $0.399<\mu_0<0.400$ and $E_2-2\mu_0=2E_2-E_4<-4.425$. With $E_5=E_3+2$, $E_6=E_2+4$, $E_7=E_1+6=4$ and $E_8=8$ all of $G_0,G_1,G_5,G_6,G_7,G_8$ are larger than $1.2$. The smallest one is $G_5>-1.2093-2.000+4.425$. The second eigenvalues are $-2$ for $n=2$ and $-2.6858\dots$ for $n=4$ (Appendix~\ref{app:ring}).

(d) $\phi_2$ is invariant under all symmetries of the ring, and $\phi_4$ changes its sign under $r\mapsto r+1$ and under the reflections that fix two sites. The reflection that fixes $r$ and $r+2$ leaves $c_{r\uparrow}c_{r'\downarrow}$ unchanged for $r'=r$ and $r'=r+2$, so these matrix elements vanish. It exchanges $r+1$ and $r-1$, so the elements for $r'=r+1$ and $r'=r-1$ have opposite signs. The rotation gives the factor $(-1)^r$ in \eqref{eq:dwave}. The value $|a_0|=0.3407\dots$ is computed from the eigenvectors of the two $3\times3$ matrices above, see Appendix~\ref{app:ring}.
\end{proof}

\subsection{Two rings with a weak hopping}\label{sec:tworings}
The interaction of two rings that we calculate here also occurs in Cao's Model~S \cite{Cao}. In his notation the number $V$ below is $4A_0$, and $u$ is $2B_0$. We give a direct estimate of the sign of $V$. Let two rings $A$ and $B$ be joined by $-\epsilon\sum_{r,\sigma}(c^\dagger_{Ar\sigma}c_{Br\sigma}+c^\dagger_{Br\sigma}c_{Ar\sigma})$. At $\epsilon=0$ and with the energy $h-\mu_0n$ on each ring, the ground space is spanned by the four products of $\phi_2$ and $\phi_4$, by Lemma~\ref{lem:ring}(c). Second-order perturbation theory gives an effective operator $\epsilon^2h_{AB}$ on this space, with
\begin{equation}\label{eq:hAB}
 h_{AB}=D_{44}\,|44\rangle\langle44|+D_{22}\,|22\rangle\langle22|+D_{24}\big(|42\rangle\langle42|+|24\rangle\langle24|\big)-u\big(|42\rangle\langle24|+|24\rangle\langle42|\big).
\end{equation}
With the $4\times4$ matrices (indices $r,r'$, one spin direction, the other one gives the same)
\begin{equation}\label{eq:Gmatrices}
\begin{aligned}
 \mathsf G_n^-(\tau)_{rr'}&=\ip{\phi_n}{c^\dagger_{r\sigma}e^{-\tau(h-\mu_0n-E_2+2\mu_0)}c_{r'\sigma}\phi_n},\\
 \mathsf G_n^+(\tau)_{rr'}&=\ip{\phi_n}{c_{r\sigma}e^{-\tau(h-\mu_0n-E_2+2\mu_0)}c^\dagger_{r'\sigma}\phi_n},\\
 \mathsf F(\tau)_{rr'}&=\ip{\phi_2}{c_{r\uparrow}e^{-\tau(h-\mu_0n-E_2+2\mu_0)}c_{r'\downarrow}\phi_4}
\end{aligned}
\end{equation}
(in the exponent $n$ is the number operator) one finds
\begin{equation}\label{eq:couplings}
\begin{aligned}
 -D_{44}&=4\int_0^\infty\!\tr\mathsf G_4^-\mathsf G_4^+\,d\tau,\qquad -D_{22}=4\int_0^\infty\!\tr\mathsf G_2^-\mathsf G_2^+\,d\tau,\\
 -D_{24}&=2\int_0^\infty\!\tr\big(\mathsf G_4^-\mathsf G_2^++\mathsf G_4^+\mathsf G_2^-\big)d\tau,\qquad u=2\int_0^\infty\!\sum_{r,r'}\mathsf F_{rr'}^2\,d\tau>0 .
\end{aligned}
\end{equation}
The sign of the last term in \eqref{eq:hAB} comes from the two equations
\[
 c^\dagger_{B}c_{A}c^\dagger_{B}c_{A}=-c^\dagger_Bc^\dagger_B\,c_Ac_A,\qquad\ip{\phi_4}{c^\dagger_{r\sigma}\cdots c^\dagger_{r'\sigma'}\phi_2}=\ip{\phi_2}{c_{r'\sigma'}\cdots c_{r\sigma}\phi_4},
\]
together with the fact that $\phi_2$ and $\phi_4$ are singlets, and that $\mathsf F(\tau)$ is a symmetric matrix. The latter follows as in Lemma~\ref{lem:ring}(d): the operator between the two electron operators commutes with all symmetries of the ring, so $\mathsf F(\tau)$ has the same pattern as \eqref{eq:dwave}.

\begin{lemma}[Pairs on neighboring rings repel each other]\label{lem:repel}
For $U=2$ we have $V:=D_{22}+D_{44}-2D_{24}>0$.
\end{lemma}
\begin{proof}
The ground states with three electrons have the energy $G_3$ on each ring, and $2G_3=2E_3-E_2-E_4<0.038$. Written with the eigenvectors of $h$, the numbers $-D_{44}$, $-D_{22}$ and $-D_{24}$ are sums of squares of matrix elements of the hopping, divided by positive energies. So we get a lower bound if we keep in $-D_{24}$ only the lowest intermediate states, with three electrons on both rings:
\begin{equation}\label{eq:D24lower}
 -D_{24}\ge\frac{Z}{2G_3},\qquad Z=\sum_\sigma\sum_{r,r'}\ip{\phi_4}{c^\dagger_{r\sigma}\Pi_3c_{r'\sigma}\phi_4}\,\ip{\phi_2}{c_{r\sigma}\Pi_3c^\dagger_{r'\sigma}\phi_2} ,
\end{equation}
where $\Pi_3$ is the projection onto the four ground states with three electrons. (This is the square of the norm of $\Pi_3\otimes\Pi_3$ applied to the hopping from $\phi_4\otimes\phi_2$.) In Appendix~\ref{app:ring} we find $Z>1.8$, so $-2D_{24}>90$. On the other hand the square of the norm of the hopping applied to $\phi_4\otimes\phi_4$ is at most $4$. In $-D_{44}$ each term of this sum of squares is divided by the energy of its intermediate state, which is at least $G_3+G_5>1.2$. So $-D_{44}<4$, and in the same way $-D_{22}\le4/(G_1+G_3)<4$. So $V>90-4-4>0$. (The value is $V=98.99\dots$)

\emph{The bound $4$.} The square of the norm is $\sum_\sigma2\tr\rho_\sigma(1-\rho_\sigma)$ with the one-particle density matrix $\rho_\sigma$ of $\phi_4$ for one spin, and $\tr\rho(1-\rho)\le4\cdot\frac14$ for a $4\times4$ matrix with $0\le\rho\le1$. The same holds for $\phi_2$.
\end{proof}

\subsection{The cell}\label{sec:cellstates}
Let $m\ge4$ be even. For an even cell, $\varepsilon_x=1$, let $H_x$ be the operator \eqref{eq:Hx} with $U=2$. Up to a constant it is the sum of the $m$ rings with the energy $h-(\frac U2+\nu)n$ each, and of the hopping $t_2$ between the rings of the cycle. For an odd cell it is the image of this operator under particles and holes.

\begin{lemma}[Two ground states of a cell]\label{lem:cell}
For each even $m\ge4$ there is $t_2^*(m)>0$, and for $0<t_2\le t_2^*(m)$ there is a number $\nu_0=\nu_0(m,t_2)$ with the following properties. Let $\nu=\nu_0$ and let $x$ be an even cell.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item The ground space of $H_x$ has dimension two. It is spanned by a state $\ket{o}_x$ with $4m$ electrons and a state $\ket{p}_x$ with $4m-2$ electrons. Both are spin singlets and real. The rest of the spectrum lies higher by at least a number $g_0(m,t_2)>0$.
\item For $t_2\to0$ and fixed $m$ we have, with a suitable choice of the signs, $\ket o_x\to\phi_4\otimes\dots\otimes\phi_4$ and $\ket p_x\to m^{-1/2}\sum_{a=1}^m\ket{a}$, where in $\ket a$ the ring $a$ is in the state $\phi_2$ and all others are in the state $\phi_4$.
\end{enumerate}
For odd cells the images of these states under particles and holes have $4m$ and $4m+2$ electrons, and the same statements hold.
\end{lemma}
\begin{proof}
For $t_2=0$ and $\nu=\nu_{\rm r}:=\mu_0-\frac U2$ the ground space $\cG$ of $H_x$ is spanned by the products in which each ring is in the state $\phi_2$ or $\phi_4$, and the next eigenvalue is higher by $G_3>0.018$, by Lemma~\ref{lem:ring}. We regard the rings in the state $\phi_2$ as particles (\emph{pairs}) on the cycle with $m$ points. The hopping between the rings has no matrix elements inside $\cG$. We write $\nu=\nu_{\rm r}+t_2^2\nu'$. Degenerate perturbation theory for a finite matrix says that the lowest $2^m$ eigenvalues of $H_x$ are, up to a common constant, $t_2^2$ times the eigenvalues of
\begin{equation}\label{eq:pairsincell}
 h'=\sum_{a}h_{a,a+1}+2\nu'\hat q=mD_{44}+\big(2D_{24}-2D_{44}+2\nu'\big)\hat q+V\sum_a\hat q_a\hat q_{a+1}-u\sum_a\big(s_a^+s_{a+1}^-+s_{a+1}^+s_a^-\big)
\end{equation}
plus an error $o(t_2^2)$, where $\hat q_a$ is $1$ if there is a pair on the ring $a$ and $0$ else, $\hat q=\sum_a\hat q_a$, and $s_a^+$ creates a pair. (Second order can join only a ring and itself or two neighboring rings, since after two hops each ring must have two or four electrons again. For $m\ge4$ each two neighboring rings are joined by one term.) The convergence of the eigenvectors follows for eigenvalues of $h'$ without degeneracy in their sector.

\emph{One pair.} In the sector $\hat q=1$ the operator $-u\sum(\cdots)$ has the simple lowest eigenvalue $-2u$ with the eigenvector $m^{-1/2}\sum_a\ket a$. We choose $\nu'=\nu'_0$ such that $2D_{24}-2D_{44}+2\nu'_0-2u=0$. Then $h'-mD_{44}$ vanishes in the lowest states with $\hat q=0$ and $\hat q=1$.

\emph{More pairs.} For $\hat q=q\ge2$ a state is a symmetric function $f$ of $q$ points of the cycle that vanishes if two of them agree. We have $V\ge0$ by Lemma~\ref{lem:repel}, and
\begin{align*}
 \ip f{(h'-mD_{44})f}&\ge2uq\norm f^2-u\sum_{i=1}^q\sum_{\pm}\ip{f}{f(\dots,a_i\pm1,\dots)}\\
 &=\frac u2\sum_{i=1}^q\sum_{\pm}\norm{f-f(\dots,a_i\pm1,\dots)}^2\ge0 .
\end{align*}
There is equality only for constant functions $f$, and these do not vanish if two points agree. So the lowest eigenvalue is positive for each $q\ge2$, that is, for the finitely many $q\le m$ it is at least a number $\delta_m>0$.

So for small $t_2$ and $\nu$ close to $\nu_{\rm r}+t_2^2\nu'_0$ the lowest eigenvalues in the sectors with $4m$ and $4m-2$ electrons are simple, and all others lie higher by at least $\frac12t_2^2\min(\delta_m,g'_m)$, where $g'_m$ is the gap of $h'$ in the sector $\hat q=1$. The difference of the two eigenvalues is a continuous and strictly monotone function of $\nu$, since the numbers of electrons differ by two, and it changes its sign close to $\nu_{\rm r}+t_2^2\nu_0'$. This defines $\nu_0$. A simple eigenvalue in a sector with a given even number of electrons belongs to a singlet, because the spin commutes with $H_x$. The matrices are real, so the states can be chosen real. For odd cells use $c_{xi\sigma}\mapsto\kappa_ic^\dagger_{xi\sigma}$.
\end{proof}

\begin{corollary}[The pair operator of a cell]\label{cor:amplitude}
We use the ring $a=1$ of each cell. Let $f_{(r,1),(r',1)}=\frac12(-1)^r(\delta_{r',r+1}-\delta_{r',r-1})$, and $f_{ij}=0$ for all other pairs of sites. For every cell let
\begin{equation}\label{eq:Deltax}
 \Delta_x=\sum_{i,j\in\cC}f_{ij}\,c_{xi\uparrow}c_{xj\downarrow}.
\end{equation}
Let $x$ be an even cell. Then $\ip{p}{\Delta_x\,o}\to 4a_0/\sqrt m$ for $t_2\to0$, up to a sign that depends on the choice of the states. So $\ip{p}{\Delta_x\,o}\ne0$ for $0<t_2\le t_2^*(m)$, if we make $t_2^*(m)$ smaller where necessary.
\end{corollary}

\begin{remark}\label{rem:U}
In what follows we only use Lemma~\ref{lem:cell} and Corollary~\ref{cor:amplitude}, and from Lemma~\ref{lem:ring} that the numbers $G_n$, $n\ne2,4$, are positive and that $a_0\ne0$, but not their values. All inequalities that enter are strict, and they concern finite matrices that depend continuously on $U$. So these statements hold for all $U$ in an open interval around $2$, with constants that depend on $U$. The interval is probably much larger: the inequality $2E_3>E_2+E_4$ holds for $0<U<4.58\dots$, see \cite{TK,YTK}, and \cite{Cao} for a proof. The numbers in Lemma~\ref{lem:ring} are those for $U=2$.
\end{remark}

\section{An infrared bound for the pair field}\label{sec:infrared}

In this section there is no vector potential and no external field, $A=0$ and $h=0$. Corollary~\ref{cor:operator} is a bound for the pair operators $\hat p_k$ of the windows, with the bad factor $1/t'^2$. We now
turn it into a bound for the pair field on the doublets of the cells. The factor is compensated, because this field commutes
with $H$ up to terms of the order $t'$, and because cells are rarely outside of their doublets.
The argument is adapted from Cao's spectral estimates and his treatment of the excited states of the cells \cite{Cao}. We use one short window of constant length, the pair operator on the doublets without a rotation, and we need only the total weight of a small neighborhood of $k=0$.

\paragraph{Assumptions and notation.} The cell is the one of Section~\ref{sec:cell}, it is fixed, $0<t_2\le t_2^*(m)$, and $\nu_0$ is the number of Lemma~\ref{lem:cell}. We assume that $|\nu-\nu_0|\le C_\nu t'^2$.
The temperature is $T=1/\beta=\vartheta t'^2$ with $0<\vartheta\le1$. Constants $C$ may now also depend on $C_\nu$, but not on $t'$, $L$, $\vartheta$, $k$, $\delta$. For $k\in\Lambda^*$ we write $|k|$ for the length of its representative in $(-\pi,\pi]^d$, here and in Sections~\ref{sec:orderxy} and~\ref{sec:final}.
Results for $T=0$ follow by $\beta\to\infty$ on a fixed torus, since all bounds are uniform in $\vartheta$.

$Q_x$ is the projection onto the orthogonal complement of the doublet $\{|o\rangle_x,|p\rangle_x\}$ of the cell $x$. Let $K_x$ be $H_x$ at $\nu=\nu_0$ minus its lowest eigenvalue. Then
$K_x(1-Q_x)=0$ and $K_x\ge g_0Q_x$. Up to a constant,
\begin{equation}\label{eq:Hsplit}
 H=\mathcal K+t'\sum_bK_b+(\nu-\nu_0)\sum_xM_x,\qquad\mathcal K=\sum_xK_x,\quad M_x=-\varepsilon_x\sum_i(n_{xi}-1).
\end{equation}
The pair field $P_x$ is $|p\rangle\langle o|+|o\rangle\langle p|$ on the doublet and $0$ on its complement, so $P_xQ_x=Q_xP_x=0$ and
\begin{equation}\label{eq:commK}
 [\mathcal K,P_x]=0 .
\end{equation}
For odd cells the signs of the states are chosen such that $(1-Q_x)\Phi_x(1-Q_x)=\alpha P_x$ for all $x$ with the same number $\alpha\ne0$, which is the number $\langle p|\Delta_xo\rangle$ of
Corollary~\ref{cor:amplitude} for an even cell. The operators $P_x$, $x\in\Lambda$, commute with each other. For any family of operators $O_x$ let
\[
 O_k=N^{-1/2}\sum_xe^{\mathrm ik\cdot x}O_x\qquad(k\in\Lambda^*),\qquad\text{so that}\qquad
 \sum_{k\in\Lambda^*}\langle O_k^\dagger O_k\rangle=\sum_x\langle O_x^\dagger O_x\rangle .
\]
In particular $T_k=N^{-1/2}\sum_xe^{\mathrm ik\cdot x}P_x$. This operator is normal, and we write $\varrho_k=\langle T_k^\dagger T_k\rangle^{1/2}=\langle T_kT_k^\dagger\rangle^{1/2}$.

\begin{theorem}[Infrared bound]\label{thm:infrared}
There are $C<\infty$ and $t'_1\in(0,1]$ such that for $0<t'\le t'_1$, all even $L\ge4$, and $0<\delta\le1$
\[
 \frac1N\sum_{0<|k|\le\delta}\langle T_k^\dagger T_k\rangle\le C\bigl(\delta^{d-1}+\vartheta\,\delta^{d-2}\bigr)+Ct',
\]
for $d=3$, $0\le\vartheta\le1$, and for $d=2$, $\vartheta=0$.
\end{theorem}

\subsection{Few cells are excited}

\begin{lemma}\label{lem:excited}
$\langle Q_x\rangle\le Ct'^2$ for every cell $x$.
\end{lemma}
\begin{proof}
The unitary operators of Lemma~\ref{lem:ph} map $H$ to itself and $Q_x$ to $Q_{x+e}$. So $q=\langle Q_x\rangle$ does not depend on $x$.
Let $F(O)=-T\log\Tr e^{-O/T}$. The Gibbs state $\rho$ of $H$ minimizes $\Tr\rho'H-TS(\rho')$. We compare it with the Gibbs state $\rho_0$ of $\mathcal K$. Each $K_b$ changes the parity of the
number of electrons in two cells, so $\Tr\rho_0K_b=0$, and $\|M_x\|\le C$. Hence $\langle H\rangle-TS(\rho)\le F(\mathcal K)+Ct'^2N$. On the other hand $\frac12\langle\mathcal K\rangle-TS(\rho)\ge F(\frac12\mathcal K)$. The difference is
\[
 \tfrac12\langle\mathcal K\rangle+t'\sum_b\langle K_b\rangle\le F(\mathcal K)-F(\tfrac12\mathcal K)+Ct'^2N
 =NT\log\frac{\Tr e^{-K_x/2T}}{\Tr e^{-K_x/T}}+Ct'^2N .
\]
The quotient is at most $1+Ce^{-g_0/2T}$, because the denominator is at least $2$. So the first term on the right side is at most $CNTe^{-g_0/2T}\le CNT^2\le CNt'^2$. The states of the doublet have an even number of electrons. So for $b\ni x$
we have $(1-Q_x)K_b(1-Q_x)=0$ and $|\langle K_b\rangle|\le2\|K_b\|q^{1/2}$. Together, $\frac12g_0q\le Ct'q^{1/2}+Ct'^2$, and this gives $q\le Ct'^2$.
\end{proof}

We say that an operator $O$ is \emph{odd in the cell $y$} if it anticommutes with the parity $(-1)^{\sum_in_{yi}}$ of the number of electrons in $y$. Then $(1-Q_y)O(1-Q_y)=0$, and the lemma gives
\begin{equation}\label{eq:odd}
 |\langle O\rangle|\le2\|O\|\,\langle Q_y\rangle^{1/2}\le Ct'\|O\| .
\end{equation}

\subsection{The pair field inside of the pair source}

We fix the length $s$ of the windows. Let $\mathring p_x$ be the operator $\hat p_x$ of Section~\ref{sec:domination} for $t'=0$, $\nu=\nu_0$. It acts only on the cell $x$. On the doublet $K_x=0$, so for an even cell
\begin{equation}\label{eq:a}
 a:=\langle p|\mathring p_xo\rangle=\int_0^s\!\!\int_0^s\!dt_1dt_2\sum_{i,j}f_{ij}\,\langle p|\mathcal T'[c_{xi\uparrow}(t_1)c_{xj\downarrow}(t_2)]\,o\rangle=s^2\bigl(\alpha+O(s)\bigr).
\end{equation}
So there is $s_1\in(0,s_0]$ with $|a|\ge\frac12|\alpha|s^2$ for $0<s\le s_1$. We choose $s\in[\frac12s_1,s_1]$ such that $N_{\rm w}=\beta/s$ is an integer. This is possible, and $\beta\ge5s$, if $t'\le t'_1$ is small, because
$\beta\ge1/t'^2$. All constants are uniform for these $s$.

\begin{lemma}\label{lem:split}
$\hat p_x=aP_x+X_x+X_x^\dagger+Y_x$ with $X_x=Q_x\mathring p_x(1-Q_x)$, an even operator of the cell $x$ with $\|X_x\|\le C$, and
\begin{equation}\label{eq:small}
 \langle X_xX_x^\dagger\rangle\le Ct'^2,\qquad\langle Y_x^\dagger Y_x\rangle\le Ct'^2 .
\end{equation}
\end{lemma}
\begin{proof}
$\mathring p_x$ changes the number of electrons by $\pm2$. For an even cell its matrix elements inside of the doublet are therefore $a$ between $o$ and $p$ in both directions, since it is Hermitian and real, and $0$ on the diagonal. An odd cell is the image of an even
cell under $c_{i\sigma}\mapsto\kappa_ic^\dagger_{i\sigma}$. Under this map both $\Phi_x$ and $\mathring p_x$ go to minus the corresponding operators of the odd cell, because of the factor $\varepsilon_x$. So the ratio of their matrix elements in the doublet is the same, and
$(1-Q_x)\mathring p_x(1-Q_x)=aP_x$ for all $x$. We set $Y_x=Q_x\mathring p_xQ_x+(\hat p_x-\mathring p_x)$.

In the series in the proof of Lemma~\ref{lem:quasi}(a) all terms that contain a $K_b$ have a factor $t'$, those that contain $(\nu-\nu_0)M_x$ a factor $t'^2$. So $\|\hat p_x-\mathring p_x\|\le Ct'$. Now \eqref{eq:small} follows from Lemma~\ref{lem:excited}, since
$X_xX_x^\dagger=Q_x\mathring p_x(1-Q_x)\mathring p_xQ_x\le CQ_x$ and $|Q_x\mathring p_xQ_x|^2\le CQ_x$.
\end{proof}

$X_x$ itself is not small: applied to a state of the doublet it gives an excited state with a norm of the order one. It is only small to the left, and this will be enough.

\subsection{The pair field changes slowly}

\begin{lemma}\label{lem:commutator}
Let $D_k=\bigl\langle[T_k^\dagger,e^{sH}T_ke^{-sH}]\bigr\rangle+\bigl\langle[T_k,e^{sH}T_k^\dagger e^{-sH}]\bigr\rangle$. Then $|D_k|\le Ct'^2$ for all $k$.
\end{lemma}
\begin{proof}
It is enough to show that $\sum_x\bigl|\langle[P_x,e^{sH}P_ye^{-sH}]\rangle\bigr|\le Ct'^2$ for each $y$. Since $P_x$ and $P_y$ commute, we may subtract $P_y$, and
\[
 e^{sH}P_ye^{-sH}-P_y=\int_0^sd\tau\,e^{\tau H}[H,P_y]e^{-\tau H},\qquad[H,P_y]=t'\sum_{b\ni y}[K_b,P_y]+(\nu-\nu_0)[M_y,P_y]
\]
by \eqref{eq:commK}. The last term contributes at most $Ct'^2$ to the sum over $x$, by Lemma~\ref{lem:quasi}(a) and \eqref{eq:comm}. In the first term we write
\[
 e^{\tau H}[K_b,P_y]e^{-\tau H}=O_b(\tau)+O_b'(\tau),\qquad O_b(\tau)=e^{\tau\mathcal K}[K_b,P_y]e^{-\tau\mathcal K}.
\]
As in the last proof $|O_b'(\tau)|_y\le Ct'$. So $\sum_x\|[P_x,O'_b(\tau)]\|\le Ct'$, and with the factor $t'$ in front this is a contribution $Ct'^2$. The operator $O_b(\tau)$ acts only on the two cells of $b$, it is bounded, and it is odd in both
of them, since $K_b$ is odd and $P_y$, $\mathcal K$ are even in each cell. So $[P_x,O_b(\tau)]=0$ unless $x\in b$, and for $x\in b$ it is again odd in the cells of $b$. By \eqref{eq:odd} its mean value is at most $Ct'$. With the factor $t'$
in front we get $Ct'^2$ again.
\end{proof}

We need a Cauchy--Schwarz inequality that is adapted to the quantity $\mathfrak q$ in \eqref{eq:m}. Let $|j\rangle$, $E_j$, $p_j$ and $\mathfrak m(E)$ be as there and
\[
 \mathfrak n(O)=\sum_{j,l}p_j\,\mathfrak m(E_l-E_j)^{-1}|\langle l|O|j\rangle|^2,\qquad\text{so that}\qquad|\langle O^\dagger O'\rangle|\le\mathfrak n(O)^{1/2}\,\mathfrak q(O')^{1/2}.
\]

\begin{lemma}\label{lem:spectral}
$\mathfrak n(T_k)\le4D_k+20\,\dfrac s\beta\,\varrho_k^2\le Ct'^2\,(1+\vartheta\,\varrho_k^2)$.
\end{lemma}
\begin{proof}
Let $W_{jl}=|\langle l|T_k|j\rangle|^2+|\langle j|T_k|l\rangle|^2$. This is symmetric, and $\sum_{j,l}p_jW_{jl}=\langle T_k^\dagger T_k+T_kT_k^\dagger\rangle=2\varrho_k^2$. In the sum
\[
 \mathfrak n(T_k)\le\mathfrak n(T_k)+\mathfrak n(T_k^\dagger)=\sum_{j,l}p_j\,\mathfrak m(E_l-E_j)^{-1}W_{jl}
\]
consider a pair of states with $E=E_l-E_j>0$. We have
\[
 \mathfrak m(E)=\frac{1-e^{-(\beta-s)E}}{e^{sE}-1},\qquad \mathfrak m(-E)=e^{\beta E}\mathfrak m(E),\qquad p_l=e^{-\beta E}p_j,
\]
so the term with $j$ and $l$ exchanged is not larger than the term itself. For $E=0$ we have $\mathfrak m(0)^{-1}=s/(\beta-s)$. Put $r=1-e^{-(\beta-s)E}\le1-e^{-\beta E}$. Then
\[
 \frac1r=r+\frac{1-r^2}r\le r+\frac{2(1-r)}r=r+\frac2{e^{(\beta-s)E}-1}\le1-e^{-\beta E}+\frac2{(\beta-s)E},
\]
and with $e^{sE}-1\le sEe^{sE}$ and $e^{sE}-1\le \mathfrak m(E)^{-1}$
\[
 \frac1{\mathfrak m(E)}\le(1-e^{-\beta E})(e^{sE}-1)+\frac{2s}{\beta-s}\Bigl(1+\frac1{\mathfrak m(E)}\Bigr).
\]
Since $\beta\ge5s$, we have $2s/(\beta-s)\le\frac12$, and so $\mathfrak m(E)^{-1}\le2(1-e^{-\beta E})(e^{sE}-1)+\frac{4s}{\beta-s}$. On the other hand, with $E=E_l-E_j$ in each term,
\begin{align*}
 D_k&=\sum_{j,l}(p_j-p_l)\,e^{sE}\,W_{jl}=\sum_{E_l>E_j}(p_j-p_l)\bigl(e^{sE}-e^{-sE}\bigr)W_{jl}\\
 &\ge\sum_{E_l>E_j}p_j(1-e^{-\beta E})(e^{sE}-1)W_{jl}.
\end{align*}
In particular $D_k\ge0$. Altogether $\mathfrak n(T_k)\le4D_k+\frac{8s}{\beta-s}\,2\varrho_k^2\le4D_k+20\frac s\beta\varrho_k^2$. The second inequality follows from Lemma~\ref{lem:commutator} and $\beta^{-1}=\vartheta t'^2$.
\end{proof}

\subsection{Proof of Theorem \ref{thm:infrared}}

Let $k\in\Lambda^*$, $k\ne0$, with $k\in[-\pi,\pi]^d$. Then $\mathcal E(k)=\sum_e|1-e^{\mathrm ik_e}|^2\ge4|k|^2/\pi^2$. By Lemma~\ref{lem:split}
\begin{equation}\label{eq:four}
 a\,\varrho_k^2=\langle T_k^\dagger\hat p_k\rangle-\langle T_k^\dagger X_k\rangle-\langle T_k^\dagger X'_k\rangle-\langle T_k^\dagger Y_k\rangle,\qquad X'_x=X_x^\dagger .
\end{equation}

\paragraph{The main term.} By Lemma~\ref{lem:spectral} and Corollary~\ref{cor:operator}
\[
 |\langle T_k^\dagger\hat p_k\rangle|\le\mathfrak n(T_k)^{1/2}\,\mathfrak q(\hat p_k)^{1/2}\le Ct'(1+\vartheta\varrho_k^2)^{1/2}\cdot\frac C{t'|k|}\le\frac C{|k|}\bigl(1+\sqrt\vartheta\,\varrho_k\bigr).
\]
\emph{The factors $t'$ have cancelled.}

\paragraph{The remainders.} Let $\sigma_k^2=\langle X_kX_k^\dagger\rangle+\langle X_k'^\dagger X'_k\rangle+\langle Y_k^\dagger Y_k\rangle$. The last two terms of \eqref{eq:four} are at most $2\varrho_k\sigma_k$. For the term with $X_k$ we exchange the factors, as in \cite{Cao}:
\[
 \langle T_k^\dagger X_k\rangle=\langle X_kT_k^\dagger\rangle+\frac1N\sum_x\langle[P_x,X_x]\rangle ,
\]
because even operators of different cells commute. By the Cauchy--Schwarz inequality the first term is at most $\sigma_k\varrho_k$. In the second one $P_xX_x=P_xQ_xX_x=0$ and
$|\langle X_xP_x\rangle|=|\langle Q_xX_xP_x\rangle|\le C\langle Q_x\rangle^{1/2}\le Ct'$.

\paragraph{Summary for one $k$.} Together
\[
 |a|\,\varrho_k^2\le\frac C{|k|}\bigl(1+\sqrt\vartheta\,\varrho_k\bigr)+3\varrho_k\sigma_k+Ct' .
\]
We use $uv\le\varepsilon u^2+v^2/(4\varepsilon)$ for the terms that are linear in $\varrho_k$ and obtain
\begin{equation}\label{eq:onek}
 \varrho_k^2\le C\Bigl[\frac1{|k|}+\frac\vartheta{|k|^2}+\sigma_k^2+t'\Bigr]\qquad\text{for all }k\in\Lambda^*,\ k\ne0 .
\end{equation}

\paragraph{The sum over $k$.} The number of $k\in\Lambda^*$ with $2^{-j-1}<|k|\le2^{-j}$ is at most $CN2^{-jd}$ if $2^{-j}\ge2\pi/L$, and it is zero otherwise. So the first term of \eqref{eq:onek} contributes at most
$C\sum_{j:\,2^{-j}\le2\delta}2^{-j(d-1)}\le C\delta^{d-1}$ to the mean over the $k$ with $0<|k|\le\delta$, and for $d=3$ the second term contributes at most $C\vartheta\delta^{d-2}$. By Lemma~\ref{lem:split}
\[
 \frac1N\sum_{k\in\Lambda^*}\sigma_k^2=\frac1N\sum_x\bigl(2\langle X_xX_x^\dagger\rangle+\langle Y_x^\dagger Y_x\rangle\bigr)\le Ct'^2 .
\]
This proves the theorem for $\vartheta>0$ and $d=3$, with constants that do not depend on $\vartheta$.

Let now $\vartheta\to0$ on a fixed torus. We sum \eqref{eq:onek} over $0<|k|\le\delta$ and use the bound for the sum of the $\sigma_k^2$, which is uniform in $\vartheta$. After that only the fixed operators $T_k$ are left on the left side, and their mean values converge to those in the mean of the ground states. The sum of the terms $\vartheta/|k|^2$ tends to zero, since there are finitely many $k$. So the bound holds for $\vartheta=0$, also for $d=2$.\hfill$\square$

\section{Second order in the hopping between cells}\label{sec:effective}

The local rotation of this section, the absorption of the remaining terms by the gap of the cells, and the reduction to a state on the doublets by a product of completely positive maps are used as in Cao \cite{Cao}. We need less, only a bound for the energy per cell of the resulting state, and we give the proofs for our cells.

In this section the cell ($U$, $m$, $t_2$) is fixed. $C$ denotes constants that depend on $d$ and on the cell, never on $t'$, $L$ or the temperature. In \eqref{eq:Hx} we take $\nu=\nu_0+\nu_1t'^2$, with $\nu_0$ from Lemma~\ref{lem:cell} and a number $\nu_1$ in the bounded interval \eqref{eq:nu1}. After subtracting a constant, \eqref{eq:H} is
\[
 H=H_0+t'K+t'^2G,\qquad H_0=\sum_x h_x,\quad K=\sum_b K_b,\quad G=\sum_x G_x .
\]
Here $h_x\ge 0$ is $H_x$ at $\nu=\nu_0$, shifted so that its lowest eigenvalue is $0$, and $G_x=-\varepsilon_x\nu_1\sum_i(n_{xi}-1)$. We use the following facts from Lemma~\ref{lem:cell}.
\begin{itemize}
\item The kernel of $h_x$ is spanned by two vectors $\ket o,\ket p$ with real coefficients in the occupation basis, both with an even number of electrons. $\Pi_x$ is the projection onto it, $Q_x=1-\Pi_x$, and $h_x\ge g_0Q_x$ with $g_0>0$.
\item For even $x$ the vector $\ket o$ has $4m$ electrons and $\ket p$ has $4m-2$. The cells of odd parity are the images under $c_{xi\sigma}\mapsto\kappa_i c^\dagger_{xi\sigma}$.
\end{itemize}
For a bond $b=(x,y)$ put $\Pi_b=\Pi_x\Pi_y$. For a finite set $X$ of cells put $\Pi_X=\prod_{x\in X}\Pi_x$, so that $1-\Pi_X\le\sum_{x\in X}Q_x$. We assume $L\ge4$, so two cells are joined by at most one bond.

\subsection{The effective interaction of two cells}
Since $K_b$ changes the parity of the number of electrons in both cells of $b$,
\begin{equation}\label{eq:parity}
 \Pi_bK_b\Pi_b=0 .
\end{equation}
Let $R_b$ be the inverse of $h_x+h_y$ on the range of $1-\Pi_b$, and $R_b=0$ on the range of $\Pi_b$. Define
\begin{equation}\label{eq:heffb}
 \mathfrak h_b=-\Pi_bK_bR_bK_b\Pi_b .
\end{equation}

\begin{lemma}\label{lem:heff}
Choose the sign of the vector $\ket p$ in the odd cells suitably (the same choice for all odd cells). With $S^z=\frac12(\ket o\bra o-\ket p\bra p)$, $S^x=\frac12(\ket o\bra p+\ket p\bra o)$, and $S^y=-\mathrm i[S^z,S^x]$ on each doublet,
\[
 \mathfrak h_b=-2u\,(S^x_xS^x_y-S^y_xS^y_y)-K_z\,S^z_xS^z_y-\tfrac12 K_1\,(S^z_x+S^z_y)+\mathrm{const},
\]
where $u\ge0$, $K_z\ge0$ and $K_1\in\R$ do not depend on $b$. The formulas are \eqref{eq:uK}.
\end{lemma}
\begin{proof}
Let $x$ be the even and $y$ the odd cell of $b$. Let $\mathcal F$ be the Fock space of one cell, with operators $c_a$, $a=(i,\sigma)$, and $\gamma=(-1)^{N}$. We realize the two cells on $\mathcal F\otimes\mathcal F$ by $c_{x,a}=c_a\otimes1$ and $c_{y,a}=\gamma\otimes\hat c_a$. In the second factor we choose the particle-hole transformed basis, in which $\hat c_a=\kappa_ic^\dagger_a$. By the choice of the odd cells, $h_x$ and $h_y$ are then given by the same real matrix $h$, and $\ket o,\ket p$ by the same real vectors, up to the sign of $\ket p$ in the second factor. Since $\kappa_i^2=1$,
\[
 K_b=s_b\sum_a\big(c^\dagger_a\gamma\otimes c^\dagger_a+\gamma c_a\otimes c_a\big).
\]
Let $E$ be the projection onto the doublet in $\mathcal F$ and $e_\tau=e^{-\tau h}$. The operator $h$ is strictly positive on vectors of odd parity, so by \eqref{eq:parity}
\[
 \Pi_bK_bR_bK_b\Pi_b=\int_0^\infty \Pi_bK_b\,(e_\tau\otimes e_\tau)\,K_b\Pi_b\,d\tau .
\]
On vectors of even parity $\gamma=1$, on vectors of odd parity $\gamma=-1$. Therefore the right factor $K_b\Pi_b$ equals $s_b\sum_a(c^\dagger_a\otimes c^\dagger_a-c_a\otimes c_a)\Pi_b$, and the left factor acts on odd$\,\otimes\,$odd as $s_b\,\Pi_b\sum_{a'}(-c^\dagger_{a'}\otimes c^\dagger_{a'}+c_{a'}\otimes c_{a'})$. With $X^{\otimes2}=X\otimes X$ this gives
\begin{multline*}
 \Pi_bK_b(e_\tau\otimes e_\tau)K_b\Pi_b=\sum_{a,a'}\Big[(Ec^\dagger_{a'}e_\tau c_aE)^{\otimes2}+(Ec_{a'}e_\tau c^\dagger_aE)^{\otimes2}\\
 -(Ec_{a'}e_\tau c_aE)^{\otimes2}-(Ec^\dagger_{a'}e_\tau c^\dagger_aE)^{\otimes2}\Big].
\end{multline*}
By conservation of the number of electrons there are real numbers $\alpha,\beta,\tilde\beta$, depending on $a,a',\tau$, with
\begin{align*}
 Ec_{a'}e_\tau c_aE&=\alpha_{a'a}(\tau)\,\ket p\bra o, & Ec^\dagger_{a'}e_\tau c^\dagger_aE&=\alpha_{aa'}(\tau)\,\ket o\bra p,\\
 Ec^\dagger_{a'}e_\tau c_aE&=\beta^o\ket o\bra o+\beta^p\ket p\bra p, & Ec_{a'}e_\tau c^\dagger_aE&=\tilde\beta^o\ket o\bra o+\tilde\beta^p\ket p\bra p .
\end{align*}
The second formula is the transpose of the first. For $r,s\in\{o,p\}$ put
\begin{equation}\label{eq:uK}
 u=\int_0^\infty\sum_{a,a'}\alpha_{a'a}^2\,d\tau,\qquad K_{rs}=\int_0^\infty\sum_{a,a'}\big(\beta^r\beta^s+\tilde\beta^r\tilde\beta^s\big)d\tau,\qquad
 \begin{aligned}K_z&=K_{oo}+K_{pp}-2K_{op},\\ K_1&=K_{oo}-K_{pp}.\end{aligned}
\end{equation}
The pair part of $\mathfrak h_b$ is $+u\,(\ket p\bra o^{\otimes2}+\ket o\bra p^{\otimes2})$. We replace $\ket p$ by $-\ket p$ in the odd cells. Then it becomes $-u\,(\ket p\bra o^{\otimes2}+\ket o\bra p^{\otimes2})=-2u(S^x_xS^x_y-S^y_xS^y_y)$. The diagonal part does not change. It is $-\sum_{r,s}K_{rs}\,\ket r\bra r\otimes\ket s\bra s$. Insert $\ket o\bra o=\frac12+S^z$ and $\ket p\bra p=\frac12-S^z$. The coefficient of $S^z_xS^z_y$ is $-K_z$ and the linear part is $-\frac12K_1(S^z_x+S^z_y)$. Finally $K_z=\int\sum[(\beta^o-\beta^p)^2+(\tilde\beta^o-\tilde\beta^p)^2]\,d\tau\ge0$. Every bond joins an even and an odd cell, and $s_b^2=1$, so nothing depends on $b$.
\end{proof}

\begin{remark}\label{rem:sign}
The sign in the odd cells is the one that belongs to the fields $\Phi_x$ in \eqref{eq:pairgeneral}. The map $c_{xi\sigma}\mapsto\kappa_ic^\dagger_{xi\sigma}$ sends $\sum f_{ij}c_{i\uparrow}c_{j\downarrow}+{\rm h.c.}$ to itself if $\kappa_i\kappa_j=-1$ whenever $f_{ij}\ne0$, because $c^\dagger_{i\uparrow}c^\dagger_{j\downarrow}=-(c_{i\uparrow}c_{j\downarrow})^\dagger$. So with the factor $\varepsilon_x$ in $\Phi_x$, the operator $P_x=\ket o\bra p+\ket p\bra o$ that satisfies $\Pi_x\Phi_x\Pi_x=\alpha P_x$ with the same $\alpha$ in all cells is, in the odd cells, minus the image of the one in the even cells. This is the choice in Lemma~\ref{lem:heff}.
\end{remark}

\begin{lemma}\label{lem:smalldelta}
Let $u^{(1)}>0$ and $K^{(1)}_z$ be the numbers \eqref{eq:uK} for a cell that consists of one ring, with $\phi_4,\phi_2$ of Lemma~\ref{lem:ring} in place of $\ket o,\ket p$. For fixed even $m\ge4$ and $t_2\to0$
\[
 u\to u^{(1)},\qquad K_z\to\frac1m\,K^{(1)}_z .
\]
So for every $\Delta_0>0$ there are $m$ and $t_2$ with $u>0$ and $0\le K_z/2u\le\Delta_0$.
\end{lemma}
\begin{proof}
On vectors of odd parity the lowest eigenvalue of $h$ stays above a positive number for $t_2\to0$, because an odd number of electrons in the cell means an odd number on at least one ring (Lemma~\ref{lem:ring}(c)). So the integrals in \eqref{eq:uK} converge uniformly, and we may insert the limits in Lemma~\ref{lem:cell}(b) and $t_2=0$ in $e_\tau$. Then the rings evolve independently. Let the sites of $a$ and $a'$ lie on the rings $q$ and $q'$. If $q\ne q'$, two rings with an odd number of electrons are left, and all matrix elements vanish. Let $q=q'$, and denote by $\alpha^{(1)},\beta^{(4)},\beta^{(2)}$ the numbers for one ring. The vector $\ket p$ has the amplitude $m^{-1/2}$, up to a sign, for the pair on the ring $q$. So $\alpha=\pm m^{-1/2}\alpha^{(1)}$, $\beta^o=\beta^{(4)}$ and $\beta^p=\frac1m\beta^{(2)}+(1-\frac1m)\beta^{(4)}$. Hence $\beta^o-\beta^p=\frac1m(\beta^{(4)}-\beta^{(2)})$, and the same for $\tilde\beta$. The sum over the $m$ rings gives $m\cdot\frac1m\,u^{(1)}$ and $m\cdot\frac1{m^2}K_z^{(1)}$. By \eqref{eq:dwave} $\alpha^{(1)}$ does not vanish identically: at $\tau=0$ it contains $\ip{\phi_2}{c_{r\uparrow}c_{r+1,\downarrow}\phi_4}\ne0$. So $u^{(1)}>0$.
\end{proof}

In every cell $\varepsilon_x\sum_i(n_{xi}-1)$ is $0$ on $\ket o$ and $-2$ on $\ket p$. So $\Pi_xG_x\Pi_x=2\nu_1\ket p\bra p=\nu_1-2\nu_1S^z_x$. Each cell lies on $2d$ bonds. With
\begin{equation}\label{eq:nu1}
 \nu_1=-\tfrac d2\,K_1+\xi,\qquad\xi\in\R,\quad|\xi|\le u,
\end{equation}
the linear terms cancel up to the part with $\xi$. The constant terms add up to $NC_0$ with $C_0=\nu_1-\frac d4(K_{oo}+2K_{op}+K_{pp})$. \emph{From now on we write $G_x$ for $G_x-C_0$ and $H$ for $H-Nt'^2C_0$.} This changes no mean value, and $H=H_0+t'K+t'^2G$ remains true. Now
\begin{equation}\label{eq:heff}
 H_{\rm eff}:=\sum_b\mathfrak h_b+\sum_x\Pi_xG_x\Pi_x=-2u\sum_{b=(x,y)}\Big(S^x_xS^x_y-S^y_xS^y_y+\Delta\,S^z_xS^z_y\Big)-2\xi\sum_xS^z_x,\qquad \Delta=\frac{K_z}{2u}\ge0 .
\end{equation}
We consider $H_{\rm eff}$ as an operator on $(\mathbb C^2)^{\otimes N}$, the product of the doublets. The doublets are even, so operators on different doublets commute. By Lemma~\ref{lem:smalldelta} we may and do assume $u>0$. All constants $C$ are uniform in $\xi$.

\subsection{A rotation that removes the first order}
Put
\[
 \mathcal A_b=\Pi_bK_bR_b-R_bK_b\Pi_b,\qquad\mathcal A=\sum_b\mathcal A_b,\qquad V=e^{t'\mathcal A}.
\]
$\mathcal A$ is real and antisymmetric, so $V$ is unitary. $V$ conserves the number of electrons.

\begin{proposition}\label{prop:lower}
There are $t'_1>0$ and $C$ such that for $0<t'\le t'_1$ and all $L$
\begin{equation}\label{eq:lower}
 V^*HV\ \ge\ \tfrac12g_0\sum_xQ_x+t'^2\Big(\sum_b\Pi_b\mathfrak h_b\Pi_b+\sum_x\Pi_xG_x\Pi_x\Big)-C\,t'^3N .
\end{equation}
Moreover the ground state energies satisfy $E_0(H)\le t'^2E_0(H_{\rm eff})+C\,t'^3N$.
\end{proposition}
\begin{proof}
From $h\Pi=0$ one gets $(h_x+h_y)\mathcal A_b=-K_b\Pi_b$ and $\mathcal A_b(h_x+h_y)=\Pi_bK_b$, where \eqref{eq:parity} was used. So
\[
 [H_0,\mathcal A_b]=-K_b^{\rm od},\qquad K_b^{\rm od}=K_b\Pi_b+\Pi_bK_b,\qquad \tilde K_b:=K_b-K_b^{\rm od}=(1-\Pi_b)K_b(1-\Pi_b).
\]
Taylor's formula for $s\mapsto e^{-s\mathcal A}He^{s\mathcal A}$ gives
\[
 V^*HV=H_0+t'\sum_b\tilde K_b+t'^2W+\mathcal R,\qquad W=[K,\mathcal A]-\tfrac12[K^{\rm od},\mathcal A]+G .
\]
The remainder $\mathcal R$ consists of the integral remainder of third order for $H_0$, of second order for $t'K$ and of first order for $t'^2G$. Each is $t'^3$ times a sum of at most $CN$ multiple commutators of local operators, conjugated by unitaries. So $\|\mathcal R\|\le Ct'^3N$.

\emph{First order.} $\pm\tilde K_b\le\|K_b\|(1-\Pi_b)\le C(Q_x+Q_y)$.

\emph{Second order.} $W=\sum_XW_X$, where $X$ is a cell, a bond, or the union of two bonds that share a cell, and $\|W_X\|\le C$. For a self-adjoint $W_X$, the off-diagonal parts satisfy $\Pi_XW_X(1-\Pi_X)+{\rm h.c.}\ge-t'\Pi_X-t'^{-1}\|W_X\|^2(1-\Pi_X)$. So
\[
 W_X\ge\Pi_XW_X\Pi_X-t'-\frac C{t'}\sum_{x\in X}Q_x .
\]
Let $X=b\cup b'$ with $b\ne b'$. The terms in $W_X$ are products of one of $K_b,K^{\rm od}_b,K_{b'},K^{\rm od}_{b'}$ with $\mathcal A_{b'}$ or $\mathcal A_b$. They change the parity of a cell that belongs to only one of the two bonds. Hence $\Pi_XW_X\Pi_X=0$. For $X=b$, \eqref{eq:parity} gives
\[
 \Pi_b[K_b,\mathcal A_b]\Pi_b=\Pi_b[K^{\rm od}_b,\mathcal A_b]\Pi_b=-2\,\Pi_bK_bR_bK_b\Pi_b ,
\]
so the contribution of $b$ is $(-2+1)\Pi_bK_bR_bK_b\Pi_b=\mathfrak h_b$. Altogether
\[
 V^*HV\ge(g_0-Ct')\sum_xQ_x+t'^2\Big(\sum_b\Pi_b\mathfrak h_b\Pi_b+\sum_x\Pi_xG_x\Pi_x\Big)-Ct'^3N,
\]
and \eqref{eq:lower} follows for $Ct'\le g_0/2$.

For the upper bound let $\Pi_\Lambda=\prod_x\Pi_x$. Then $H_0\Pi_\Lambda=0$ and $\tilde K_b\Pi_\Lambda=0$. By the computation above $\Pi_\Lambda W\Pi_\Lambda=H_{\rm eff}$ on the range of $\Pi_\Lambda$. So $\Pi_\Lambda V^*HV\Pi_\Lambda=t'^2H_{\rm eff}+\Pi_\Lambda\mathcal R\Pi_\Lambda$. Take the expectation in a ground state of $H_{\rm eff}$.
\end{proof}

\subsection{The state on the doublets}
Let $\langle\cdot\rangle$ be the Gibbs state of $H$ at the temperature $T=\vartheta t'^2$, $0<\vartheta\le1$, or its limit $T\to0$, for which we put $\vartheta=0$. Let $\langle X\rangle'=\langle VXV^*\rangle$. For a cell let $\Psi_x$ be the map from operators on the doublet to operators on $\mathcal F$,
\[
 \Psi_x(X)=X\oplus\tfrac12{\rm tr}(X)\,Q_x .
\]
It is completely positive and unital, and its values are even operators. So $\Psi=\bigotimes_x\Psi_x$ is well defined, completely positive and unital, and
\[
 \varrho(X)=\langle\Psi(X)\rangle'
\]
is a state on $(\mathbb C^2)^{\otimes N}$.

For operators $X$ on one cell
\begin{equation}\label{eq:rot}
 \|V^*XV-X\|\le t'\,\|[X,\mathcal A]\|\le Ct'\|X\| ,\qquad \|VXV^*-X\|\le Ct'\|X\| .
\end{equation}
By Lemma~\ref{lem:excited} $\langle Q_x\rangle\le Ct'^2$ for every $x$. Write $VQ_xV^*=Q_x+\mathcal E_x$ with $\|\mathcal E_x\|\le Ct'$. Since $Q_x$ is a projection, $\langle Q_x\rangle'=\langle(Q_x+\mathcal E_x)^*(Q_x+\mathcal E_x)\rangle\le2\langle Q_x\rangle+2\|\mathcal E_x\|^2$. So
\begin{equation}\label{eq:exc}
 \langle Q_x\rangle\le Ct'^2,\qquad\langle Q_x\rangle'\le Ct'^2\qquad\text{for every cell }x .
\end{equation}

\begin{proposition}\label{prop:energy}
There are $t'_2>0$ and $C$ such that for $0<t'\le t'_2$, $0\le\vartheta\le1$ and all $L$
\begin{equation}\label{eq:nearmin}
 \frac1N\varrho(H_{\rm eff})\le\frac1NE_0(H_{\rm eff})+C(t'+\vartheta).
\end{equation}
\end{proposition}
\begin{proof}
The Gibbs state minimizes $\phi(H)-TS(\phi)$ and $0\le S\le N\log\dim\mathcal F$. So $\langle H\rangle\le E_0(H)+CTN$, also for $T\to0$. We have $\langle H\rangle=\langle V^*HV\rangle'$. By Proposition~\ref{prop:lower}, where we drop the first term of \eqref{eq:lower},
\begin{equation}\label{eq:chain}
 t'^2\Big\langle\sum_b\Pi_b\mathfrak h_b\Pi_b+\sum_x\Pi_xG_x\Pi_x\Big\rangle'\le t'^2E_0(H_{\rm eff})+Ct'^2(t'+\vartheta)N .
\end{equation}
The operator $\Psi(\mathfrak h_b)-\Pi_b\mathfrak h_b\Pi_b$ vanishes on the range of $\Pi_b$ and commutes with $\Pi_b$. So its absolute value is at most $C(1-\Pi_b)\le C(Q_x+Q_y)$. The same holds for $G_x$. By \eqref{eq:exc} the mean value $\langle\cdot\rangle'$ on the left of \eqref{eq:chain} is at least $\varrho(H_{\rm eff})-Ct'^2N$. Divide by $t'^2N$.
\end{proof}

\subsection{The pair operator}
Recall that $P_x=2S^x_x=\ket o\bra p+\ket p\bra o$ on the doublet and $P_x=0$ on its complement, and $T_k=N^{-1/2}\sum_xe^{\mathrm i k\cdot x}P_x$ with $k\in\Lambda^*=\frac{2\pi}L\Z^d/2\pi\Z^d$.

\begin{lemma}\label{lem:transfer}
For every function $0\le\varphi\le1$ of $k$
\[
 \bigg|\Big(\frac1N\sum_k\varphi(k)\langle T_k^\dagger T_k\rangle\Big)^{1/2}-\Big(\frac1N\sum_k\varphi(k)\,\varrho(T_k^\dagger T_k)\Big)^{1/2}\bigg|\le Ct' .
\]
\end{lemma}
\begin{proof}
Write $\langle X\rangle={\rm Tr}\,DX$ with a density matrix $D$, and consider the seminorm $\|(X_k)\|^2=\frac1N\sum_k\varphi(k){\rm Tr}\,DX_k^*X_k$ on families of operators. By \eqref{eq:rot}, $VP_xV^*=P_x+\mathcal E_x$ with a new $\mathcal E_x$, $\|\mathcal E_x\|\le Ct'$. The family $\mathcal E_k=N^{-1/2}\sum_xe^{\mathrm i k\cdot x}\mathcal E_x$ satisfies, by Parseval's identity, $\|(\mathcal E_k)\|^2\le\frac1N\sum_x{\rm Tr}\,D\mathcal E_x^*\mathcal E_x\le Ct'^2$. So the square root with $\langle\cdot\rangle$ and the one with $\langle\cdot\rangle'$ differ by at most $Ct'$. Finally $\Psi(P_xP_y)=P_xP_y$ for $x\ne y$, since ${\rm tr}\,P=0$, and $\Psi(P_x^2)=P_x^2+Q_x$. So
\[
 \frac1N\sum_k\varphi(k)\varrho(T_k^\dagger T_k)-\frac1N\sum_k\varphi(k)\langle T_k^\dagger T_k\rangle'=\Big(\frac1N\sum_k\varphi(k)\Big)\frac1N\sum_x\langle Q_x\rangle'\in[0,Ct'^2] .
\]
Use $|\sqrt a-\sqrt b|\le\sqrt{|a-b|}$.
\end{proof}

\section{Order in the effective model}\label{sec:orderxy}

Section~\ref{sec:effective} gives a state $\varrho$ on the doublets whose energy per cell is close to the minimum for $H_{\rm eff}$. This does not say that $\varrho$ is close to a ground state on the torus, for which order is known. We show that \emph{every} translation-invariant ground state of the infinite system satisfies the infrared bound. If the state also has the other symmetries of the model, this forces order in $S^x$ for small $\Delta$ and $\xi$.

\subsection{Setting}
We consider the operator \eqref{eq:heff} with $u>0$, $\Delta\ge0$ and $|\xi|\le u$. It is invariant under the translations and the symmetries of the lattice. It is also invariant under the \emph{staggered rotations} $R_\varphi$, which rotate the spin in each cell $x$ around the $z$-axis by the angle $\varepsilon_x\varphi$. Indeed, $S^x_xS^x_y-S^y_xS^y_y=\frac12(S^+_xS^+_y+S^-_xS^-_y)$, and each bond joins an even and an odd cell. On the doublets the number of electrons is a constant plus $2\sum_x\varepsilon_xS^z_x$, so it generates the rotations $R_\varphi$. (If one rotates the spin in the odd cells by $\pi$ around the $x$-axis, \eqref{eq:heff} becomes the XXZ model $-2u\sum_b(S^x_xS^x_y+S^y_xS^y_y-\Delta S^z_xS^z_y)$ in the field $-2\xi\sum_x\varepsilon_xS^z_x$, and the operators $P_x=2S^x_x$ do not change. For $\Delta=\xi=0$ this is the XY model.)

For real $s:\Lambda\to\R$ put $S(s)=\sum_xs_xS^x_x$ and $E(k)=\sum_{j=1}^d(1-\cos k_j)$. We use the Gaussian domination of Dyson, Lieb and Simon \cite{DLS}. The interaction in \eqref{eq:heff} is $-2u\sum_b(S^x_xS^x_y+S^y_x\,\theta S^y_y+\Delta S^z_xS^z_y)$, where $\theta S^y=-S^y$ is the complex conjugate, and the term with $\xi$ is real, acts on single cells and is the same in all of them. So $H_{\rm eff}$ has the form required there for all $\Delta\ge0$ and $\xi$, and for real $h_b$ and every $\beta>0$
\[
 \Tr \exp\Big(-\beta\Big[H_{\rm eff}+u\sum_{b=(x,y)}\big(h_b^2-2h_b(S^x_x-S^x_y)\big)\Big]\Big)\le\Tr \,e^{-\beta H_{\rm eff}} .
\]
Let $\sum_xs_x=0$. Take $h_b=\lambda(\phi_x-\phi_y)$ with $-\Delta_\Lambda\phi=s/2u$, where $-\Delta_\Lambda$ is the lattice Laplacian with symbol $2E(k)$. Let $\beta\to\infty$. For the ground state energy on the torus this gives
\begin{equation}\label{eq:gd}
 E_0\big(H_{\rm eff}-\lambda S(s)\big)\ge E_0(H_{\rm eff})-\lambda^2\mathcal Q_L(s),\qquad \mathcal Q_L(s)=\frac1N\sum_{k\ne0}\frac{|\hat s(k)|^2}{8u\,E(k)},\quad \hat s(k)=\sum_xs_xe^{-\mathrm i k\cdot x}.
\end{equation}

On $\Z^d$ let $\mathfrak A_{\rm loc}$ be the algebra of the operators that act on finitely many cells. For $B\in\mathfrak A_{\rm loc}$ the commutator $[H_{\rm eff},B]\in\mathfrak A_{\rm loc}$ is well defined, because only finitely many bonds contribute. Let $\mathfrak e_0$ be the minimum of the energy per site over the translation-invariant states. A \emph{minimizer} is a translation-invariant state $\omega$ with energy $\mathfrak e_0$ per site. On the torus,
\begin{equation}\label{eq:torus}
 |E_0(H_{\rm eff})-N\mathfrak e_0|\le CL^{d-1}.
\end{equation}
For one direction restrict a minimizer to a cube. For the other one fill $\Z^d$ with independent copies of a ground state on the torus and average over the translations of this pattern. In both cases only $O(L^{d-1})$ bonds per cube change.

\subsection{A local measurement with feedback}
For a minimizer $\omega$ and $B\in\mathfrak A_{\rm loc}$ let
\[
 \mathfrak t(B)=\tfrac12\,\omega\big(B^*[H_{\rm eff},B]+[B^*,H_{\rm eff}]B\big)=\omega\big(B^*H_{\rm eff}B-\tfrac12\{B^*B,H_{\rm eff}\}\big).
\]
The second expression contains only finitely many bonds that do not cancel.

\begin{proposition}\label{prop:local}
Let $\omega$ be a minimizer, $s:\Z^d\to\R$ of finite support with $\sum_xs_x=0$, and $\mathcal Q(s)=\int\frac{|\hat s(k)|^2}{8uE(k)}\frac{dk}{(2\pi)^d}$. For every $B\in\mathfrak A_{\rm loc}$ we have $\omega([H_{\rm eff},B])=0$, $\mathfrak t(B)\ge0$, and
\begin{equation}\label{eq:local}
 \big({\rm Re}\,\omega(S(s)B)\big)^2\le\mathcal Q(s)\,\mathfrak t(B).
\end{equation}
\end{proposition}
\begin{proof}
\emph{Copies.} Let $\ell\in\mathbb N$, let $L$ be an even multiple of $\ell$, and let $\Lambda=[0,L)^d$. For large $\ell$ we place in $\Lambda$ copies $(s_c,B_c)$ of $(s,B)$, translated by the vectors $\ell c$, one in each cube of side $\ell$, such that the supports $O_c$ of different copies have distance at least $3$ from each other and from the boundary of $\Lambda$. Let $n=(L/\ell)^d$ be their number. Let $H_\Lambda$ be the operator \eqref{eq:heff} on the torus $\Lambda$. The restriction of $\omega$ to $\Lambda$ satisfies $\omega(H_\Lambda)\le N\mathfrak e_0+CL^{d-1}$.

\emph{Trial states.} For small $\eta>0$ let $D_c=(1-\eta^2B_c^*B_c)^{1/2}$ and
\[
 M_c^{\pm}=\tfrac1{\sqrt2}(D_c\pm\eta B_c),\qquad (M_c^+)^*M_c^++(M_c^-)^*M_c^-=D_c^2+\eta^2B_c^*B_c=1 .
\]
For $\zeta\in\{\pm1\}^n$ let $M^\zeta=\prod_cM_c^{\zeta_c}$. The numbers $p_\zeta=\omega((M^\zeta)^*M^\zeta)$ add up to $1$, and $\omega_\zeta(X)=\omega((M^\zeta)^*XM^\zeta)/p_\zeta$ is a state if $p_\zeta\neq0$. (One can think of a weak measurement in each copy with the outcomes $\zeta_c$.) Let $\mathcal H_\zeta=H_\Lambda-\lambda\sum_c\zeta_cS(s_c)$. By \eqref{eq:gd}, $\omega_\zeta(\mathcal H_\zeta)\ge E_0(H_\Lambda)-\lambda^2\mathcal Q_L(\sum_c\zeta_cs_c)$ for each $\zeta$. Hence
\begin{equation}\label{eq:avg}
 \sum_\zeta\omega\big((M^\zeta)^*\mathcal H_\zeta M^\zeta\big)\ge E_0(H_\Lambda)-\lambda^2\max_\zeta\mathcal Q_L\Big(\sum_c\zeta_cs_c\Big).
\end{equation}

\emph{The left side is a sum over the copies.} The operators of different copies commute, and each term of $H_\Lambda$ meets at most one $O_c$. The sum over the $\zeta_{c'}$ of the other copies gives $1$. So the left side of \eqref{eq:avg} equals
\[
 \omega(H_\Lambda)+\sum_c\omega\Big(\sum_\pm (M^\pm_c)^*H_\Lambda M^\pm_c-H_\Lambda\Big)-\lambda\sum_c\omega\big((M_c^+)^*S(s_c)M_c^+-(M_c^-)^*S(s_c)M_c^-\big).
\]
No property of the correlations between the copies is used. We have
\begin{align*}
 \sum_\pm(M^\pm_c)^*H_\Lambda M^\pm_c-H_\Lambda&=D_cH_\Lambda D_c+\eta^2B_c^*H_\Lambda B_c-H_\Lambda\\
 &=\eta^2\big(B_c^*H_\Lambda B_c-\tfrac12\{B_c^*B_c,H_\Lambda\}\big)+O(\eta^4),
\end{align*}
because $D_cH_\Lambda D_c=\frac12\{D_c^2,H_\Lambda\}-\frac12[D_c,[D_c,H_\Lambda]]$ and $D_c-1=O(\eta^2)$. Further $(M_c^+)^*S(s_c)M_c^+-(M_c^-)^*S(s_c)M_c^-=\eta\,(S(s_c)B_c+B_c^*S(s_c))+O(\eta^3)$. The errors depend on $s$ and $B$ only, so they are uniform in $L$ and $\ell$.

\emph{The right side.} The function $s_\zeta=\sum_c\zeta_cs_c$ has $\hat s_\zeta(k)=\hat\zeta(k)\hat s(k)$ up to a phase, where $\hat\zeta(k)=\sum_c\zeta_ce^{-\mathrm i \ell k\cdot c}$ has the period $2\pi/\ell$ in each coordinate. Let $\Gamma(k)=|\hat s(k)|^2/8uE(k)$ for $k\ne0$ and $\Gamma(0)=0$. $\Gamma$ is bounded, since $\hat s(0)=0$, and continuous except at $0$. So
\[
 \mathcal Q_L(s_\zeta)=\frac1{L^d}\sum_{\kappa}|\hat\zeta(\kappa)|^2\sum_j\Gamma\big(\kappa+\tfrac{2\pi}\ell j\big)\le n\,\sup_\kappa\ell^{-d}\sum_j\Gamma\big(\kappa+\tfrac{2\pi}\ell j\big)=n\,(\mathcal Q(s)+o(1)),\qquad\ell\to\infty,
\]
where $\kappa$ runs over $\frac{2\pi}L\Z^d$ modulo $\frac{2\pi}\ell$ and $j$ over $(\Z/\ell\Z)^d$. We used $\sum_\kappa|\hat\zeta(\kappa)|^2=n^2$ and $n\,\ell^d=L^d$, and the uniform convergence of the Riemann sums of $\Gamma$.

\emph{Conclusion.} Insert this in \eqref{eq:avg}, use \eqref{eq:torus}, divide by $n$, and let first $L\to\infty$ and then $\ell\to\infty$. Since $L^{d-1}/n=\ell^d/L\to0$,
\[
 \eta^2\,\mathfrak t(B)-2\lambda\eta\,{\rm Re}\,\omega(S(s)B)+\lambda^2\mathcal Q(s)+O(\eta^4+|\lambda|\eta^3)\ge0 .
\]
Replace $(\eta,\lambda)$ by $(r\eta,r\lambda)$, divide by $r^2$ and let $r\to0$. So $\eta^2\mathfrak t(B)-2\lambda\eta{\rm Re}\,\omega(S(s)B)+\lambda^2\mathcal Q(s)\ge0$ for all $\eta>0$ and real $\lambda$. This gives $\mathfrak t(B)\ge0$ and \eqref{eq:local}. For the first statement let $B=B^*$ and take the unitary operators $e^{\mathrm i \eta B_c}$ in place of $M_c^\pm$, and $\lambda=0$. The energy of the trial state gives $\mathrm i\eta\,\omega([H_{\rm eff},B])+O(\eta^2)\ge0$ for both signs of $\eta$. The general case follows by linearity.
\end{proof}

\begin{remark}
With local unitary operators alone one gets a bound for the commutator $\mathrm i[S(s),B]$. That bound does not see excitations of energy zero. Here the sign $\zeta_c$ of the source in each copy is chosen according to the result of a weak measurement there. This gives the anticommutator and removes them, see \eqref{eq:chi}.
\end{remark}

\begin{proposition}\label{prop:ir}
Let $\omega$ be a minimizer and let $s:\Z^d\to\R$ have finite support and $\sum_xs_x=0$. Then
\begin{equation}\label{eq:ir}
 \omega(S(s)^2)\le\Big(\tfrac12\mathcal Q(s)\,\omega\big([S(s),[H_{\rm eff},S(s)]]\big)\Big)^{1/2}.
\end{equation}
\end{proposition}
\begin{proof}
Let $\Omega$ be the cyclic vector in the representation given by $\omega$, and $\mathcal D=\mathfrak A_{\rm loc}\Omega$. By Proposition~\ref{prop:local}, $\omega([H_{\rm eff},A^*B])=0$ for $A,B\in\mathfrak A_{\rm loc}$, that is, $\omega(A^*[H_{\rm eff},B])=\omega([H_{\rm eff},A]^*B)$. So $B\Omega=0$ implies $[H_{\rm eff},B]\Omega=0$, and $B\Omega\mapsto[H_{\rm eff},B]\Omega$ is a well-defined symmetric operator on the dense space $\mathcal D$. Its quadratic form is $\langle B\Omega,[H_{\rm eff},B]\Omega\rangle=\mathfrak t(B)\ge0$. Let $\mathcal H\ge0$ be its Friedrichs extension. The vector $\psi=S(s)\Omega$ lies in $\mathcal D$, and \eqref{eq:local} says
\begin{equation}\label{eq:form}
 \big({\rm Re}\langle\psi,\phi\rangle\big)^2\le\mathcal Q(s)\,\langle\phi,\mathcal H\phi\rangle
\end{equation}
for $\phi\in\mathcal D$. Since $\mathcal D$ is dense in the form domain of $\mathcal H$ in the form norm, \eqref{eq:form} holds on the whole form domain. Let $\sigma$ be the spectral measure of $\mathcal H$ in $\psi$, a finite measure on $[0,\infty)$ with $\sigma([0,\infty))=\omega(S(s)^2)$. For $\epsilon>0$ take $\phi=(\mathcal H+\epsilon)^{-1}\psi$ in \eqref{eq:form}:
\[
 \Big(\int\frac{d\sigma(E)}{E+\epsilon}\Big)^2\le\mathcal Q(s)\int\frac{E\,d\sigma(E)}{(E+\epsilon)^2}\le\mathcal Q(s)\int\frac{d\sigma(E)}{E+\epsilon} .
\]
So $\int(E+\epsilon)^{-1}d\sigma\le\mathcal Q(s)$, and $\epsilon\to0$ gives
\begin{equation}\label{eq:chi}
 \sigma(\{0\})=0,\qquad\int_{(0,\infty)}\frac{d\sigma(E)}E\le\mathcal Q(s).
\end{equation}
Moreover $\int E\,d\sigma=\langle\psi,\mathcal H\psi\rangle=\mathfrak t(S(s))=\frac12\omega([S(s),[H_{\rm eff},S(s)]])$, since $S(s)$ is self-adjoint. Now \eqref{eq:ir} follows from $\sigma((0,\infty))^2\le\int E^{-1}d\sigma\int E\,d\sigma$.
\end{proof}

\subsection{Every symmetric minimizer is ordered}
From now on $\omega$ is a minimizer that is also invariant under the symmetries of the lattice $\Z^d$ and under the staggered rotations $R_\varphi$. Let $\mu$ be the measure on the torus $(-\pi,\pi]^d$ with
\[
 \omega(S^x_0S^x_z)=\int e^{\mathrm i k\cdot z}\,d\mu(k),\qquad\mu\ge0,\quad\mu(\text{torus})=\tfrac14 .
\]
Put $\gamma(k)=\frac1d\sum_j\cos k_j$, so $E=d(1-\gamma)$. For nearest neighbours let $\rho=\omega(S^x_xS^x_y)$ and $\rho_z=\omega(S^z_xS^z_y)$. The rotation $R_{\pi/2}$ gives $\omega(S^y_xS^y_y)=-\rho$. We have $\rho=\int\gamma\,d\mu$. Let
\begin{equation}\label{eq:Id}
 I_d=\int\gamma_+(k)\Big(\frac{1+\gamma(k)}{1-\gamma(k)}\Big)^{1/2}\frac{dk}{(2\pi)^d},\qquad m_*^2(\Delta,\xi)=\frac{1-\Delta}8-\frac{|\xi|}{4ud}-\frac{I_d}2\Big(\frac{1+\Delta}8\Big)^{1/2}.
\end{equation}

\begin{proposition}\label{prop:order}
Let $0\le\Delta<1$. Then $\mu(\{0\})\ge m_*^2(\Delta,\xi)$ for every such $\omega$. We have $I_3\le I_2<0.66$ by Lemma~\ref{lem:integrals}, so
\begin{equation}\label{eq:margin}
 m_*^2(\Delta,\xi)>\tfrac1{2000}\qquad\text{for }0\le\Delta\le\tfrac1{25}\text{ and }|\xi|\le\xi_0:=\tfrac{ud}{500}
\end{equation}
in both dimensions.
\end{proposition}
\begin{proof}
\emph{The double commutator.} For a bond $(x,y)$ and $S(s)=\sum s_xS^x_x$,
\[
 [S(s),[S^y_xS^y_y,S(s)]]=-(s_x^2+s_y^2)S^y_xS^y_y+2s_xs_yS^z_xS^z_y,\qquad[S(s),[S^z_x,S(s)]]=-s_x^2S^z_x,
\]
and the first formula also holds with $y$ and $z$ exchanged. The terms $S^x_xS^x_y$ commute with $S(s)$. Let
\[
 w=\frac{\xi\,\omega(S^z_x)}{2ud},\qquad a=\rho+\Delta\rho_z+w,\qquad a'=\rho_z+\Delta\rho .
\]
Each cell lies on $2d$ bonds, so
\begin{align}
 \omega([S(s),[H_{\rm eff},S(s)]])&=2u\sum_{(x,y)}\big[(s_x^2+s_y^2)(\rho+\Delta\rho_z)+2s_xs_ya'\big]+2\xi\,\omega(S^z_0)\sum_xs_x^2\notag\\
 &=\int|\hat s(k)|^2\,4ud\,(a+a'\gamma(k))\frac{dk}{(2\pi)^d}.\label{eq:dc}
\end{align}
The left side is $2\mathfrak t(S(s))\ge0$ for every $s$ of finite support, by Proposition~\ref{prop:local}. So $a+a'\gamma\ge0$ on the torus, and $|a'|\le a$.

\emph{The density.} Outside $k=0$ the measure $\mu$ has a density, and
\begin{equation}\label{eq:density}
 d\mu\le g(k)\frac{dk}{(2\pi)^d},\qquad g=\Big(\frac{a+a'\gamma}{4(1-\gamma)}\Big)^{1/2}\qquad(k\ne0).
\end{equation}
Indeed, \eqref{eq:ir} says that for all real $s$ of finite support with $\hat s(0)=0$
\[
 \int|\hat s|^2d\mu\le\Big(\int|\hat s|^2\frac1{8uE}\,\frac{dk}{(2\pi)^d}\int|\hat s|^2\,2ud\,(a+a'\gamma)\,\frac{dk}{(2\pi)^d}\Big)^{1/2}.
\]
Let $F\ge0$ be continuous and even on the torus and zero near $k=0$. Then $\sqrt F/E$ is continuous, hence the uniform limit of real even trigonometric polynomials $q_n$. Take $\hat s=Eq_n$, which is again a real even trigonometric polynomial and vanishes at $k=0$. Since $|\hat s|^2/E=Eq_n^2$, all three integrals converge, and the inequality passes to $F$ in place of $|\hat s|^2$. Let $\epsilon>0$ and replace $a$ in the second weight by $a+\epsilon$, so that both weights are continuous and positive on the support of $F$. Write $F$ as a finite sum of even continuous functions $F_i\ge0$ whose supports are so small that the two weights vary by a factor at most $1+\epsilon$ on each support (a small set and its mirror image). Add the inequalities for the $F_i$ and let $\epsilon\to0$: $\int F\,d\mu\le\int F\,g\,dk/(2\pi)^d$, since $\frac{1}{8uE}\cdot2ud(a+a'\gamma)=g^2$. Both $\mu$ and $g$ are even, so \eqref{eq:density} follows.

\emph{The sum rule.} This is the argument of Kennedy, Lieb and Shastry \cite{KLSxy}. For $\gamma\ge0$ we have $a+a'\gamma\le a(1+\gamma)$. So
\begin{equation}\label{eq:sum}
 \rho=\int\gamma\,d\mu\le\mu(\{0\})+\int\gamma_+\,g\,\frac{dk}{(2\pi)^d}\le\mu(\{0\})+\frac{\sqrt a}2\,I_d .
\end{equation}
\emph{The energy.} In the product state with $S^x=\frac12$ in every cell the energy per cell is $-2ud\cdot\frac14$. In the state $\omega$ it is $-2ud\,(2\rho+\Delta\rho_z)-2\xi\,\omega(S^z_x)=-2ud\,(2\rho+\Delta\rho_z+2w)$. So $2\rho+\Delta\rho_z+2w\ge\frac14$. Let $q=\frac\Delta4+\frac{|\xi|}{4ud}$. Since $|\rho_z|\le\frac14$ and $|w|\le\frac{|\xi|}{4ud}$, we get
\[
 \rho\ge\rho_0:=\frac{1-\Delta}8-\frac{|\xi|}{4ud},\qquad a\le\rho+q,\qquad\rho_0+q=\frac{1+\Delta}8 .
\]
The function $r\mapsto r-\frac12I_d(r+q)^{1/2}$ is increasing where $(r+q)^{1/2}\ge\frac14I_d$. This holds for $r\ge\rho_0$, because $\rho_0+q\ge\frac18$ and $I_d\le\sqrt2$. So \eqref{eq:sum} gives $\mu(\{0\})\ge\rho_0-\frac12I_d(\rho_0+q)^{1/2}=m_*^2(\Delta,\xi)$. For \eqref{eq:margin} note that $m_*^2$ decreases in $\Delta$ and in $|\xi|$, and $0.12-0.0005-0.33\cdot(0.13)^{1/2}>0.0005$.
\end{proof}

\subsection{Order of the pairs at small momentum}
We return to the full model. Recall that $T_k=N^{-1/2}\sum_xe^{\mathrm i k\cdot x}P_x$ and that $\langle\,\cdot\,\rangle$ is the Gibbs state of $H$ at the temperature $T$, or its limit $T\to0$.

\begin{proposition}\label{prop:onescale}
Let $d\in\{2,3\}$, and let $m$ and $t_2$ be such that $u>0$ and $\Delta\le\frac1{25}$, see Lemma~\ref{lem:smalldelta}. Let $\xi_0=\frac{ud}{500}$. For every $\delta\in(0,1)$ there are $t'_2(\delta)>0$, $\vartheta_2(\delta)>0$ and $L_2(\delta)<\infty$ such that
\begin{equation}\label{eq:base}
 \frac1N\sum_{|k|<\delta}\langle T_k^\dagger T_k\rangle\ge\frac1{1000}
\end{equation}
for all $0<t'\le t'_2(\delta)$, all $\nu$ with $\big|\nu-\nu_0+\frac d2K_1\,t'^2\big|\le\xi_0\,t'^2$, all $0\le T\le\vartheta_2(\delta)\,t'^2$ and all even $L\ge L_2(\delta)$.
\end{proposition}
\begin{proof}
The condition on $\nu$ is \eqref{eq:nu1} with $|\xi|\le\xi_0$.

Let $0\le\varphi\le1$ be a smooth function on the torus that is invariant under the symmetries of the lattice, with $\varphi(0)=1$ and $\varphi(k)=0$ for $|k|\ge\delta$. Suppose that \eqref{eq:base} fails for a sequence with $t'\to0$, $\vartheta=T/t'^2\to0$, $L\to\infty$ and parameters $\xi_n\in[-\xi_0,\xi_0]$. By Lemma~\ref{lem:transfer}
\begin{equation}\label{eq:contra}
 \limsup\ \frac1N\sum_k\varphi(k)\,\varrho(T_k^\dagger T_k)\le\frac1{1000} .
\end{equation}
Let $\bar\varrho$ be the average of $\varrho$ over the translations and the symmetries of the torus $\Lambda$. Neither $\varrho(H_{\rm eff})$ nor the sum in \eqref{eq:contra} changes. The state $\varrho$ is invariant under the staggered rotations $R_\varphi$, because $\langle\cdot\rangle$ and $V$ conserve the number of electrons, $\Psi$ commutes with these rotations, and the number of electrons is a constant plus $2\sum_x\varepsilon_xS^z_x$ on the doublets. The average over the lattice keeps this property, since a symmetry of the lattice maps $R_\varphi$ to $R_\varphi$ or $R_{-\varphi}$.

Take a subsequence such that $\xi_n\to\xi\in[-\xi_0,\xi_0]$ and $\bar\varrho$ converges on all local operators. The limit $\omega$ is a state on $\Z^d$ with all the symmetries. The energy per cell, also the minimum $\mathfrak e_0$, changes by at most $|\xi_n-\xi|$ if we replace $\xi_n$ by $\xi$, and the constant in \eqref{eq:torus} is uniform in $\xi$. So by \eqref{eq:nearmin} and \eqref{eq:torus} the energy of $\omega$ per cell for the parameter $\xi$ is at most $\mathfrak e_0$, and $\omega$ is a minimizer as in Proposition~\ref{prop:order}. Let $\check\varphi_L(z)=\frac1N\sum_k\varphi(k)e^{\mathrm i k\cdot z}$. Since $\varphi$ is smooth, $|\check\varphi_L(z)|\le C_\varphi(1+|z|)^{-d-1}$ uniformly in $L$, with $|z|$ the distance on the torus, and $\check\varphi_L(z)\to\check\varphi(z)=\int\varphi(k)e^{\mathrm i k\cdot z}\frac{dk}{(2\pi)^d}$. So
\begin{align*}
 \frac1N\sum_k\varphi(k)\,\bar\varrho(T_k^\dagger T_k)=\sum_z\check\varphi_L(z)\,\bar\varrho(P_0P_z)\ \longrightarrow\ &\sum_z\check\varphi(z)\,\omega(P_0P_z)=4\int\varphi\,d\mu\\
 &\ge4\mu(\{0\})\ge4m_*^2(\Delta,\xi)>\frac2{1000} ,
\end{align*}
by \eqref{eq:margin}, in contradiction to \eqref{eq:contra}.
\end{proof}

\begin{remark}
The numbers $t'_2(\delta)$ and $\vartheta_2(\delta)$ come from a compactness argument and are not computed. In Section~\ref{sec:infrared} the momenta $0<|k|<\delta$ are treated for all small $t'$ with constants that do not depend on $t'$. So one fixed $\delta$ is enough, and \eqref{eq:base} is used only for this $\delta$.
\end{remark}

\section{Proof of the theorems on the Hubbard models}\label{sec:final}
\subsection{Off-diagonal long-range order}\label{sec:odlro}
\emph{The model.} By Lemma~\ref{lem:smalldelta} we can fix first an even number $m\ge4$ and then $t_2\in(0,t_2^*(m)]$ such that $u>0$ and $\Delta\le\frac1{25}$. By Corollary~\ref{cor:amplitude} we may also assume that $\ip p{\Delta_xo}\ne0$. The energies of the sites are given by $\nu$, with
\begin{equation}\label{eq:nuinterval}
 \big|\nu-\nu_0+\tfrac d2K_1\,(t')^2\big|\le\xi_0\,(t')^2,\qquad\xi_0=\frac{ud}{500},
\end{equation}
where $\nu_0$ is the number of Lemma~\ref{lem:cell} and $K_1$ the one of Lemma~\ref{lem:heff}. So $\nu$ can be any number in an interval of the length $2\xi_0(t')^2$. Let $h=0$ and $T=\vartheta(t')^2$ with $0\le\vartheta\le1$, and $\vartheta=0$ if $d=2$. We write $\langle\,\cdot\,\rangle$ for the Gibbs state on the torus with $N=L^d$ cells, and $T_k=N^{-1/2}\sum_xe^{\mathrm i k\cdot x}P_x$ with the pair field $P_x$ of Section~\ref{sec:infrared}, $k\in\Lambda^*$.

\emph{The two inputs.} By Theorem~\ref{thm:infrared} there are $C<\infty$ and $t'_1>0$, which do not depend on $L$, $t'$, $\vartheta$, $\delta$ and $\nu$, with
\begin{equation}\label{eq:inputA}
 \frac1N\sum_{0<|k|\le\delta}\langle T_k^\dagger T_k\rangle\le C\big(\delta^{d-1}+\vartheta\,\delta^{d-2}\big)+Ct'\qquad(0<\delta\le\tfrac12,\ 0<t'\le t'_1).
\end{equation}
By Proposition~\ref{prop:onescale}, for each $\delta\in(0,1)$ there are $t'_2(\delta)>0$, $\vartheta_2(\delta)>0$ and $L_2(\delta)<\infty$ with
\begin{equation}\label{eq:inputB}
 \frac1N\sum_{|k|\le\delta}\langle T_k^\dagger T_k\rangle\ge w:=\frac1{1000}\qquad(0<t'\le t'_2(\delta),\ 0\le\vartheta\le\vartheta_2(\delta),\ L\ge L_2(\delta)\text{ even}).
\end{equation}

\emph{The weight at $k=0$.} First we choose $\delta$ so small that the first term on the right side of \eqref{eq:inputA} is at most $\frac w4$ for all $\vartheta\le1$. This is possible for $d=3$, and for $d=2$ with $\vartheta=0$. This $\delta$ is fixed from now on, and so is $\vartheta_0=\min(1,\vartheta_2(\delta))$. We take $\vartheta\le\vartheta_0$ and $t'\le t'_*=\min(t'_1,t'_2(\delta),\frac w{4C})$. For $L\ge L_2(\delta)$ the difference of \eqref{eq:inputB} and \eqref{eq:inputA} is
\begin{equation}\label{eq:zero}
 \frac1N\langle T_0^2\rangle=\Big\langle\Big(\frac1N\sum_xP_x\Big)^2\Big\rangle\ge\frac w2 .
\end{equation}

\emph{From $P_x$ to electrons.} We have $\Phi_x=\varepsilon_x(\Delta_x+\Delta_x^\dagger)$. Let $\alpha\ne0$ be the number $\ip p{\Delta_xo}$ in Corollary~\ref{cor:amplitude}, with an even cell $x$. In the basis of the eigenspaces of $H_x$ at $\nu=\nu_0$ we write $\Phi_x=\alpha P_x+O_x+D_x$. Here $O_x$ contains the matrix elements between the doublet of the cell and the other states, and $D_x$ those between the other states. (Inside of the doublet $\Phi_x$ is equal to $\alpha P_x$, since it changes the number of electrons by two, for odd cells by the symmetry between particles and holes, with the choice of the signs of the states in Section~\ref{sec:infrared}.) Let $Q_x$ be the projection onto the complement of the doublet. By Lemma~\ref{lem:excited} we have $\langle Q_x\rangle\le C(t')^2$ for every cell. For $x\ne y$ the operators $O_x,D_x$ commute with $O_y,D_y,Q_y$, and $O_x=Q_xO_x+O_xQ_x$, $D_x=Q_xD_xQ_x$. Hence for $x\neq y$ and $A_x\in\{O_x,D_x\}$, $B_y\in\{P_y,O_y,D_y\}$
\[
 |\langle A_xB_y\rangle|\le C\langle Q_x\rangle^{1/2}\le Ct' .
\]
We sum over $x$ and $y$ and obtain from \eqref{eq:zero}
\begin{equation}\label{eq:electrons}
 \Big\langle\Big(\frac1N\sum_x\Phi_x\Big)^2\Big\rangle\ge\alpha^2\,\frac w2-Ct'-\frac CN .
\end{equation}
The state is invariant under $e^{\mathrm i \varphi\cN}$ with the total number $\cN$ of electrons. So products of two annihilators or two creators of pairs have the mean value zero, and the left side of \eqref{eq:electrons} is
\[
 \frac1{N^2}\sum_{x,y}\varepsilon_x\varepsilon_y\langle\Delta_x^\dagger\Delta_y+\Delta_y\Delta_x^\dagger\rangle=2\,\Omega_L(T)+\frac1{N^2}\sum_x\langle[\Delta_x,\Delta_x^\dagger]\rangle ,
\]
since operators of different cells with an even number of electrons commute. The last term is at most $C/N$. After making $t'_*$ smaller we get
\begin{equation}\label{eq:final}
 \liminf_{L\to\infty}\Big\langle\Big(\frac1N\sum_x\Phi_x\Big)^2\Big\rangle\ge\frac{\alpha^2w}4,\qquad\liminf_{L\to\infty}\Omega_L(T)\ge\frac{\alpha^2w}8 .
\end{equation}
This proves Theorem~\ref{thm:main}.

\subsection{From long-range order to the order parameter}\label{sec:field}
Let $\Phi_x$ be the pair fields \eqref{eq:pairgeneral} and $O=\frac1N\sum_{x\in\Lambda}\Phi_x$. For $h\ge0$ let $\langle\,\cdot\,\rangle_{h}$ be the Gibbs state of $H-h\sum_x\Phi_x$ on the torus at the temperature $T$, or its limit $T\to0$. We write
\begin{equation}\label{eq:Mh}
 M_{L,h}=\langle O\rangle_{h},\qquad\sigma_L=\langle O^2\rangle_{0}^{1/2} .
\end{equation}
At $h=0$ the number of electrons is conserved and $M_{L,0}=0$. The next proposition says that long-range order at $h=0$ gives a positive order parameter in every small field. Results of this kind go back to Griffiths \cite{Griffiths66}. For quantum systems see Koma and Tasaki \cite{KomaTasaki}, who have a better constant, and for the present kind of models also Cao \cite{Cao}, at $T=0$, and at positive temperature in three dimensions. There his trial state is $G\rho G$, up to normalization, with the Gibbs state $\rho$ at $h=0$ and a function $G$ of the averaged pair field, and he estimates its entropy relative to $\rho$ by a comparison with $\rho^{1/2}G^2\rho^{1/2}$. For $T>0$ we use a state of this second form directly. We give a short proof for all $T\ge0$.

\begin{proposition}\label{prop:field}
For every $T\ge0$ and every $h>0$
\begin{equation}\label{eq:field}
 \liminf_{L\to\infty}M_{L,h}\ \ge\ \liminf_{L\to\infty}\sigma_L .
\end{equation}
\end{proposition}
\begin{proof}
We may assume that the right side is positive. Then $\sigma_L\ge\sigma>0$ for all large $L$. The constants $C$ in this proof do not depend on $L$ and $h$. Three facts are used.

(i) Since $H$ conserves the number of electrons and $O$ changes it by $\pm2$, we have $\langle O\rangle_0=\langle O^3\rangle_0=0$.

(ii) $\norm O\le C$, and $\norm{[O,[H,O]]}\le C/N$, because this is $N^{-2}$ times a sum of at most $CN$ nonzero double commutators of local operators.

(iii) Let $F(h)=-T\log\Tr e^{-(H-h\sum_x\Phi_x)/T}$, and for $T=0$ let $F(h)$ be the ground state energy of $H-h\sum_x\Phi_x$. For $T>0$ the function $F$ is concave with $F'(h)=-NM_{L,h}$. So $NM_{L,h}\ge(F(0)-F(h))/h$. For $T\to0$ all terms converge, so this holds for $T=0$ as well.

It remains to bound $F(h)$ from above by the energy of a trial state.

\emph{The case $T=0$.} Let $E_0=F(0)$, and let $\langle\,\cdot\,\rangle_0$ be the mean over the ground states of $H$. Put $Y=1+O/\sigma_L$. By (i) $\langle Y^2\rangle_0=2$, so $\omega'(X)=\frac12\langle YXY\rangle_0$ is a state. By (i) again
\begin{align*}
 \omega'(O)&=\tfrac12\Big(\langle O\rangle_0+\tfrac2{\sigma_L}\langle O^2\rangle_0+\tfrac1{\sigma_L^2}\langle O^3\rangle_0\Big)=\sigma_L,\\
 \omega'(H)-E_0&=\frac{\langle O(H-E_0)O\rangle_0}{2\sigma_L^2}=\frac{\langle[O,[H,O]]\rangle_0}{4\sigma_L^2}\le\frac C{\sigma^2N} .
\end{align*}
Hence $F(h)\le E_0+\frac C{\sigma^2N}-hN\sigma_L$, and $M_{L,h}\ge\sigma_L-\frac C{h\sigma^2N^2}$ by (iii).

\emph{The case $T>0$.} Let $\rho=e^{-H/T}/\Tr e^{-H/T}$ and
\[
 A=(1+O/\sigma_L)^2,\qquad\rho'=\tfrac12\,\rho^{1/2}A\,\rho^{1/2} .
\]
By (i) $\Tr\rho A=2$, so $\rho'$ is a density matrix. Since $0\le A\le\norm A$ we have $\rho'\le\frac12\norm A\,\rho$. The logarithm is operator monotone, so the relative entropy satisfies
\[
 S(\rho'|\rho)=\Tr\rho'(\log\rho'-\log\rho)\le\log\tfrac12\norm A\le C_\sigma,
\]
where $C_\sigma$ depends on $\sigma$ but not on $L$. (If $\rho'$ has a kernel, use the monotonicity for $\rho'+\epsilon\le\frac12\norm A\,\rho+\epsilon$, take the trace with $\rho'$, and let $\epsilon\downarrow0$.) The variational principle for the free energy, with the trial state $\rho'$, reads $F(h)\le F(0)+T\,S(\rho'|\rho)-hN\Tr\rho'O$. By (i) the terms with $O$ and $O^3$ in $\Tr\rho'O$ vanish, since $\rho^{1/2}$ conserves the number of electrons. So
\[
 \Tr\rho'O=\frac1{\sigma_L}\Tr\rho^{1/2}O\rho^{1/2}O=\sigma_L-\frac1{2\sigma_L}\sum_{j,l}\big(\sqrt{p_j}-\sqrt{p_l}\big)^2\abs{\bra jO\ket l}^2 .
\]
Here $\ket j$ are the eigenvectors of $H$ with the eigenvalues $E_j$, and $p_j$ those of $\rho$. We have
\[
 \big(\sqrt{p_j}-\sqrt{p_l}\big)^2=(p_j-p_l)\tanh\frac{E_l-E_j}{4T}\le\frac1{4T}(p_j-p_l)(E_l-E_j),
\]
and $\sum_{j,l}(p_j-p_l)(E_l-E_j)\abs{\bra jO\ket l}^2=\langle[O,[H,O]]\rangle_0\le C/N$. Therefore $\Tr\rho'O\ge\sigma_L-\frac C{\sigma TN}$, and (iii) gives
\[
 M_{L,h}\ge\sigma_L-\frac C{\sigma TN}-\frac{T\,C_\sigma}{hN} .
\]
Let $L\to\infty$.
\end{proof}

\subsection{The Meissner effect}\label{sec:meissner}
\emph{The ground state.} Let $T=0$ and $h>0$. By \eqref{eq:final} and Proposition~\ref{prop:field} the order parameter $M_{L,h}=\frac1N\sum_x\langle\Phi_x\rangle$ satisfies
\begin{equation}\label{eq:Mpositive}
 \liminf_{L\to\infty}M_{L,h}\ \ge\ \tfrac12\,|\alpha|\,w^{1/2}=:\mu>0
\end{equation}
for every $h>0$. The number $\mu$ depends neither on $t'$ nor on $h$. Theorems~\ref{thm:transverse} and~\ref{thm:stiffness}(a) say that for $h\le1$ and $\beta\ge1$
\[
 \min_{q\in\Lambda^*,\,q_1=0}K_L(q)\ \ge\ \rho_L\ \ge\ c\,(t')^2\,|M_{L,h}|^3 .
\]
The constants in Theorem~\ref{thm:stiffness} depend on the Hamiltonian of the cell only through an upper bound for its norm, which enters $s_0$ and the constants of Lemma~\ref{lem:quasi}. So the same constants serve for all $\nu$ in \eqref{eq:nuinterval}, since there $|\nu-\nu_0|\le\frac d2|K_1|+\xi_0$. We first let $\beta\to\infty$ on a given torus. Then $M_{L,h}$ converges to its value at $T=0$. After that we let $L\to\infty$, and get \eqref{eq:meissner} with the constant $c\mu^3$.

\emph{Positive temperature.} Let $d=3$ and $h=0$. In \eqref{eq:electrons} the errors are uniform in $0\le T\le\vartheta_0(t')^2$ and $\nu$. So after making $t'_*$ smaller there is $L_0$, which does not depend on $t'$, $T$ and $\nu$, with $\langle(\frac1N\sum_x\Phi_x)^2\rangle\ge\sigma^2:=\alpha^2w/4$ for all even $L\ge L_0$ and all these $T$. We apply Theorem~\ref{thm:stiffness}(b) with this $\sigma$. Since $\vartheta_0\le1$ and $t'\le1$, the last two conditions in \eqref{eq:orderhyp} hold for $\frac C{L^3}\le T\le\vartheta_0(t')^2$ and $L\ge C$. So $\rho_L\ge c\,(t')^2$, and \eqref{eq:meissnerT} follows from Theorem~\ref{thm:transverse}. This proves Theorem~\ref{thm:meissner}.\qed

\begin{remark}\label{rem:twod}
Let $d=2$ and $h=0$, $0<t'\le t'_*$ and $\nu$ as in \eqref{eq:nuinterval}. At a fixed positive temperature there is no long-range order for $L\to\infty$ \cite{KomaTasaki92}. But the temperature may go to zero slowly. For $d=2$ the second term of \eqref{eq:onek} contributes at most $C\vartheta\log L$ to the mean over the $k$ with $0<|k|\le\delta$. So \eqref{eq:zero} holds for $0\le T\le c\,(t')^2/\log L$ and $L\ge C$, and as above we get
\[
 \min_{q\in\Lambda^*,\,q_1=0}K_L(q)\ \ge\ c\,(t')^2\qquad\text{for }\ \frac C{L^2}\le T\le\frac{c\,(t')^2}{\log L},\quad L\ge C .
\]
Cao \cite{Cao} has the stiffness of his models in this way for the sequence $T=(t')^2/L$, with his hopping in place of $t'$.
\end{remark}

\section{Flux quantization: the upper bound, and pairs in the presence of a flux}\label{sec:flux}

In this section and the next two we prove Theorem~\ref{thm:flux}. So $d=3$ and $h=0$, the numbers $m$ and $t_2$ are those of Section~\ref{sec:odlro}, $\nu$ satisfies \eqref{eq:nuinterval}, and $H(\theta)$ is the Hamiltonian \eqref{eq:fluxH}. A gauge transformation moves the whole phase to the bonds that are cut by one plane, see Section~\ref{sec:nofield}.

\subsection{Proof of Theorem \ref{thm:flux}}
We collect the parts. \emph{Part (a)} is Theorem~\ref{thm:loops} with Remark~\ref{rem:loopsmodel}: if $t'$ is so small that $r\le\frac12$ and $\vartheta_0(t')^2\le g/(2\log D)$ there, then $r^L\le r^2\,2^{2-L}\le C(t')^2\,2^{-L}$, and the right side of \eqref{eq:rloops} is at most $C(t')^2e^{-cL}$ for large $L$, uniformly in $t'$ and $T$. For \emph{part (b)} we use the symmetries $F(-\theta)=F(\theta)=F(\theta+2\pi)$ of Lemma~\ref{lem:fluxeasy}. So we may assume $0\le\theta\le\pi$. If $\theta\le\frac\pi2$, then $\dist(\theta,\pi\Z)=\theta$. The upper bound is \eqref{eq:fluxupper}. The lower bound is Proposition~\ref{prop:barrier}: for $T\ge(t')^2/L^3$ the last factor in \eqref{eq:barriersmall} is at least $\frac12$, and for smaller $T$ the left side of \eqref{eq:fluxbarrier} is not positive for the $\theta$ in \eqref{eq:barriersmall}, if the constant in $\delta_L$ is large. If $\frac\pi2<\theta\le\pi$, we apply these bounds to $\theta-\pi$ and use part (a). \hfill$\square$

\subsection{The upper bound}
\begin{lemma}\label{lem:fluxeasy}
Let $0\le T\le(t')^2$ and $t'\le t'_1$ with the number $t'_1$ of Section~\ref{sec:infrared}. Then $F(-\theta)=F(\theta)=F(\theta+2\pi)$ and
\begin{equation}\label{eq:fluxupper}
 0\ \le\ F(\theta)-F(0)\ \le\ C(t')^2L\,\theta^2\qquad\text{for all }\theta\in\R .
\end{equation}
\end{lemma}
\begin{proof}
The complex conjugation in the occupation basis maps $H(\theta)$ to $H(-\theta)$. If the phase is moved to one plane, then it enters only through $e^{\mathrm i\theta}$. This gives the two symmetries. The first inequality is Theorem~\ref{thm:domination} without sources, and for $T=0$ its limit.

Let $\rho$ be the Gibbs state of $H(0)$, and $a=\theta/L$. By the variational principle $F(\theta)-F(0)\le\Tr\rho\,(H(\theta)-H(0))$. For a bond $b=\{x,x+e_1\}$ we have $K_b(a)-K_b=(\cos a-1)K_b+\sin a\,J_b$, where $J_b=\mathrm is_b\sum_{i,\sigma}\kappa_i(c^\dagger_{xi\sigma}c_{x+e_1,i\sigma}-c^\dagger_{x+e_1,i\sigma}c_{xi\sigma})$. The state $\rho$ is real, and the matrix of $J_b$ is imaginary and Hermitian, so $\Tr\rho J_b=0$. By \eqref{eq:odd} $|\Tr\rho K_b|\le Ct'$. So $F(\theta)-F(0)\le t'N\,\frac{a^2}2\,Ct'=\frac C2(t')^2L\,\theta^2$. For $T=0$ let $T\to0$.
\end{proof}

\subsection{Pairs at small wave vectors in the presence of the flux}
Let $\langle\,\cdot\,\rangle_\theta$ be the Gibbs state of $H(\theta)$ at the temperature $T=\vartheta(t')^2$, or its limit for $T\to0$. The operators $Q_x$, $P_x$ and $T_k=N^{-1/2}\sum_xe^{\mathrm ik\cdot x}P_x$ are those of Section~\ref{sec:infrared}. They do not depend on $\theta$.

\begin{proposition}\label{prop:onescaleflux}
There is a constant $C$ with
\begin{equation}\label{eq:fluxexc}
 \langle Q_x\rangle_\theta\le C(t')^2\qquad\text{for all }x\in\Lambda,\ |\theta|\le\pi,\ 0\le\vartheta\le1,\ 0<t'\le t'_1 .
\end{equation}
For every $\delta\in(0,1)$ there are $t'_2(\delta)>0$, $\vartheta_2(\delta)>0$ and $L_2(\delta)<\infty$ such that
\begin{equation}\label{eq:fluxbase}
 \frac1N\sum_{|k|<\delta}\langle T_k^\dagger T_k\rangle_\theta\ \ge\ \frac1{1000}
\end{equation}
for all $|\theta|\le\pi$, $0<t'\le t'_2(\delta)$, $0\le\vartheta\le\vartheta_2(\delta)$, all even $L\ge L_2(\delta)$, and all $\nu$ in \eqref{eq:nuinterval}.
\end{proposition}
\begin{proof}
\emph{Excited cells.} Let $W$ be the unitary of Lemma~\ref{lem:ph} for a direction $e$, and $J$ the complex conjugation in the occupation basis. $W$ maps $H(\theta)$ to $H(-\theta)$, and $J$ maps $H(-\theta)$ to $H(\theta)$. So the antiunitary operator $JW$ commutes with $H(\theta)$, and it maps $Q_x$ to $Q_{x+e}$. Hence $\langle Q_x\rangle_\theta$ does not depend on $x$. The rest of the proof of Lemma~\ref{lem:excited} uses only that each $K_b$ is bounded and changes the parity of the number of electrons in the two cells of $b$. This is true for $K_b(\theta/L)$ as well. So \eqref{eq:fluxexc} holds, and also \eqref{eq:odd} for the state $\langle\,\cdot\,\rangle_\theta$.

\emph{The energy.} Let $\rho_\theta$ be the density matrix of $\langle\,\cdot\,\rangle_\theta$, and $S(\cdot)$ the entropy. For a bond $b$ in the direction $e_1$ the operator $K_b-K_b(\theta/L)$ is odd in the two cells of $b$, and its norm is at most $C|\theta|/L$. So by \eqref{eq:odd} its mean value is at most $Ct'|\theta|/L$, and with \eqref{eq:fluxupper}
\begin{align}
 \Tr\rho_\theta H(0)-TS(\rho_\theta)&=F(\theta)+t'\sum_x\bigl\langle K_{\{x,x+e_1\}}-K_{\{x,x+e_1\}}(\theta/L)\bigr\rangle_\theta\notag\\
 &\le F(0)+C(t')^2L+C(t')^2\frac NL\ \le\ F(0)+C(t')^2\frac NL .\label{eq:fluxenergy}
\end{align}
Since $F(0)\le E_0(H(0))$ and $S\le CN$, we get $\langle H(0)\rangle_\theta\le E_0(H(0))+CTN+C(t')^2N/L$.

\emph{The reduction to the doublets.} In Section~\ref{sec:effective} the state enters only through its energy, through the bound for $\langle Q_x\rangle$, and through the conservation of the number of electrons. The rotation $V$ is the one for $\theta=0$. So we can put $\langle\,\cdot\,\rangle_\theta$ in place of $\langle\,\cdot\,\rangle$ there. Lemma~\ref{lem:transfer} holds as it stands, and in \eqref{eq:nearmin} there is one more error,
\[
 \frac1N\varrho(H_{\rm eff})\le\frac1NE_0(H_{\rm eff})+C\Bigl(t'+\vartheta+\frac1L\Bigr).
\]

\emph{The compactness argument.} Suppose that \eqref{eq:fluxbase} fails for some $\delta$. Then there is a sequence of parameters with $t'\to0$, $\vartheta\to0$, $L\to\infty$ and any $\theta_n\in[-\pi,\pi]$ for which it fails. The proof of Proposition~\ref{prop:onescale} takes the average of $\varrho$ over the translations and the symmetries of the torus, so it does not need that $\langle\,\cdot\,\rangle_\theta$ has these symmetries. The additional error $C/L$ goes to zero. So the proof gives the same contradiction.
\end{proof}

\section{Single electrons do not wind}\label{sec:loops}

In this section we show that the free energy has the period $\pi$ in the flux, up to an error that is exponentially small in $L$. The reason is simple: a cell with an odd number of electrons costs energy, so a single electron cannot travel around the torus. \emph{No order is needed}, and no reflection positivity. The result says that the part of the flux dependence that distinguishes the charge $e$ from the charge $2e$ is exponentially small. It does not say that the pairs condense.

\subsection{Setting and result}
Let $d\ge1$, $L\ge3$ and $\Lambda=(\Z/L\Z)^d$, $N=L^d$. The Fock space of each cell $x\in\Lambda$ has the finite dimension $D\ge2$. Let
\begin{equation}\label{eq:Hloops}
 H(\theta)=H_0+t'\sum_bK_b(\theta),\qquad H_0=\sum_{x\in\Lambda}h_x,\qquad t'>0,
\end{equation}
where $h_x$ is a self-adjoint operator of the cell $x$ that conserves the number of electrons in the cell, and $b$ runs over the bonds between neighboring cells. For $b=\{x,y\}$ the operator $K_b=T_b+T_b^\dagger$ moves one electron: $T_b$ is a sum of products of a creation operator of $x$ and an annihilation operator of $y$. For a flux $\theta\in\R$ we put $K_b(\theta)=e^{\mathrm i \theta/L}T_b+e^{-\mathrm i \theta/L}T_b^\dagger$ if $y=x+e_1$, and $K_b(\theta)=K_b$ for the other directions. Let $\kappa=\max_{b,\theta}\norm{K_b(\theta)}$, and let
\[
 F(\theta)=-\tfrac1\beta\log\Tr e^{-\beta H(\theta)}\ \ (0<\beta<\infty),\qquad F(\theta)=\inf{\rm spec}\,H(\theta)\ \ (\beta=\infty).
\]
Let $P_x^{\rm odd}$ be the projection onto the states of the cell $x$ with an odd number of electrons. We assume that these states cost energy: there is $g>0$ with
\begin{equation}\label{eq:gapodd}
 P_x^{\rm odd}h_xP_x^{\rm odd}\ \ge\ \big(\inf{\rm spec}\,h_x+g\big)P_x^{\rm odd}\qquad\text{for all }x\in\Lambda .
\end{equation}

\begin{theorem}[Period $\pi$]\label{thm:loops}
Let $r=8d\kappa t'/g\le\frac12$. Then for all $\theta\in\R$ and all $\beta\in[\frac2g\log D,\infty]$
\begin{equation}\label{eq:rloops}
 \abs{F(\theta+\pi)-F(\theta)}\ \le\ \frac gd\,L^{d-1}\,r^{L}.
\end{equation}
\end{theorem}

A single electron that goes once around the torus in the direction $-e_1$ gets the phase $e^{\mathrm i \theta}$, so $\theta=2\pi$ is the flux $hc/e$, and $\theta=\pi$ is the flux $hc/2e$. The period $2\pi$ is exact, by a gauge transformation \cite{ByersYang}.

\begin{remark}\label{rem:loopsmodel}
For the Hubbard models of Section~\ref{sec:modeldef} with $|\nu-\nu_0|\le C_\nu t'^2$ the assumption \eqref{eq:gapodd} holds with $g=\frac12g_0$ for small $t'$, by Lemma~\ref{lem:cell}, because the two lowest states of a cell have an even number of electrons. The signs $s_b$ and the boundary conditions play no role.
\end{remark}

\subsection{Proof}
We subtract constants and assume $\inf{\rm spec}\,h_x=0$ for all $x$. By the gauge transformation $\exp(i\frac\theta L\sum_xx_1n_x)$, $0\le x_1<L$, with $n_x$ the number of electrons in $x$, the flux moves to the bonds with $x_1=L-1$, $y_1=0$. We call them the bonds of the \emph{plane}. They get the phase $e^{\pm i\theta}$, and all others have the phase $1$. We use the same letters for the operators after the transformation. So $K_b(\theta+\pi)=-K_b(\theta)$ for the bonds of the plane.

\paragraph{Step 1: loops.} Let $0<\beta<\infty$. We expand in all hops,
\begin{equation}\label{eq:loopsF}
 \begin{aligned}
 Z(\theta)&=\Tr e^{-\beta H(\theta)}\\
 &=\sum_{n\ge0}(-t')^n\int_{\beta>t_1>\dots>t_n>0}\sum_{b_1,\dots,b_n}\Tr\,e^{-(\beta-t_1)H_0}K_{b_1}e^{-(t_1-t_2)H_0}K_{b_2}\cdots K_{b_n}e^{-t_nH_0}\,dt_1\cdots dt_n,
 \end{aligned}
\end{equation}
and we insert the decomposition of the unity into the projections on given parities of all cells at the time $0$. $H_0$ conserves these parities, and $K_b$ changes the parity of exactly the two cells of $b$. So for each term the parity of each cell is known at each time, and the term vanishes unless the parities at $0$ and at $\beta$ are the same. We call the parities at the time $0$ together with the list $(t_i,b_i)$ a \emph{history}. Time is a circle of length $\beta$.

An \emph{odd segment} is a cell together with a maximal interval of time on which it is odd. It has two ends, or it is a full circle. At a hop on $b=\{x,y\}$ the cell $x$ changes its parity, so exactly one odd segment of $x$ ends there (it lies before or after the hop), and the same holds for $y$. Up to a set of measure zero no two hops happen at the same time. So each hop joins two ends of odd segments, and each end belongs to one hop. \emph{The odd segments and the hops form disjoint closed loops.}

\paragraph{Step 2: signs.} If $\theta$ is replaced by $\theta+\pi$, the term of a history gets the factor $(-1)^m$, where $m$ is the number of its hops on bonds of the plane. Each hop belongs to one loop. We call a loop \emph{winding} if it contains an odd number of hops on bonds of the plane, that is, if it goes around the torus an odd number of times in the direction $e_1$. So $(-1)^m=\prod_\gamma s(\gamma)$ over the loops of the history, with $s(\gamma)=-1$ for winding loops and $s(\gamma)=1$ for the others. We write $\prod_\gamma s(\gamma)=\sum_S(-2)^{|S|}$, the sum over all sets $S$ of winding loops of the history. So
\begin{equation}\label{eq:subsets}
 Z(\theta+\pi)-Z(\theta)=\sum_{S\ne\emptyset}(-2)^{|S|}\,Z(\theta;S),
\end{equation}
where $S$ runs over the finite sets of disjoint winding loops (the sum includes the integral over the times of their hops), and $Z(\theta;S)$ is the sum of the terms of \eqref{eq:loopsF} for $\theta$ over all histories that contain the loops of $S$.

\paragraph{Step 3: the rest is free.} Fix $S$. Let $t_1>\dots>t_n$ be the times of all hops of the loops in $S$ and $b_1,\dots,b_n$ their bonds. These times cut the circle into intervals $I_1,\dots,I_n$ of lengths $\tau_1,\dots,\tau_n$, $\sum_j\tau_j=\beta$. Let $O_j$ be the set of the cells that carry an odd segment of $S$ during $I_j$. A history contains $S$ if and only if it has the hops of $S$, the cells of $O_j$ are odd during $I_j$ and are not touched by any other hop in this time, and at each $t_j$ the two cells of $b_j$ change their parity in the way that is given by $S$. There is no other restriction for the other hops. So we can sum over them:
\begin{equation}\label{eq:rest}
 Z(\theta;S)=(-t')^n\,\Tr\prod_{j=1}^n\big(A_j\,P_j\,e^{-\tau_jH_j}\big),\qquad H_j=H_0+t'\sum_{b:\ b\cap O_j=\emptyset}K_b(\theta),
\end{equation}
in the order of the times. Here $P_j=\prod_{x\in O_j}P^{\rm odd}_x$ commutes with $H_j$, and $A_j$ is the operator $K_{b}(\theta)$ of the hop at the end of $I_j$, multiplied from both sides by projections on the parities of its two cells. So $\norm{A_j}\le\kappa$. All operators in \eqref{eq:rest} are even, so there are no further signs. By H\"older's inequality for traces
\[
 \abs{Z(\theta;S)}\le(\kappa t')^n\prod_{j=1}^n\big(\Tr P_je^{-\beta H_j}\big)^{\tau_j/\beta}.
\]

\paragraph{Step 4: odd cells cost energy.} In $H_j$ the cells of $O_j$ are decoupled from each other and from the rest. So the Gibbs state $\rho_j$ of $H_j$ is a product, and in $\rho_j$ the parities of the cells of $O_j$ are conserved. The hops $K_b(\theta)$ with $b\cap O_j\ne\emptyset$ change one of these parities, so their mean value in $\rho_j$ is zero. By the inequality of Peierls and Bogoliubov
\begin{equation}\label{eq:PB}
 Z(\theta)\ \ge\ \Tr e^{-\beta H_j}\,\exp\Big(-\beta t'\sum_{b\cap O_j\ne\emptyset}\Tr\rho_jK_b(\theta)\Big)=\Tr e^{-\beta H_j}.
\end{equation}
In the quotient of $\Tr P_je^{-\beta H_j}$ and $\Tr e^{-\beta H_j}$ only the traces over the cells of $O_j$ are left. For one cell $\Tr e^{-\beta h_x}\ge1$ and $\Tr P_x^{\rm odd}e^{-\beta h_x}\le De^{-\beta g}$ by \eqref{eq:gapodd}. Together
\[
 \Tr P_je^{-\beta H_j}\le Z(\theta)\,\big(De^{-\beta g}\big)^{|O_j|}\le Z(\theta)\,e^{-\beta g|O_j|/2}\qquad\text{for }\beta\ge\tfrac2g\log D .
\]
Let $n(\gamma)$ be the number of hops of a loop and $l(\gamma)$ the total length of its odd segments. Since $\sum_j\tau_j|O_j|=\sum_{\gamma\in S}l(\gamma)$,
\begin{equation}\label{eq:weight}
 \abs{Z(\theta;S)}\le Z(\theta)\prod_{\gamma\in S}w(\gamma),\qquad w(\gamma)=(\kappa t')^{n(\gamma)}e^{-g\,l(\gamma)/2}.
\end{equation}

\paragraph{Step 5: the sum over the loops.} The bound \eqref{eq:weight} is a product, so \eqref{eq:subsets} gives
\[
 Z(\theta+\pi)\le e^\epsilon Z(\theta),\qquad\epsilon=2\int_{\rm winding}w(\gamma)\,d\gamma .
\]
A winding loop has a hop on a bond of the plane. There are $L^{d-1}$ such bonds, and the time of the hop lies in an interval of length $\beta$. From this hop we follow the loop, starting at the cell with $x_1=0$. The next odd segment lies before or after the hop in time (two choices), it has a length $\tau>0$, and at its end there is a hop to one of $2d$ neighbors. This gives at most the factor
\[
 2\cdot2d\,\kappa t'\int_0^\infty e^{-g\tau/2}d\tau=\frac{8d\kappa t'}g=r
\]
for each hop after the first one. The last segment leads back to the first hop, so its length is fixed by the others, and there are two choices for its direction. A winding loop goes around the torus, and a hop changes only one coordinate, by one. So it has at least $L$ hops, and
\[
 \epsilon\le2\cdot\beta L^{d-1}\kappa t'\cdot2\sum_{n\ge L}r^{n-1}\le8\,\beta L^{d-1}\kappa t'\,r^{L-1}=\frac gd\,\beta L^{d-1}r^L .
\]

\paragraph{Step 6: both directions.} The bound of Step 5 holds for every flux. We use it for $\theta+\pi$ in place of $\theta$. Since $Z(\theta+2\pi)=Z(\theta)$, it says $Z(\theta)\le e^\epsilon Z(\theta+\pi)$. So for all finite $\beta\ge\frac2g\log D$
\[
 \abs{F(\theta+\pi)-F(\theta)}=\frac1\beta\,\Bigl|\log\frac{Z(\theta+\pi)}{Z(\theta)}\Bigr|\le\frac\epsilon\beta\le\frac gd\,L^{d-1}r^L .
\]
\emph{The right side does not depend on $\beta$.} On a given torus $F(\theta)$ converges for $\beta\to\infty$ to the lowest eigenvalue of $H(\theta)$. This proves \eqref{eq:rloops}, also for $\beta=\infty$.\hfill$\square$

\begin{remark}
The theorem holds in every dimension, and for each chemical potential in $h_x$ for which odd cells cost energy. It does not use translation invariance. It also holds for a normal state of pairs. If in such a state $F(\theta)-F(0)$ goes to zero for all $\theta$ as $L\to\infty$, then the theorem says very little. It becomes a statement about a superconductor together with the lower bound of Theorem~\ref{thm:flux}(b).
\end{remark}

\section{The barrier between two minima}\label{sec:barrier}

In this section $d=3$, $h=0$ and $|\theta|\le\frac\pi2$. The numbers $m$ and $t_2$ are those of Section~\ref{sec:odlro}, and $\nu$ satisfies \eqref{eq:nuinterval}. The flux $\theta$ goes through the torus with the potential $A_x=A:=\theta/L$ for all $x$, and $H_\theta=H(A,0)$. We write $\langle\,\cdot\,\rangle$ for the state of $H_\theta$ at the temperature $T=\vartheta t'^2$, $0\le\vartheta\le1$. For a Hermitian matrix $K$ let
$\mathfrak F(K)=-T\log\Tr e^{-K/T}$ if $T>0$, and let $\mathfrak F(K)$ be the lowest eigenvalue of $K$ if $T=0$. We put $\delta F=\mathfrak F(H_\theta)-\mathfrak F(H_{\theta=0})$.
By Theorem~\ref{thm:domination} $\delta F\ge0$. Constants $C,c>0$ do not depend on $\theta,\vartheta,t',\nu,L$.

\begin{proposition}\label{prop:barrier}
There are $c,\vartheta_0,t'_*>0$ and $C_*,L_*<\infty$ such that for $0<t'\le t'_*$, $0\le T=\vartheta t'^2\le\vartheta_0t'^2$, all $\nu$ in \eqref{eq:nuinterval}, all even $L\ge L_*$ and $|\theta|\le\frac\pi2$
\begin{align}
 \delta F&\ \ge\ c\,t'^2\,\theta^2L&&\text{if }\ \theta^2\ge C_*\Bigl(\frac\vartheta L+\frac1{L^4}\Bigr),\label{eq:barrier}\\
 \delta F&\ \ge\ c\,t'^2\,\theta^2L\,\frac{\vartheta}{\vartheta+L^{-3}}&&\text{for all other }\theta.\label{eq:barriersmall}
\end{align}
\end{proposition}

So for $T\ge t'^2/L^3$ the bound $\delta F\ge c\,t'^2\theta^2L$ holds for all $|\theta|\le\frac\pi2$, and at $T=0$ we have $\delta F\ge c\,t'^2\theta^2L-Ct'^2L^{-3}$.

\emph{The idea.} At small momenta the pair field has a fixed weight. A pair has two charges, so a pair field $e^{\mathrm ik_1x_1}$ is twisted by the angle $k_1-2A$ from cell to cell. We show that a weight at such a momentum costs a free energy of the order $t'^2(k_1-2A)^2L^3$. If $\delta F$ is small compared with $t'^2L$, only
the momentum $k=0$ is left, and then $\delta F$ is at least of the order $t'^2A^2L^3$. The tool is Theorem~\ref{thm:domination} with sources on a few lines parallel to $e_1$.

The notation is that of Section~\ref{sec:infrared}. The operators $Q_x,P_x,X_x$ and the number $a\ne0$ do not depend on $\theta$, while $\hat p_x$ and $Y_x=Q_x\mathring p_xQ_x+(\hat p_x-\mathring p_x)$ are formed with $H_\theta$. An upper index $-$ denotes the part of an operator that lowers
the number of electrons by two, and $+$ the part that raises it by two. So $P_x=P_x^-+P_x^+$ with $P_x^+=(P_x^-)^\dagger$, and $\hat p^\gamma_x=e^{\mathrm i\gamma}\hat p_x^-+e^{-\mathrm i\gamma}\hat p_x^+$. Let $\Lambda^\perp=(\Z/L\Z)^2$ and $x=(x_1,x_\perp)$. A \emph{line} is a set $\Z/L\Z\times\{z\}$ with $z\in\Lambda^\perp$.

\emph{Temperature zero.} The length $s\in[\frac12s_1,s_1]$ of the windows is chosen as in Section~\ref{sec:infrared}, with $\beta=N_{\rm w}s$. For $T=0$ we fix one such $s$ and let $N_{\rm w}\to\infty$ on the given torus. Then $\mathfrak F$ and the mean values of the finitely many operators
$T_k,X_x,Y_x$ converge, the latter to the mean over the ground states. So it is enough to prove Lemmas~\ref{lem:perp} and~\ref{lem:field} for $T>0$, with constants that do not depend on $T$.

\subsection{Momenta that are not parallel to $e_1$}

\begin{lemma}\label{lem:perp}
For all $k=(k_1,k_\perp)\in\Lambda^*$ with $k_\perp\ne0$
\[
 \langle T_k^\dagger T_k\rangle\le C\Bigl[\frac1{|k_\perp|}+\frac\vartheta{|k_\perp|^2}+\sigma_k^2+t'\Bigr],\qquad\text{and}\qquad \frac1N\sum_{k\in\Lambda^*}\sigma_k^2\le Ct'^2 ,
\]
where $\sigma_k^2=\langle X_kX_k^\dagger\rangle+\langle X_k'^\dagger X_k'\rangle+\langle Y_k^\dagger Y_k\rangle$ as in Section~\ref{sec:infrared}.
\end{lemma}
\begin{proof}
Consider sources on bonds in the directions $e_2$ and $e_3$ only, with $\gamma=0$. A reflection at planes perpendicular to $e_2$ or $e_3$ does not change the phases $A$ on the bonds in the direction $e_1$, see \eqref{eq:mirrorA}, and every bond with a source is cut by such planes. So Step~4 in the proof of
Theorem~\ref{thm:domination}, with these reflections only, gives $|Z[A,\varphi]|\le Z[A,0]$. The bonds with sources have no phase, so $S_{bw}=p_{x,w}-p_{y,w}$. The terms of first order vanish, because $H_\theta$ conserves the number of electrons, and the real part of the terms of second order satisfies \eqref{eq:second}. The proof of
Corollary~\ref{cor:operator} uses only that the operators $\hat p_x$ are Hermitian and quasi-local, and Lemma~\ref{lem:quasi} holds for $H_\theta$ with the same proof. With numbers $g_b$ on the bonds in the directions $e_2,e_3$ we obtain $\mathfrak q(\hat p_k)\le C/(t'^2\mathcal E_\perp(k))$, where $\mathcal E_\perp(k)=|1-e^{\mathrm ik_2}|^2+|1-e^{\mathrm ik_3}|^2$.

Section~\ref{sec:infrared} now applies without change, with $\mathcal E_\perp$ in place of $\mathcal E$, and \eqref{eq:onek} is the claim. We only have to see that $\langle Q_x\rangle$ does not depend on $x$. The unitary $W$ of Lemma~\ref{lem:ph} maps $H(A,0)$ to $H(-A,0)$ and $Q_x$ to $Q_{x+e}$, the complex conjugation maps $H(-A,0)$ to $H(A,0)$, and
$\langle Q_x\rangle$ is real.
\end{proof}

\subsection{Sources on a few lines}

Let $R$ be a set of $n$ lines, and let $y$ be a real function on $\Z/L\Z$. We take the sources
\begin{equation}\label{eq:linesource}
 \varphi_{bw}=\arctan y(x_1)\quad\text{for }b=(x,x+e_1)\text{ on a line of }R\text{ and all windows }w,
\end{equation}
and $\varphi_{bw}=0$ for all other bonds.

\begin{lemma}\label{lem:lines}
$|Z[A,\varphi]|\le Z[A,0]\,\exp\bigl(\frac n{L^2}\,\beta\,\delta F\bigr)$ for $0<\beta<\infty$.
\end{lemma}
\begin{proof}
For $D\subset\Lambda^\perp$ let $Z(D)$ be $|Z[A,\varphi]|$ with the sources \eqref{eq:linesource} on the lines of $D$, and
\[
 G(D)=Z(D)\,Z[A,0]^{-1+|D|/L^2}\,Z[0,0]^{-|D|/L^2}.
\]
Reflections at planes perpendicular to $e_2$ or $e_3$ cut no line, and they change neither $A$ nor $y$. So \eqref{eq:CS} gives $G(D)\le G(D^{\rm L})^{1/2}G(D^{\rm R})^{1/2}$, where $D^{\rm L}$ and $D^{\rm R}$ are the symmetric sets that agree with $D$ on one of the halves. As in the proof of Proposition~\ref{prop:chess},
a maximizer of $G$ with the largest number of pairs of neighbors that both belong to $D$ or both do not belong to $D$ is $\emptyset$ or $\Lambda^\perp$. We have $G(\emptyset)=1$, and $G(\Lambda^\perp)=Z(\Lambda^\perp)/Z[0,0]\le1$ by Theorem~\ref{thm:domination}. So $G(D)\le1$ for all $D$, and $Z[0,0]/Z[A,0]=e^{\beta\,\delta F}$.
\end{proof}

The next lemma turns the sources in the windows into a pair field in the Hamiltonian. Let $\lambda=B^{-1}=t'/(2s\|f\|_1)$. For a function $y$ and a phase $\gamma$ we put
\begin{equation}\label{eq:u}
 u(r)=e^{\mathrm i\gamma}\bigl(e^{-\mathrm iA}y(r)-e^{\mathrm iA}y(r-1)\bigr),\qquad r\in\Z/L\Z.
\end{equation}
With $S_{bw}=p^{\gamma-A}_{x,w}-p^{\gamma+A}_{x+e_1,w}$ this gives $\sum_by(x_1)S_{bw}=\sum_x\bigl(u(x_1)\,p^-_{x,w}+\overline{u(x_1)}\,p^+_{x,w}\bigr)$, both sums over the lines of $R$. \emph{The sources of neighboring bonds nearly cancel in this sum.} Let
\begin{equation}\label{eq:Xhat}
 \hat X_R=\lambda\sum_{x\text{ on }R}\bigl(u(x_1)\,\hat p^-_x+\overline{u(x_1)}\,\hat p^+_x\bigr).
\end{equation}

\begin{lemma}\label{lem:field}
There is $c_0>0$ such that for $\lambda n\sum_r|u(r)|\le c_0$ and $\lambda^2n\sum_ry(r)^2\le c_0$
\[
 \mathfrak F(H_\theta)-\mathfrak F\bigl(H_\theta-s^{-1}\hat X_R\bigr)\ \le\ Cn\sum_ry(r)^2+\frac n{L^2}\,\delta F .
\]
\end{lemma}
\begin{proof}
Let $\|y\|^2=\sum_ry(r)^2$, $\epsilon_1=\lambda n\sum_r|u(r)|$ and $\epsilon_2=\lambda^2n\|y\|^2$.

\emph{The window as an operator.} Let $U=e^{-sH_\theta}$. As in Section~\ref{sec:domination}, one window with its sources is the operator $U^{1/2}\Gamma U^{1/2}$, where $\Gamma$ belongs to the insertion $\prod_b\cos\varphi_b\,(1+\lambda y_bS_b)$. This insertion is the same in all windows, so
$Z[A,\varphi]=\Tr(U^{1/2}\Gamma U^{1/2})^{N_{\rm w}}$. By the proof of Lemma~\ref{lem:quasi}(b) the reflection of the time in the window maps each even symbol $p^\gamma_{x}$ to itself, hence $\Gamma$ is Hermitian.

\emph{Symbols.} The insertion of a product of $m$ fields $p^\pm_x$ into one window is an operator of norm at most $C^m$, since the operators $c^\sharp(t)$ in \eqref{eq:phat} are bounded. For a power series in the commuting symbols $p_x^\pm$ let $|\cdot|$ be the sum of the absolute values of its coefficients, with a factor $C$ for
each $p$. This norm is submultiplicative, and it bounds the norm of the operator. Now
\[
 \prod_b(1+\lambda y_bS_b)=e^{X+X'},\qquad X=\lambda\sum_by_bS_b,\qquad X'=\sum_b\sum_{m\ge2}\frac{(-1)^{m+1}}m(\lambda y_bS_b)^m .
\]
We have $|X|\le C\epsilon_1$, and $|X'|\le C\epsilon_2$ since $\lambda|y_b|\le\epsilon_2^{1/2}$ is small. So the operators of $e^{X+X'}$ and of $e^X$ differ by at most $C\epsilon_2$. The operators $\hat X_R^m$ and the operator of $X^m$ differ only by the order of the factors $c^\sharp(t)$. As in Lemma~\ref{lem:quasi}(c), an exchange of a factor at $x$
and one at $x'$ costs at most $C^me^{-\dist(x,x')}$. So for $m\ge2$ the difference is at most
\[
 m^2C^m\epsilon_1^{m-2}\,\lambda^2\sum_{x,x'}|u(x_1)||u(x_1')|e^{-\dist(x,x')}\le m^2C^m\epsilon_1^{m-2}\,\lambda^2n\sum_r|u(r)|^2\le m^2C^m\epsilon_1^{m-2}\epsilon_2 ,
\]
because $\sum_r|u(r)|^2\le4\|y\|^2$. We divide by $m!$ and sum. So the operator of $e^{X+X'}$ is at least $e^{\hat X_R}-C\epsilon_2$. For small $c_0$ we have $\|\hat X_R\|\le1$, and then $e^{\hat X_R}-C\epsilon_2\ge e^{\hat X_R}(1-eC\epsilon_2)>0$. The operator $\Gamma$ is this operator times the number $\prod_b\cos\varphi_b$, and $\cos\varphi_b=(1+y_b^2)^{-1/2}\ge e^{-y_b^2/2}$. Hence
\[
 \Gamma\ \ge\ e^{-n\|y\|^2/2}\,(1-eC\epsilon_2)\,e^{\hat X_R}\ >\ 0 .
\]
The logarithm is operator monotone, and $\epsilon_2=\lambda^2n\|y\|^2\le Cn\|y\|^2$. So
\begin{equation}\label{eq:logG}
 \log\Gamma\ \ge\ \hat X_R-Cn\|y\|^2 .
\end{equation}

\emph{From the product to a Gibbs state.} For positive matrices $V,V'$ and $M\ge1$ the inequality of Araki, Lieb and Thirring \cite{Araki90} says $\Tr(V^{1/2}V'V^{1/2})^{MN_{\rm w}}\le\Tr(V^{M/2}V'^MV^{M/2})^{N_{\rm w}}$. We take $V=U^{1/M}$, $V'=\Gamma^{1/M}$ and let $M\to\infty$. The left side
tends to $\Tr\exp(N_{\rm w}(\log\Gamma-sH_\theta))$. With \eqref{eq:logG}, the monotonicity of $K\mapsto\Tr e^K$, and $N_{\rm w}s=\beta$
\[
 Z[A,\varphi]=\Tr(U^{1/2}\Gamma U^{1/2})^{N_{\rm w}}\ \ge\ \Tr e^{N_{\rm w}(\log\Gamma-sH_\theta)}\ \ge\ e^{-CN_{\rm w}n\|y\|^2}\,\Tr e^{-\beta(H_\theta-\hat X_R/s)} .
\]
Together with Lemma~\ref{lem:lines} this is the claim for $T>0$, after taking the logarithm and dividing by $\beta$. For $T=0$ let $N_{\rm w}\to\infty$ with $s$ fixed.
\end{proof}

\subsection{What the field gains}

Let $\mathcal Q$ be a set of lines, let $u$ be given by \eqref{eq:u}, and put $u_x=u(x_1)$ if $x$ is on a line of $\mathcal Q$ and $u_x=0$ otherwise. Let $\|u\|_1=\sum_x|u_x|$, $\|u\|_2^2=\sum_x|u_x|^2$,
\begin{equation}\label{eq:O}
 O=\sum_x\bigl(u_xP_x^-+\overline{u_x}P_x^+\bigr),\qquad\sigma^2=\langle O^2\rangle .
\end{equation}
Then $\|O\|\le\|u\|_1$. By Lemma~\ref{lem:split} the operator \eqref{eq:Xhat} for all lines of $\mathcal Q$ is $\hat X_{\mathcal Q}=\lambda(aO+\Xi+\Xi^\dagger+Y)$ with
\[
 \Xi=\sum_x\bigl(u_xX_x^-+\overline{u_x}X_x^+\bigr),\qquad Y=\sum_x\bigl(u_xY_x^-+\overline{u_x}Y_x^+\bigr),\qquad\text{and we put}\qquad\tau^2=\langle\Xi\Xi^\dagger\rangle+\langle Y^2\rangle .
\]

\begin{lemma}\label{lem:double}
$|\langle[O,[H_\theta,O]]\rangle|\le Ct'^2\|u\|_2^2$.
\end{lemma}
\begin{proof}
By \eqref{eq:Hsplit} and \eqref{eq:commK} $[H_\theta,P^\pm_y]=t'\sum_{b\ni y}[K_b(A),P^\pm_y]+(\nu-\nu_0)[M_y,P_y^\pm]$. The commutator of the last term with $P_x^\pm$ vanishes for $x\ne y$, and it is at most $Ct'^2$ for $x=y$. The commutator $[P_x^\pm,[K_b(A),P_y^\pm]]$ vanishes unless $x\in b$, and it is odd in both cells of $b$. By \eqref{eq:odd} its
mean value is at most $Ct'$. The sum over $x$ and $y$ gives the claim.
\end{proof}

\begin{lemma}\label{lem:gain}
There are $C_1<\infty$, $c_1>0$ with the following property. Let $\sigma^2\ge C_1(\tau^2+\|u\|_2^2)>0$, and let $1\le n\le|\mathcal Q|$. Then there is a set $R\subset\mathcal Q$ of $n$ lines such that for all $\phi>0$ and $0<\eta\le1$ with $\eta\|u\|_1\le\sigma$
\[
 \mathfrak F(H_\theta)-\mathfrak F\bigl(H_\theta-s^{-1}\phi\hat X_R\bigr)\ \ge\ c_1\,\eta\,\phi\,\lambda\,\sigma\,\frac n{|\mathcal Q|}-C\eta^2\Bigl(\frac{t'^2\|u\|_2^2}{\sigma^2}+T\Bigr).
\]
\end{lemma}
\begin{proof}
Let $\rho$ be the density matrix of $\langle\,\cdot\,\rangle$. For $T=0$ it is the normalized projection onto the ground states. With a sign $\pm$ that is chosen below, let
\[
 D=\frac{1\pm\eta O/\sigma}{(1+\eta^2)^{1/2}},\qquad\rho'=D\rho D,\qquad\rho''=\rho^{1/2}D^2\rho^{1/2}.
\]
Since $H_\theta$ conserves the number of electrons, mean values of products with an odd number of factors $O$, $\hat X$ vanish. So $\Tr\rho'=\Tr\rho''=\langle D^2\rangle=1$.

\emph{The free energy of $\rho'$.} That one can compare $\rho'$ and $\rho''$ in this way is an idea of Cao \cite{Cao}, in his proof of the symmetry breaking at positive temperature. The matrices $\rho'=(D\rho^{1/2})(D\rho^{1/2})^\dagger$ and $\rho''=(D\rho^{1/2})^\dagger(D\rho^{1/2})$ have the same nonzero eigenvalues, so they have the same entropy $S$. Since $\rho$ commutes with $H_\theta$,
\[
 \Tr\rho'H_\theta-\Tr\rho''H_\theta=\bigl\langle DH_\theta D-\tfrac12(D^2H_\theta+H_\theta D^2)\bigr\rangle=\tfrac12\langle[D,[H_\theta,D]]\rangle=\frac{\eta^2}{2(1+\eta^2)\sigma^2}\langle[O,[H_\theta,O]]\rangle .
\]
By Lemma~\ref{lem:double} this is at most $C\eta^2t'^2\|u\|_2^2/\sigma^2$. For $T=0$ $\Tr\rho''H_\theta=\mathfrak F(H_\theta)$. For $T>0$ we have $\Tr\rho''H_\theta-TS(\rho'')=\mathfrak F(H_\theta)+T\,S(\rho''|\rho)$ with the relative entropy. This is at most the relative entropy of Belavkin and Staszewski \cite{HiaiPetz91}, which is
$\Tr\rho\,D^2\log D^2$ here. Since $v\log v\le v(v-1)$ for $v\ge0$,
\[
 S(\rho''|\rho)\le\langle D^4\rangle-1=\langle(D^2-1)^2\rangle\le4\eta^2+\eta^4\frac{\langle O^4\rangle}{\sigma^4}\le5\eta^2 .
\]
Here we used $D^2-1=(1+\eta^2)^{-1}(\pm2\eta O/\sigma+\eta^2(O^2/\sigma^2-1))$, and $\langle O^4\rangle\le\|O\|^2\sigma^2$ with $\eta\|O\|\le\sigma$. Hence for all $T\ge0$
\begin{equation}\label{eq:trialF}
 \Tr\rho'H_\theta-TS(\rho')\le\mathfrak F(H_\theta)+C\eta^2\Bigl(\frac{t'^2\|u\|_2^2}{\sigma^2}+T\Bigr).
\end{equation}

\emph{The field.} We have $\Tr\rho'\hat X_{\mathcal Q}=\pm\frac{2\eta}{(1+\eta^2)\sigma}\operatorname{Re}\langle O\hat X_{\mathcal Q}\rangle$. In $\langle O(\Xi+\Xi^\dagger+Y)\rangle$ the terms with $\Xi^\dagger$ and $Y$ are at most $\sigma\tau$. The operators $X_x$ act on one cell, so $|\langle O\Xi\rangle|\le|\langle\Xi O\rangle|+\|[O,\Xi]\|\le\sigma\tau+C\|u\|_2^2$. For the sign
$\pm$ of $a$ and large $C_1$ we get $\Tr\rho'\hat X_{\mathcal Q}\ge\frac12|a|\eta\lambda\sigma$. This is a sum over the lines of $\mathcal Q$. For the set $R$ of the $n$ lines with the largest contributions $\Tr\rho'\hat X_R\ge\frac n{|\mathcal Q|}\frac12|a|\eta\lambda\sigma$. The contributions are proportional to $\eta/(1+\eta^2)$, so $R$ does not depend on $\eta$. The variational principle
$\mathfrak F(H_\theta-s^{-1}\phi\hat X_R)\le\Tr\rho'(H_\theta-s^{-1}\phi\hat X_R)-TS(\rho')$ and \eqref{eq:trialF} give the claim.
\end{proof}

\subsection{Fourier coefficients}

For $r\in\Lambda$ let $\sigma_{(r)}$, $\tau_{(r)}$ be the numbers $\sigma,\tau$ for the translated coefficients $u_{x-r}$. They belong to a translated function $y$ and a translated set $\mathcal Q$. Let $\hat u(k)=\sum_xu_xe^{-\mathrm ik\cdot x}$.

\begin{lemma}\label{lem:fourier}
Let $\mathcal K\subset\Lambda^*$ with $\mathcal K=-\mathcal K$ and $|\hat u(k)|\ge m$ for $k\in\mathcal K$. Then
\[
 \frac1N\sum_{r\in\Lambda}\sigma_{(r)}^2\ge\frac{m^2}N\sum_{k\in\mathcal K}\langle T_k^\dagger T_k\rangle,\qquad
 \frac1N\sum_{r\in\Lambda}\tau_{(r)}^2\le\frac1N\sum_{k\in\Lambda^*}|\hat u(k)|^2\bigl(\sigma_k^2+\sigma_{-k}^2\bigr).
\]
\end{lemma}
\begin{proof}
Let $P_k^\pm=N^{-1/2}\sum_xe^{\mathrm ik\cdot x}P_x^\pm$. With $\sum_r\overline{u_{x-r}}\,u_{x'-r}=N^{-1}\sum_k|\hat u(k)|^2e^{\mathrm ik\cdot(x'-x)}$ and the conservation of the number of electrons
\[
 \frac1N\sum_r\sigma_{(r)}^2=\frac1N\sum_k|\hat u(k)|^2\bigl(\langle(P_k^-)^\dagger P_k^-\rangle+\langle P_k^-(P_k^-)^\dagger\rangle\bigr).
\]
Since $(P_k^+)^\dagger=P_{-k}^-$, we have $\langle T_k^\dagger T_k\rangle=\langle(P_k^-)^\dagger P_k^-\rangle+\langle P_{-k}^-(P_{-k}^-)^\dagger\rangle$. The sum over $\mathcal K$ gives the first claim. In the same way $\langle\Xi\Xi^\dagger\rangle$ gives $\langle X_k^-(X_k^-)^\dagger\rangle$ with the factor $|\hat u(k)|^2$ and $\langle X_k^+(X_k^+)^\dagger\rangle$ with the factor
$|\hat u(-k)|^2$, and $\langle Y^2\rangle$ gives $\langle(Y_k^\mp)^\dagger Y_k^\mp\rangle$ with the factors $|\hat u(\pm k)|^2$.
\end{proof}

\paragraph{Tents.} For $\ell=2^i$ with $2\le\ell\le L/2$ let $y_\ell(r)=(1-|r|/\ell)_+$, where $|r|$ is the distance of $r$ to $0$ on $\Z/L\Z$, and let $u_\ell$ be the function \eqref{eq:u} for $y_\ell$ and $\gamma=0$. Since $|u_\ell(r)|\le|y_\ell(r)-y_\ell(r-1)|+|A|(y_\ell(r)+y_\ell(r-1))$ and $|A|\ell\le\frac\pi4$,
\begin{equation}\label{eq:tent}
 \sum_ry_\ell(r)^2\le2\ell,\qquad\sum_r|u_\ell(r)|\le C,\qquad\sum_r|u_\ell(r)|^2\le C/\ell .
\end{equation}
The Fourier coefficients are, for $k_1\in\frac{2\pi}L\Z$ with $0<|k_1|\le\pi$,
\[
 |\hat u_\ell(k_1)|=\Bigl|\sum_ru_\ell(r)e^{-\mathrm ik_1r}\Bigr|=2\bigl|\sin(\tfrac{k_1}2-A)\bigr|\cdot\frac1\ell\,\frac{\sin^2(k_1\ell/2)}{\sin^2(k_1/2)} ,
\]
and $|\hat u_\ell(0)|=2|\sin A|\,\ell\le C\ell/L$. For $k_1\ne0$ we have $|A|\le\frac\pi{2L}\le\frac{|k_1|}4$. So $|\hat u_\ell(k_1)|\le C\min(|k_1|\ell,(|k_1|\ell)^{-1})$, and
\begin{equation}\label{eq:tentlow}
 |\hat u_\ell(k_1)|\ge c\quad\text{for }\ \frac\pi{2\ell}\le|k_1|\le\frac\pi\ell,\qquad\qquad\sum_{\ell=2^i\le L/2}|\hat u_\ell(k_1)|^2\le C\quad\text{for all }k_1 .
\end{equation}

\subsection{Proof of (\ref{eq:barrier})}

By Proposition~\ref{prop:onescaleflux} there is a number $w>0$ such that for every $\delta\in(0,\frac12)$, if $t'$ and $\vartheta$ are small and $L$ is large, depending on $\delta$ only,
\begin{equation}\label{eq:wflux}
 \frac1N\sum_{|k|\le\delta}\langle T_k^\dagger T_k\rangle\ge w\qquad\text{for all }|\theta|\le\tfrac\pi2 .
\end{equation}
Let $\kappa\in(0,1)$ be a constant that is chosen below. If $\delta F\ge\kappa t'^2L$, then \eqref{eq:barrier} holds. So we assume from now on that
\begin{equation}\label{eq:kappa}
 \delta F\le\kappa\,t'^2L .
\end{equation}

\paragraph{The momenta near the axis.} For $\ell=2^i$, $2\le\ell\le L/2$, let $q=q_\ell=\min\bigl(L,\max(\ell,\lfloor\vartheta^{-1}\rfloor)\bigr)$ and
\[
 \mathcal K_\ell=\Bigl\{k\in\Lambda^*:\ \frac\pi{2\ell}\le|k_1|\le\frac\pi\ell,\ |k_2|,|k_3|\le\frac1q\Bigr\},\qquad\mathcal M_\ell^2=\frac1N\sum_{k\in\mathcal K_\ell}\langle T_k^\dagger T_k\rangle\le1 .
\]
(For $\vartheta=0$ we have $q=L$. If $q=L$, then $k_\perp=0$ on $\mathcal K_\ell$.) We claim that
\begin{equation}\label{eq:shell}
 \mathcal M_\ell^2\le C\Bigl[\Bigl(\frac{\kappa\ell}L\Bigr)^{1/2}+\frac{1+\vartheta\ell}{q_\ell^2}+\mathcal S_\ell^2\Bigr],\qquad\text{with numbers }\ \mathcal S_\ell\ \text{ such that }\ \sum_\ell\mathcal S_\ell^2\le Ct'^2 .
\end{equation}

Let $\mathcal Q$ be a square of $q^2$ lines and $u_x=u_\ell(x_1)$ on $\mathcal Q$. Since $|\sum_{z\in\mathcal Q}e^{-\mathrm ik_\perp\cdot z}|\ge cq^2$ for $|k_2|,|k_3|\le\frac1q$, we have
\[
 |\hat u(k)|\ge cq^2\ \text{ on }\mathcal K_\ell,\qquad|\hat u(k)|\le q^2|\hat u_\ell(k_1)|,\qquad\|u\|_1\le Cq^2,\qquad\|u\|_2^2\le Cq^2/\ell .
\]
Let $\mathcal S_\ell^2=\frac1N\sum_k|\hat u_\ell(k_1)|^2(\sigma_k^2+\sigma_{-k}^2)$. The bound for the sum over $\ell$ follows from \eqref{eq:tentlow} and Lemma~\ref{lem:perp}. By Lemma~\ref{lem:fourier} the mean over $r$ of $\sigma_{(r)}^2-2C_1\tau_{(r)}^2$ is at least $q^4(c\mathcal M_\ell^2-2C_1\mathcal S_\ell^2)$. We may assume that $\mathcal M_\ell^2$ is larger than
$\mathcal S_\ell^2$, $q^{-2}$ and $\vartheta\ell q^{-2}$ times a large constant, otherwise \eqref{eq:shell} holds. Then there is a translation, which we do not write, with
\[
 \sigma\ge c_2q^2\mathcal M_\ell\qquad\text{and}\qquad\sigma^2\ge C_1(\tau^2+\|u\|_2^2).
\]
So Lemma~\ref{lem:gain} can be used for all $\eta\le c_3\mathcal M_\ell$, and we use Lemma~\ref{lem:field} for the function $\phi y_\ell$ on the $n$ lines of $R$. Together they give, for $1\le n\le q^2$, with constants $c_4,C_4$, and with \eqref{eq:kappa},
\begin{equation}\label{eq:shellraw}
 c_4\,t'\phi\,n\,\mathcal M_\ell\,\eta-C_4\eta^2t'^2\mathcal D-C_4n\phi^2\ell\ \le\ \frac n{L^2}\delta F\le\frac{\kappa nt'^2}L,\qquad\mathcal D=\frac1{\ell q^2\mathcal M_\ell^2}+\vartheta .
\end{equation}
This remains true if $\mathcal D$ is replaced by a larger number $\mathcal D'$. We choose, with small constants $\epsilon$ and $\epsilon'=c_4\epsilon/4C_4$,
\[
 \phi=\epsilon\,\frac{t'\mathcal D'}n,\qquad\eta=\epsilon'\mathcal M_\ell,\qquad n=\Bigl\lceil C_5\frac{\ell\mathcal D'}{\mathcal M_\ell^2}\Bigr\rceil,\qquad\mathcal D'=\max\Bigl(\mathcal D,\frac{\mathcal M_\ell^2}{C_5\ell}\Bigr),\qquad C_5=\frac{4C_4\epsilon}{c_4\epsilon'} .
\]
Then the second and the third term in \eqref{eq:shellraw} are each at most a quarter of the first one, and $n\le2C_5\ell\mathcal D'/\mathcal M_\ell^2$. So $\frac12c_4\epsilon\epsilon'\,\mathcal D'\mathcal M_\ell^2\le\kappa n/L\le2C_5\kappa\,\ell\mathcal D'/(\mathcal M_\ell^2L)$, that is, $\mathcal M_\ell^4\le C\kappa\ell/L$. This is \eqref{eq:shell}.

It remains to check the conditions. $n\le q^2$: this holds if $\mathcal D'=\mathcal M_\ell^2/C_5\ell$, because then $n=1$. If $\mathcal D'=\mathcal D$, then
\[
 n\le2C_5\Bigl(\frac1{q^2\mathcal M_\ell^4}+\frac{\vartheta\ell}{\mathcal M_\ell^2}\Bigr)\le q^2 ,
\]
because $\mathcal M_\ell^2$ is larger than $q^{-2}$ and $\vartheta\ell q^{-2}$ times a large constant. The conditions of Lemma~\ref{lem:field}: $\mathcal D'\le C$, so $\lambda n\phi\sum_r|u_\ell(r)|\le C\epsilon t'^2\mathcal D'$ is small, and $\lambda^2n\phi^2\ell\le C\epsilon^2t'^4\mathcal D'^2\ell/n\le C\epsilon^2t'^4\mathcal D'\mathcal M_\ell^2$ is small.

\paragraph{The sum over $\ell$.} If $\vartheta^{-1}\ge L$, then $q_\ell=L$ for all $\ell$ and $\sum_\ell(1+\vartheta\ell)q_\ell^{-2}\le CL^{-2}\log L$. If $\vartheta^{-1}<L$, then $q_\ell\ge\frac1{2\vartheta}$ for $\ell\le\vartheta^{-1}$ and $q_\ell\ge\ell$ for all $\ell$, so the sum is at most $C\vartheta^2\log(e/\vartheta)$. Hence
\[
 \sum_{\ell}\mathcal M_\ell^2\le C\Bigl(\kappa^{1/2}+\vartheta^2\log\frac e\vartheta+\frac{\log L}{L^2}+t'^2\Bigr).
\]

\paragraph{The other momenta with $0<|k|\le\delta$.} If $k_\perp=0$, then $|k_1|\ge\frac{2\pi}L$ and $k$ belongs to some $\mathcal K_\ell$. So the $k$ with $0<|k|\le\delta$ that are in no $\mathcal K_\ell$ have $k_\perp\ne0$, and we use Lemma~\ref{lem:perp}. The first, third and fourth term there contribute at most $C\delta^2+Ct'$ to the mean \eqref{eq:wflux}. For the second term
consider first the $k$ with $\frac\pi{2\ell}\le|k_1|\le\frac\pi\ell$ and $\max(|k_2|,|k_3|)>1/q_\ell$. There are at most $CL/\ell$ values of $k_1$, and the sum of $|k_\perp|^{-2}$ over these $k_\perp$ is at most $CL^2\log(eq_\ell)\le CL^2(\log(e\ell)+\log(e/\vartheta))$. The $k$ with $k_1=0$ contribute $C\vartheta L^{-1}\log L$. Together the second term contributes at most
\[
 C\sum_{\ell}\frac\vartheta\ell\Bigl(\log(e\ell)+\log\frac e\vartheta\Bigr)+C\vartheta\frac{\log L}L\le C\vartheta\log\frac e\vartheta+C\vartheta\frac{\log L}L .
\]

\paragraph{The momentum $k=0$.} We choose first $\delta$ and $\kappa$ small, then $\vartheta_0$ and $t'_*$ small, and then $L_*$ large. Then all $k$ with $0<|k|\le\delta$ together contribute at most $\frac w2$ to \eqref{eq:wflux}, and
\begin{equation}\label{eq:M0}
 M_0^2:=\frac1N\langle T_0^\dagger T_0\rangle\ge\frac w2 .
\end{equation}
Now let $y(r)=1$ for all $r$, $\gamma=\frac\pi2$, and let $\mathcal Q$ be the set of all lines. Then $u_x=2\sin A$ for all $x$. Let $\theta\ne0$. We have
\begin{gather*}
 \sigma=2|\sin A|NM_0,\qquad\|u\|_1=2|\sin A|N,\qquad\|u\|_2^2=4N\sin^2A,\\
 \tau^2\le\frac{|\hat u(0)|^2}N\,2\sigma_0^2\le Ct'^2N^2\sin^2A ,
\end{gather*}
since $\sigma_0^2\le\sum_k\sigma_k^2\le CNt'^2$. So Lemma~\ref{lem:gain} can be used for small $t'$, large $L$ and all $\eta\le M_0$. With $\frac2\pi|\theta|\le|\sin A|L\le|\theta|$ Lemmas~\ref{lem:gain} and \ref{lem:field}, for the function $\phi y$ on $n\le L^2$ lines, give
\begin{equation}\label{eq:zeroraw}
 c_6\,t'\phi\,|\theta|\,n\,\eta-C_6\eta^2t'^2\mathcal D-C_6n\phi^2L\ \le\ \frac n{L^2}\,\delta F,\qquad\mathcal D=\frac1{L^3}+\vartheta .
\end{equation}
We proceed as before. For $\mathcal D'\ge\mathcal D$, small constants $\epsilon$ and $\epsilon'=c_6\epsilon/4C_6$, and $C_7=4C_6\epsilon/(c_6\epsilon')$ let
\[
 \phi=\epsilon\,\frac{t'\mathcal D'}{n|\theta|},\qquad\eta=\epsilon',\qquad n=\Bigl\lceil C_7\frac{\mathcal D'L}{\theta^2}\Bigr\rceil,\qquad\mathcal D'=\max\Bigl(\mathcal D,\frac{\theta^2}{C_7L}\Bigr).
\]
Then the left side of \eqref{eq:zeroraw} is at least $\frac12c_6\epsilon\epsilon't'^2\mathcal D'$, and $n\le2C_7\mathcal D'L/\theta^2$. So $\delta F\ge c\,t'^2\mathcal D'L^2/n\ge c\,t'^2\theta^2L$. The conditions hold: $n=1$ if $\mathcal D'=\theta^2/C_7L$, and if $\mathcal D'=\mathcal D$ then $n\le2C_7(\vartheta+L^{-3})L/\theta^2\le L^2$ by the assumption on $\theta$ in \eqref{eq:barrier}, with $C_*=2C_7$. As before,
$\lambda n\phi\sum_r|u(r)|\le C\epsilon t'^2\mathcal D'$ and $\lambda^2n\phi^2L\le C\epsilon^2t'^4\mathcal D'$ are small. This proves \eqref{eq:barrier}.\hfill$\square$

\subsection{Small fluxes at positive temperature}

For $T=0$ \eqref{eq:barriersmall} says only $\delta F\ge0$. Let $T>0$ and $z(\theta)=Z[\theta/L,0]/Z[0,0]=e^{-\beta\,\delta F}$, $\theta\in\R$. We use Cao's positive law \cite{Cao} for a flux on one plane, as in Section~\ref{sec:nofield}, and an elementary inequality for the cosine. A gauge transformation puts the whole flux on the bonds that are cut by \emph{one} of two antipodal planes perpendicular to $e_1$. These bonds get the phase $\theta$, and all others the phase zero. Then
\eqref{eq:RP} with $\overline{a_{\rm R}}=a_{\rm L}$ says
\[
 z(\theta)=\int d\omega\,p(\omega)\,e^{\mathrm i\theta n(\omega)},\qquad p(\omega)=\frac{t'^{|\omega|}|a_{\rm L}(\omega)|^2}{Z[0,0]}\ge0,\qquad\int d\omega\,p(\omega)=1,
\]
where the integer $\pm n(\omega)$ is the sum of the $n_b(\omega)$ over the bonds of this plane. Since $z$ is real, $1-z(\theta)$ is the mean value of $1-\cos(\theta n)$. From $1-\cos2v=2(1-\cos v)(1+\cos v)\le4(1-\cos v)$ we get
\begin{equation}\label{eq:doubling}
 1-z(2\theta)\le4\,(1-z(\theta))\qquad\text{for all }\theta .
\end{equation}
Let $\theta_1^2=C_*(\vartheta L^{-1}+L^{-4})$. For large $L$ we have $2\theta_1\le\frac\pi2$. If $\theta_1\le\theta'\le2\theta_1$, then \eqref{eq:barrier} gives $\beta\,\delta F(\theta')\ge c\,\theta_1^2L/\vartheta\ge cC_*$, hence $1-z(\theta')\ge c_8>0$. For $0<|\theta|<\theta_1$ choose $j\ge1$ with $\theta_1\le2^j|\theta|<2\theta_1$. By \eqref{eq:doubling}, applied $j$ times,
$1-z(\theta)\ge4^{-j}c_8\ge c_8\theta^2/(4\theta_1^2)$. Since $-\log z\ge1-z$,
\[
 \delta F\ \ge\ T\,\frac{c_8\theta^2}{4\theta_1^2}=\frac{c_8}{4C_*}\,t'^2\theta^2L\,\frac{\vartheta}{\vartheta+L^{-3}} .
\]
This is \eqref{eq:barriersmall}, and Proposition~\ref{prop:barrier} is proved.\hfill$\square$

\appendix
\section{The four-site ring}\label{app:ring}
\emph{Characteristic polynomials.} Let $h$ be the operator \eqref{eq:ring}. In the sector with $n_\uparrow$ and $n_\downarrow$ electrons $\det(E-h)$ is the product of the following factors, up to signs. The exponents are the multiplicities. By the symmetry between the two spin directions and by $E_{8-n}=E_n+(4-n)U$ these are all sectors that we need. The products were computed with integer coefficients in $E$ and $U$.
\begin{itemize}[leftmargin=1.4em]
\item $(1,0)$ and $(3,0)$: $(E-2)(E+2)E^2$.
\item $(1,1)$: $(E-2)^2(E+2)^2E^4(E-U)\,(E^3-UE^2-16E+8U)\,(E^2-UE-4)^2$.
\item $(2,1)$: $(E-2)(E+2)E^2(E-U)^2(E-U+2)(E-U-2)\,(E^2-UE+U-4)^2(E^2-UE-U-4)^2$ $\times\,(E^4-2UE^3+U^2E^2-16E^2+16UE-3U^2)^2$.
\item $(2,2)$: $E(E-2U)(E-U)^6(E-U+2)^4(E-U-2)^4(E^2-UE-4)^2(E^2-3UE+2U^2-4)^2$ $\times\,(E^3-3UE^2+2U^2E-16E+24U)\,(E^3-3UE^2+2U^2E-16E+8U)$ $\times\,(E^3-2UE^2+U^2E-16E+8U)\,(E^3-4UE^2+5U^2E-16E-2U^3+24U)$.
\item $(3,1)$: $E(E-U)^4(E-U+2)^2(E-U-2)^2(E^2-UE-4)^2(E^3-2UE^2+U^2E-16E+8U)$.
\end{itemize}
For $U=2$ the lowest roots are $-3.62721\ldots$ and then $-2$ in $(1,1)$, $-3.20925\ldots$ (twice) and then $-2$ in $(2,1)$, $-2\sqrt2$ and then $-2.68584\ldots$ in $(2,2)$, and $-2.68584\ldots$ in $(3,1)$. Since $-3.20925\ldots$ is not an eigenvalue in $(3,0)$, the lowest level with three electrons has the spin $\frac12$ and the multiplicity $4$. Since $-2\sqrt2$ is not an eigenvalue in $(3,1)$, $\phi_4$ is a singlet, and so is $\phi_2$.

\emph{Matrix elements.} For $U=2$ let $\tilde\phi$ be a vector with rational components in the occupation basis and $\tilde E$ a rational number. If the other eigenvalues in the sector differ from $\tilde E$ by at least $g$, then the distance of $\tilde\phi/\norm{\tilde\phi}$ to the eigenspace is at most $\norm{(h-\tilde E)\tilde\phi}/(g\norm{\tilde\phi})$. With numerical eigenvectors, rounded to multiples of $2^{-50}$, and rational arithmetic, all these distances are smaller than $10^{-13}$. For the projection $\Pi_3$ we use two such vectors in each of the sectors $(2,1)$ and $(1,2)$, which are orthonormal up to errors below $10^{-12}$. One finds for the numbers in Lemmas~\ref{lem:ring} and~\ref{lem:repel}
\[
 0.34072762139<|a_0|<0.34072762141,\qquad 1.86586313726<Z<1.86586313729 .
\]
A second calculation without eigenvectors confirms these intervals: if $p$ is the square-free part of the characteristic polynomial in a sector, $E$ its lowest root and $r(X)=p(X)/(X-E)$, then $r(h)/r(E)$ is exactly the projection onto the lowest eigenspace, also if $E$ is degenerate. Here $a_0^2$ and $Z$ are traces of products of these projections and of electron operators, and they were evaluated with interval arithmetic. For orientation, the couplings in \eqref{eq:couplings} are $u=50.24$, $D_{24}=-50.31$, $D_{44}=-1.59$, $D_{22}=-0.04$, and the coupling $K_z$ of two mirror rings, defined as in \eqref{eq:uK}, is $122.67$. These last numbers are not used in the proof.

\section{The integrals \texorpdfstring{$I_2$ and $I_3$}{I2 and I3}}\label{app:integrals}
\begin{lemma}\label{lem:integrals}
The integrals \eqref{eq:Id} satisfy $I_3\le I_2<0.66$.
\end{lemma}
\begin{proof}
Let $F(\gamma)=\gamma_+\big(\frac{1+\gamma}{1-\gamma}\big)^{1/2}$ for $-1\le\gamma<1$. For $\gamma>0$ let $c_n=4^{-n}\binom{2n}n$. Then
\begin{equation}\label{eq:Fseries}
 F(\gamma)=\frac{\gamma+\gamma^2}{(1-\gamma^2)^{1/2}}=\sum_{n\ge0}c_n\big(\gamma^{2n+1}+\gamma^{2n+2}\big).
\end{equation}
All coefficients are positive and $F=0$ for $\gamma\le0$, so $F$ is convex.

\emph{$I_3\le I_2$.} We have $\frac13\sum_{j=1}^3\cos k_j=\frac13\sum_{i<j}\frac12(\cos k_i+\cos k_j)$. By convexity $F$ of the left side is at most the mean of the three numbers $F(\frac12(\cos k_i+\cos k_j))$. Integrate over the torus.

\emph{The series for $I_2$.} We have $\frac12(\cos k_1+\cos k_2)=\cos v_1\cos v_2$ with $v_{1,2}=\frac12(k_1\pm k_2)$, and the mean over $k$ is the mean over $v\in[0,2\pi]^2$. The product is positive on one half of this square. With $w_j=\frac2\pi\int_0^{\pi/2}\cos^jv\,dv$, that is, $w_{2n}=c_n$ and $w_{2n+1}=\frac2{\pi(2n+1)c_n}$, \eqref{eq:Fseries} gives
\[
 I_2=\frac12\sum_{n\ge0}c_n\big(w_{2n+1}^2+w_{2n+2}^2\big)=\frac12\sum_{n\ge0}\Big(\frac4{\pi^2(2n+1)^2c_n}+c_nc_{n+1}^2\Big).
\]
\emph{The first four terms.} With $c_0,\dots,c_4=1,\frac12,\frac38,\frac5{16},\frac{35}{128}$,
\begin{align*}
 \sum_{n=0}^3\frac1{(2n+1)^2c_n}&=1+\frac29+\frac8{75}+\frac{16}{245}<1.3942,\\
 \sum_{n=0}^3c_nc_{n+1}^2&=\frac14+\frac9{128}+\frac{75}{2048}+\frac{6125}{262144}<0.3803 .
\end{align*}
So they contribute less than $\frac12(0.4053\cdot1.3942+0.3803)<0.4727$.

\emph{The other terms.} By Wallis' inequalities $(\pi(n+\frac12))^{-1/2}<c_n<(\pi(n+\frac14))^{-1/2}$. So the first part of the $n$-th term is at most $\pi^{-3/2}(n+\frac12)^{-3/2}$. The second part is at most $\pi^{-3/2}(n+\frac14)^{-1/2}(n+\frac54)^{-1}\le\pi^{-3/2}(n+\frac12)^{-3/2}$, because $(n+\frac14)(n+\frac54)^2\ge(n+\frac12)^3$. The function $r^{-3/2}$ is convex, so $\sum_{n\ge4}(n+\frac12)^{-3/2}\le\int_4^\infty r^{-3/2}dr=1$. The terms with $n\ge4$ contribute at most $\pi^{-3/2}<0.1796$. Together $I_2<0.6523$.
\end{proof}
(The values are $I_2\approx0.6468$ and $I_3\approx0.3499$.)

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}